\documentclass[10pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=0.9in,headheight=14pt]{geometry}
\usepackage{mathtools,amssymb,amscd,mathrsfs,booktabs,enumitem,needspace}
\usepackage{xcolor,xurl}
\usepackage[pagebackref,colorlinks=true,linkcolor=magenta!75!black,citecolor=violet,
  urlcolor=blue!65!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Graded and Singular Koszul Duality for Real Reductive Groups},
  pdfauthor={Jiawei Yang}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Acal}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Dcal}{\mathcal D}

\newcommand{\Hcal}{\mathcal H}

\newcommand{\Ncal}{\mathcal N}
\newcommand{\OO}{\mathcal O}

\newcommand{\Tcal}{\mathcal T}

\newcommand{\one}{\mathbf 1}
\newcommand{\mi}{\mathfrak m}

\newcommand{\per}{\mathrm{per}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\LL}{\mathbf L}
\newcommand{\RR}{\mathbf R}
\newcommand{\bG}{\mathbb G}
\newcommand{\bP}{\mathbb P}
\newcommand{\bA}{\mathbb A}

\DeclareMathOperator{\Shv}{Shv}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\RHom}{RHom}
\DeclareMathOperator{\REnd}{REnd}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\fib}{fib}

\DeclareMathOperator*{\colim}{colim}

\newcommand{\dten}{\otimes^{\mathbf L}}
\newcommand{\dprod}{\times^{\mathbf R}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\mydoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title[Graded and singular Koszul duality]
  {Graded and Singular Koszul Duality for Real Reductive Groups}
\author[Jiawei Yang]{Jiawei Yang}
\date{December 14, 2026}
\begin{document}
\begin{abstract}
Let $H_0$ be a connected quasi-split real reductive group. We construct a graded
Koszul duality between sheaves with generalized monodromy on enhanced flags for
its pure inner forms and sheaves on the corresponding symmetric flag quotients.
The duality intertwines the finite Hecke actions. In the completed comparison it
matches indecomposable tilting objects with simple intersection complexes. For
strongly equivariant derived Harish-Chandra modules a singular infinitesimal
character determines a partial flag. We distinguish descent for a generalized
character from the idempotent projection at a prescribed character. In the latter
case the partial flag acquires a frame for its Levi quotient. We describe
translation to nested walls in both settings.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

A singular infinitesimal character enters representation theory in two different
ways. One can ask that the center act with a given generalized character, or one
can require that each central element act by its prescribed scalar. A module
annihilated by the square of a maximal ideal need not be annihilated by the ideal.
At the level of derived categories the difference also affects the maps between
modules on which the ideal already acts by zero.

There is a geometric distinction even before one fixes the action of the center.
For a root $\gamma$ and a logarithm $\kappa$ of monodromy, the conditions
$\gamma(\kappa)\in\Z$ and $\gamma(\kappa)=0$ answer different questions. The
first decides whether the root belongs to the centralizer of the exponential.
The second decides whether the corresponding reflection fixes the logarithm.
The centralizer provides the variety of flags on the parameter side. The
stabilizer of the logarithm determines how much of each flag to retain.
We will show that these two choices still leave a third piece of data when
one prescribes the central character, namely a frame for the Levi quotient
of the resulting parabolic.

The construction of standard representations and their irreducible quotients
goes back to Langlands \cite{Lan89}. Localization replaces a module with a
complex of sheaves on a flag variety and relates the passage to its irreducible
constituents to the geometry of orbits \cite{HMSW87}. On the parameter side
Adams, Barbasch and Vogan \cite{ABV92} used equivariant intersection complexes
to encode the character identities for real groups. Soergel \cite{Soe01}
asked for an explanation of this correspondence at the level of graded
categories. In such a comparison one internal degree changes cohomological
degree by two. Thus the endomorphism algebra of an object on one side can
remember maps in many cohomological degrees on the other.

Bezrukavnikov and Vilonen \cite{BV21} established Koszul duality for blocks
of quasi-split groups at regular integral infinitesimal character.
Ionov and Yun \cite{IY25} developed tilting sheaves on real flags and the
associated Soergel functor. Ben-Zvi, Chen, Helm and Nadler
\cite[\S\S4.3--4.4]{BCHN25} formulate the geometric problem for the entire
pure inner class and distinguish the logarithm from its exponential. We use
the finite Hecke calculation of \cite[\S\S5--7 and~9]{DY26a}. It provides a
comparison of completed algebras. A completed algebra alone does not specify
which maps on the parameter side have Ext degree two, or which modules
realize ordinary equivariant sheaves. We determine both pieces of structure.

\subsection{Parameters, flags and the two gradings}\label{sec:intro-data}

Let $H_0$ be a connected quasi-split reductive group over $\R$, let
$H$ be its complexification and let $G$ be the complex Langlands dual.
Fix a real Borel $B_H=T_HN_H$ and the dual pair $(B,T)$ for which the
positive roots of $G$ are the positive coroots of $H$. The affine
equivalence uses the opposite Borel. We explain the change of convention
after Theorem~\ref{thm:even-dt}. Let $W$ be the common Weyl group and
let $\theta$ be the pinned Galois involution on $G$.
Let $R=\OO(T)=\C[X_*(T_H)]$ and $Z=R^W$. We work over $\C$.
The geometric dual extension has odd component $G\tau$, where
\[
 \tau g\tau^{-1}=\theta(g),\qquad
 r_G=(2\rho_G^\vee)(i),\qquad \tau^2=r_G^2 .
\]
Here $2\rho_G^\vee$ is the sum of the positive coroots of $G$.
In particular $a_1=r_G^{-1}\tau$ has square one, and
$(g a_1)^2=g\eta(g)$ for $\eta=\Ad(a_1)|_G$.

Let $\Theta=H^1(\R,H_0)$. For $\xi\in\Theta$ let $H_\xi$ be the real form
obtained by twisting by a cocycle representing $\xi$. We keep the label even
when the resulting real groups are isomorphic. Write $\Shv_{\Ncal}$ for
sheaves of complexes with nilpotent singular support. On real enhanced flags
this means weak constructibility along the frame torus over each real orbit.
Its right monodromy, taken on the inverse loop of the frame, defines the
$R$-action. Let $\Hcal$ be the finite universal monodromic Hecke category,
acting by convolution on the left.

What becomes of the grading in Soergel's question when one fixes
an infinitesimal character? Setting each monodromy operator equal
to its eigenvalue removes the nilpotent part of the operator.
Instead, for $t\in T$, we allow every vector in the cohomology of
a local system to be killed by a power of the maximal ideal of $t$.
This is the generalized monodromy condition in \cite[\S4.4]{BCHN25}.

There are two ways in which a flag enters this question. The
centralizer $M_t=Z_G(t)$ records the root equations $\gamma(t)=1$.
Among these roots some may vanish already on the infinitesimal
character. It is the second set that determines which part of the
flag one should forget. For a subset $J$ of the simple roots of $G$
taking value one on $t$, let $P_J\supset B$ be the standard
parabolic and let
\[
 \mathcal Y_{t,J}
    =\coprod_{\substack{s\in G\tau,\ s^2=t\\\mathrm{mod}\ M_t}}
       [\,Z_G(s)\backslash M_t/(M_t\cap P_J)\,].
\]

The centralizer $Z_G(s)$ is taken in the even group. For
$J=\varnothing$ the formula is the full flag case of
\cite[Proposition~4.1]{BCHN25} in its adjoint convention.
Let $\mathcal D_{t,J}=\Shv(\mathcal Y_{t,J})$ with ordinary descent
on a smooth presentation. In particular $\Shv(Y)$ allows complexes with arbitrary
stalks, with the orbit constructibility condition on the flag stacks used here.
We write $D_c^b(Y)$ for bounded constructible complexes with finite-dimensional stalks
and $\Shv(Y)^c$ for the compact objects of ordinary descent. A bounded constructible
object can fail to be compact. In $\Ind(D_c^b(Y))$ every object of $D_c^b(Y)$ is
compact by construction. Proposition~\ref{prop:supported-Morita} and
Corollary~\ref{cor:two-thick} identify the two finiteness conditions in the category
used here.

On the real side let $\mathcal C_t$ be the subcategory of generalized
$t$-monodromy in $\bigoplus_\xi\Shv_{\Ncal}(H_\xi(\R)\backslash H/N_H)$,
before periodization. We specify a geometric parabolic operation as
well. Use the ordinary kernel equivalence of Theorem~\ref{thm:even-dt}
with this change of Borel. Let $\Xi_J$ be the algebra corresponding to
the monad $p_J^!p_{J*}$ for $p_J:[B/B]\to[P_J/P_J]$. It belongs to
$\Hcal$. Let
$\mathcal C_{t,J}$ consist of its modules with underlying object in
$\mathcal C_t$. In particular $\mathcal C_{t,\varnothing}=\mathcal C_t$.
For $J\subset L$, inserting the unit of the intervening projection
gives an algebra map $\Xi_J\to\Xi_L$. We call extension of scalars
along it translation to the partial flag.

A graded lift is a category acted on by graded complexes that recovers
the original category on extending scalars by the forgetful functor.
For such a category write $\mathrm{sh}$ for precomposition of the
action by the tensor automorphism $V_n\mapsto V_n[-2n]$ on the part
of internal degree $n$. Let $\mathcal H_{Wt}$ denote the part of
$\Hcal$ supported at the orbit of $t$ in $\Spec Z$. Its left and
right marks need not be the same. On the parameter side a kernel
uses two flags fixed by $t$, with the diagonal $M_t$-action. It
acts by matching the input flag and integrating over that flag,
using extraordinary pullback in the matching square.

\begin{theorem}\label{thm:intro-graded}
Let $H_0$ be connected, reductive and quasi-split over $\R$.
For $t\in T$ and every subset $J$ of simple roots taking value one
on $t$ there are graded lifts and a graded equivalence
\[
             \mathcal C_{t,J}^{\rm gr}\simeq
                         (\mathcal D_{t,J}^{\rm gr})^{\rm sh}.
\]
For $J\subset L$ it identifies translation and its right adjoint
with proper direct image and extraordinary inverse image for
$\mathcal Y_{t,J}\to\mathcal Y_{t,L}$, compatibly with composition.
For full flags the comparisons for $t'\in Wt$ give an equivalence
of graded module categories for the graded monoidal equivalence
\[
    \mathcal H_{Wt}^{\rm gr}\simeq
       \Big(\Shv([(\Bcal_G^t)^2/M_t])^{\rm gr}\Big)^{\rm sh}
\]
preserving both marks.
\end{theorem}

Theorems~\ref{thm:graded} and~\ref{thm:graded-action} give the proofs.
For full flags we use the generalized monodromy formulation in
\cite[\S4.4]{BCHN25} of the duality in \cite[Conjecture~4.2]{BCHN25},
with the shear of \cite[Definition~A.10]{BCHN25}. The distinction
between generalized monodromy and the specified action of the
Cartan will be important even for full flags. We return to the
second condition in Theorem~\ref{thm:intro-strict}.

\subsection{Harish-Chandra modules and singular characters}

For a singular logarithm, \cite[Remark~4.3]{BCHN25} predicts that
one should pass to partial flags on the parameter side. We identify
the corresponding operation on representations using localization
over the Harish-Chandra center \cite{BN19}. A highest weight
$m$ has parameter $[m+\rho_H]$, where $\rho_H$ is the half-sum
of the positive roots of $H$. Write $\mathcal M_{[\kappa]}$
for the sum over $\xi$ of the strongly $K_\xi$-equivariant derived
categories of $U(\Lie H)$-modules with generalized infinitesimal
character $[\kappa]$. Here $K_\xi$ is the complexification of a
maximal compact subgroup of $H_\xi(\R)$. We take descent on the action nerve,
including the identification of the infinitesimal $K_\xi$-action with the action
through $U(\Lie H)$. In particular, the following theorem concerns this derived
category. A realization of it by the derived category of the ordinary finite
length heart would be an additional assertion.

\begin{theorem}\label{thm:intro-HC}
Let $H_0$ be connected, reductive and quasi-split over $\R$.
Choose $\kappa\in\Lie T$ with dominant real part and with
imaginary part dominant on the vanishing roots of the real part.
Let $J$ be the simple roots vanishing on $\kappa$ and
$t=(2\rho_G^\vee)(-1)\exp(-2\pi i\kappa)$. Then
\[
 \mathcal M_{[\kappa]}\simeq\mathcal C_{t,J},
 \qquad
 \mathcal M_{[\kappa]}^{\rm gr}
           \simeq(\mathcal D_{t,J}^{\rm gr})^{\rm sh}.
\]
For nested walls, starting at the most singular character and
adding positive integral multiples of the fundamental weights
in the root lattice for the walls left behind, translation to
the wall and its right adjoint admit graded lifts corresponding
to $f_*$ and $f^!$ for the partial flag projection $f$.
\end{theorem}

Theorem~\ref{thm:HC-graded} proves this assertion. The central
factor in $t$ and the inverse sign come from the point
distribution and the oriented frame loop. Writing $s^{-1}=g\tau$
recovers $g\theta(g)=\exp(2\pi i\kappa)$.
The localization kernel has two Cartan parameters. After fixing
one and retaining the generalized value of the other, a weight
calculation on Bruhat cells determines the support and a
calculation on minimal partial flags determines the simple
quotients. These tests identify the kernel with the big tilting
of the singular Levi. To compare translation functors we also
need its coproduct. Lemma~\ref{lem:HC-chain} computes the maps
to an iterated convolution, including the infinitesimal directions
over a reflecting divisor. Proposition~\ref{lem:HC-gauge} then identifies
the coalgebras for all the nested walls together.

The distinction between a generalized and a prescribed parameter affects even the
type of descent. Let $d=-\kappa-\rho_H$, let $S_d$ be the completed Cartan ring
at $d$ and let $W_J$ be the stabilizer of $\kappa$. If localization $L_d$ is
followed by global sections $\Gamma_d$ forgetting the Euler parameter, then
$\Gamma_d L_d M\simeq S_d\otimes_{S_d^{W_J}}M$. Thus the comonad
$L_d\Gamma_d$ need not be idempotent. Proposition~\ref{prop:HC-projector}
explains how retaining the Euler action and then prescribing its value gives
the idempotent monad on twisted sheaves in the setting of
\cite[Remark~4.3]{BCHN25}.

\subsection{Prescribing the central character}

What changes if one fixes the center itself? Let
$\mathcal M^0_{[\kappa]}$ use strongly equivariant modules over
the ordinary central quotient $U(\Lie H)/U(\Lie H)\ker[\kappa]$.
On the dual side let $N_J$ be the unipotent radical of $P_J$,
let $L_J=P_J/N_J$, and retain the Levi frame
\[
  q_J:\widetilde{\mathcal Y}_{t,J}=
      \coprod_{\substack{s^2=t\\\mathrm{mod}\ M_t}}
       [\,Z_G(s)\backslash M_t/(M_t\cap N_J)\,]\longrightarrow\mathcal Y_{t,J}.
\]
Let $\mathcal V_{t,J}$ be the localizing category generated by
$q_J^*\Shv(\mathcal Y_{t,J})$. Its objects are locally constant
over the flag orbits and unipotent along the $L_J$-fibers, in
the sense of generation from the constant sheaf on each fiber.

\begin{theorem}\label{thm:intro-strict}
For $H_0,\kappa,J,t$ as in Theorem~\ref{thm:intro-HC} there are
graded lifts with an equivalence
\[
             (\mathcal M^0_{[\kappa]})^{\rm gr}
                  \simeq(\mathcal V_{t,J}^{\rm gr})^{\rm sh}.
\]
For the nested characters of \eqref{eq:HC-trans} the translation
to the wall with prescribed central character corresponds to
$\Pi_L p_{LJ}^*$, where $p_{LJ}$ is the map of framed spaces from
type $L$ to type $J$ induced by $N_L\subset N_J$, and $\Pi_L$
is the right adjoint to the inclusion of $\mathcal V_{t,L}$ in all
sheaves on $\widetilde{\mathcal Y}_{t,L}$. On any full subcategory of sheaves for
a finite stratification containing $\mathcal V_{t,L}$ we use the restriction of
this right adjoint. For $J=\varnothing$ the left side
can equivalently be formed from sheaves on the real flag quotients
twisted by the multiplicative local system of character $t$.
\end{theorem}

Theorems~\ref{thm:strict-framed} and~\ref{thm:strict-trans}
prove Theorem~\ref{thm:intro-strict}. The change from partial flags to Levi frames
comes from a derived tensor product. The commuting variables
of the completed center act on the ordinary Ext algebra through
the characteristic classes of the Levi torsor. Taking the
residue field for these variables trivializes the torsor in
the calculation of maps. For singular characters this involves
all the generators of $H^\bullet(BL_J)$, including those of
degree greater than two.

The forward graded translations recover the prescribed translations after
forgetting the internal grading. The equivalence identifies their right adjoints
on the graded categories. For these adjoints the comparison after forgetting
can fail. In the split $\mathrm{GL}_2$ calculation following
Theorem~\ref{thm:strict-trans} it is the inclusion of a direct sum into a product.

Two tori illustrate the scope of these statements. For $H_0=U(1)$, take one pure
inner label and prescribe $\kappa=0$. An ordinary finite length Harish-Chandra
module is a sum of trivial representations, since the differential determines
each weight of the connected complex torus. Its ordinary second Ext from the
trivial module therefore vanishes. In the derived category used here the corresponding
summand is $\Shv(BU(1))$ by Lemmas~\ref{lem:prescribed-HC}
and~\ref{lem:strict-betti}. Indeed the flag variety is a point and the twist is
trivial. The constant object has
$\Hom(\one,\one[2])=H^2(BU(1),\C)=\C$.

For the split torus $\bG_m$ fix a sign of $\{\pm1\}$ and allow generalized
character zero. The ordinary finite length block consists of finite-dimensional
nilpotent $x$-modules. Each nonzero object has a summand $\C[x]/(x^m)$ with
$m\geq 1$. The surjection to this summand from $\C[x]/(x^{m+1})$ has no section,
since any lift of $1$ has nonzero product with $x^m$. Thus the block has no
nonzero projectives. Over $\C[[x]]$ the two-term free resolution by
multiplication by $x$ gives $\operatorname{pd}_{\C[[x]]}\C=1$, since its
dual has nonzero cokernel. The projectives
over the completed algebra and their free monodromic tiltings in
Section~\ref{sec:tilt} do not supply projective resolutions in the ordinary
finite length category.

At the singular character of split $\mathrm{SL}_2$, the Verma module of
highest weight $-1$ has nonzero localization in every negative degree under
the left adjoint of $\Gamma^0$. In the ordinary odd weight category with
prescribed center, its self-extensions are nonzero in every even degree.
Lemmas~\ref{lem:singular-unbounded} and~\ref{lem:singular-odd-heart} prove
these facts independently. In particular, the first assertion concerns
an unbounded derived functor, while the second concerns projective dimension
in a specific abelian category.

\subsection{The grading and the correspondence of objects}

The proof in Sections~\ref{sec:completed}--\ref{sec:graded} uses the actual integer Ext
degrees of ordinary intersection complexes on the parameter stacks.
The completed algebra of the real generators recovers a product
of these Ext groups, and all odd groups vanish. Every simple
intersection complex occurs, up to shift, in the sum used to compute
this algebra. Proposition~\ref{prop:primitive-IC} describes the
resulting primitive idempotents. One further step is needed to
recover the category of sheaves. On a quotient stack the intersection
complexes themselves can fail to be compact. Taking successive fibers
of the Chern classes of a faithful representation gives compact
generators and determines the support condition on the graded modules.

There is also an objectwise description before imposing this support
condition. Complete the compact real category at $t$ by extending
scalars to $\widehat R_t$ and taking retracts. An object is
free-monodromic tilting if its two restrictions to each enhanced
orbit $O$ are finite free systems on the completed coefficient
factors, in degree $-\lfloor(\dim_\R O+n_O)/2\rfloor$, where $n_O$
is the dimension of the quotient of the compact frame torus by the
image of the real stabilizer. On the parameter side take bounded
equivariant constructible complexes with finite dimensional stalks.

\begin{theorem}\label{thm:intro-extensions}
For any $H_0$ and $t$ as in Theorem~\ref{thm:intro-graded} there is
a bijection between indecomposable free-monodromic tilting sheaves
in the completed real category and simple equivariant perverse
sheaves on $\mathcal Y_{t,\varnothing}$. It preserves the relative
position of a flag and its conjugate on the real side and of $F$
and $sF$ on the parameter side. For each matched pair a single
diagram of graded perfect modules realizes on the real side as
the canonical maps from the standard object to the tilting object
and then to the costandard object. On the parameter side it
realizes as
\[
             j_!j^*I[d]\longrightarrow I[d]\longrightarrow j_*j^*I[d],
\]
where $I$ is the matched simple, $j$ includes its dense orbit and
$d$ is the shift of a chosen occurrence in the spectral generator.
\end{theorem}

Theorem~\ref{thm:tilting-IC} identifies the objects,
Proposition~\ref{prop:position-preserved} compares positions and
Theorem~\ref{thm:extensions} constructs the diagram. The role of
the compact frames in the link estimate of
Lemma~\ref{lem:enhanced-links} is to retain arbitrary monodromy
through the two fibrations of the Matsuki correspondence. The
change of coefficient torus in Lemma~\ref{lem:orbit-amplitude}
accounts for the difference between the two cohomological bounds
for a real orbit.

\subsection{The comparison used in the proof}\label{sec:dependence}

The main results are deduced from the completed Hecke comparison package
of \cite{DY26a}, whose precise inputs and compatibility requirements are listed
below. The graded, singular, and prescribed-center refinements are established in
the present paper. All references to \cite{DY26a} use the version of December 14, 2026.

Fix the quasi-split form $H_0$ and retain every label in $\Theta$. We use
the same finite Hecke words at the two ends of the comparison. A profile
specifies the ordered inputs and the output of a product. For maps between words
we first use the ordinary calculation on real flags and the degree-zero part of
the periodic calculation on parameters. At a fixed central character $[t]$, we
also use the comparison on the constant flags for the semisimple class of $t$.
The table records where each input enters the proof.

\begin{center}
\small
\begin{tabular}{@{}p{.225\linewidth}p{.469\linewidth}p{.228\linewidth}@{}}
\toprule
Here & Structure used & In \cite{DY26a}\\
\midrule
Corollary~\ref{cor:words} &
Compact generators, concentration of word maps and finiteness over $Z$ &
\raggedright Thm.~5.1, Lem.~5.3, Cor.~5.4\tabularnewline
Lemma~\ref{lem:system-colors} &
Degree-zero maps for every profile, substitutions, units and Cartan actions &
Lemmas~7.9, 9.28\\
Theorem~\ref{thm:local-actions}, Lemma~\ref{lem:t-summand} &
Formal loops and constant flags, convolution, endpoint marks, units and traces &
Lemmas~9.4--9.5, 9.7, 9.19--9.21, Thm.~9.22\\
Lemma~\ref{lem:word-ic} &
Decomposition of the seed and its translates into shifted intersection complexes &
Lemmas~9.11, 9.13\\
Lemmas~\ref{lem:multi-pure}, \ref{lem:local-system-formal} &
Pure lifts, comparison on all chains and multiplicative weight truncations &
\raggedright Lem.~9.24, Prop.~9.26, Lem.~9.27\tabularnewline
\S\ref{sec:specializations} &
Scalar extension, the geometric fiber functor and its commuting operators &
\raggedright Thms.~11.2, 11.5, 11.13 and the lemmas cited there\tabularnewline
\bottomrule
\end{tabular}
\end{center}

The last row enters only the comparison of specializations in
\S\ref{sec:specializations}. The proof of Theorem~\ref{thm:strict-framed} uses the
central action and the Levi torsor, independently of that comparison.

Sections~\ref{sec:real} and~\ref{sec:completed} construct the algebra to
which the grading will be attached. The central completion has one idempotent
for each mark in a Weyl orbit. On the idempotent of $t$, with the partial
flag fixed, the comparison takes the form
\[
      B_{t,J}\simeq\prod_{n\in\Z}
         \Ext^{2n}_{\mathcal Y_{t,J}}(L_{t,J},L_{t,J}).
\]
Here $B_{t,J}$ is the completed algebra of a free module over the parabolic
averaging monad, and $L_{t,J}$ is the direct image of a complex of ordinary
sheaves on full flags. Composition on the right multiplies series. In
Section~\ref{sec:graded} we use the direct sum of the same groups as a
graded algebra and impose support at the origin of the characteristic
classes. Keeping the product instead would lose the distinction between a
homogeneous map and an infinite series of maps of increasing degree.

Sections~\ref{sec:tilt}--\ref{sec:graded-Hecke} identify the objects,
their two extension maps and the simultaneous action on all marks.
Sections~\ref{sec:localization} and~\ref{sec:translation} pass from the
averaging monad to translation of representations. The point of the
coalgebra calculation is that a choice of isomorphism of the underlying
kernels need not identify their coproducts. Section~\ref{sec:strict}
passes to the central quotient and compares the resulting functors on
Levi frames.

The scalar rings play different roles at these steps. In the following table $N$
is the dimension of a faithful representation used to form the frame bundle in
\S\ref{sec:graded}, and $c_i$ is its $i$th Chern class. The local notation
$S=S_d$ in \S\ref{sec:localization} refers separately to a completed ring of logarithms.

\begin{center}
\small
\begin{tabular}{@{}p{.315\linewidth}p{.628\linewidth}@{}}
\toprule
Ring & Action or support condition\\
\midrule
$R=\OO(T)$ & Frame monodromy, with two endpoint actions on kernels.\\
$Z=R^W$ & Common invariant action through the convolution diagrams.\\
$\widehat R_t$ & Cartan action completed at the chosen mark $t$.\\
$S=\C[c_1,\ldots,c_N]$ & Support at $S_{>0}$ and formality relative to the frame classes.\\
$\mathsf S_J=H^\bullet(BL_J)$ & Characteristic classes of the Levi torsor on partial flags.\\
$R_{t,J}=(\widehat R_t)^{W_J}$ & Formal center for reduction at the prescribed character.\\
\bottomrule
\end{tabular}
\end{center}

Lemma~\ref{lem:two-topologies} compares support conditions by comparing powers of
ideals in a completed algebra. To take a derived tensor product over a specified
center we need the action of its individual elements. Lemma~\ref{lem:central-coordinate}
identifies that action in exponential coordinates.

\section{Enhanced flags and parabolic averaging}\label{sec:real}

We use two kinds of flag projection. On enhanced real flags a projection
is encoded by an algebra of kernels. On the parameter stack it is an
ordinary map between varieties of fixed flags. To compare the resulting
adjunctions we specify their units and traces before passing to a block.

\subsection{Real flags and the compact frame}\label{sec:frames}

Let $B_H=T_H N_H$ be a real Borel of $H_0$, let $(B,T)$ be the dual Borel pair,
and let $\theta$ be the pinned involution of $G$. Write $W$ for the common Weyl
group and $S$ for the set of simple reflections. We distinguish roots of $H$ from
roots of $G$. If $\beta$ is a root of $H$, the root of $G$ is
$\beta^\vee\in X_*(T_H)=X^*(T)$. Write $e^\mu$ for the function on $T$ with
character $\mu$. Let $R=\C[X_*(T_H)]=\OO(T)$ and $Z=R^W$.

Let $\Theta=H^1(\R,H_0)$. For $\xi\in\Theta$ let $H_\xi$ be the corresponding
pure inner form. On the automorphic side use
\[
 \Acal_\xi=\Shv_{\Ncal}(H_\xi(\R)\backslash H/N_H).
\]
The group of real points includes all its components. We allow arbitrary stalk
complexes. The subscript is the nilpotent singular support condition, equivalently
weak constructibility along the right Cartan over each real flag orbit. We use the
compact enhancement $H/(N_H T_H^{>0})$, where $T_H^{>0}$ is the positive real
part of the complex torus in polar decomposition. Its quotient torus
$T_H^c=T_H/T_H^{>0}$ has real dimension $b=\dim T_H$. This change removes
contractible fibers. We write the right frame action as a left action
by $t\cdot x=xt^{-1}$. Thus $e^\lambda\in R$ acts by monodromy
on $x\lambda(\exp(-2\pi i s))$, $0\le s\le1$. We use this convention
also on the quotient of the frame torus on an orbit. It agrees with
the positive loop on the relative coordinate $t_{\rm out}^{-1}t_{\rm in}$
of the identity kernel. Indeed a positive loop in the integrated input
frame acts simultaneously on this coordinate and on the input object.
Taking derived coinvariants identifies its action on the kernel with
the inverse action on the input object.

A regular local system on a torus has fiber the group algebra of its
fundamental group with the translation action. For the closed real
orbit this local system will supply a generator. Its coefficient ring
can be larger than the image of the monodromy of the original flag.

\begin{lemma}\label{lem:real-geometry}
For the full real points of a real reductive group the complex flag variety
has finitely many orbits and a unique closed orbit. Each other orbit is
upper in a simple projection with the following fibers over one partial
orbit. In a complex ascent the lower fiber is a point and the upper fiber
is an affine line. In a real ascent the lower fiber is $\R\mathbb P^1$
and the two complementary discs belong to one or two upper orbits.
The remaining possibility for a simple projection is the compact
imaginary case, in which the entire projective line belongs to one
orbit. For a maximally split Cartan the Weyl group represented by
real normalizers is the full fixed subgroup of its absolute Weyl group.
\end{lemma}
\begin{proof}
See \cite[version~2, \S4, Lemmas~4.12, 4.14(2) and 6.9]{IY25}.
\end{proof}

Let $\Lambda=X_*(T_H)$. For an orbit $O$ choose a stable Cartan in a flag of $O$. Let $\epsilon$
denote its marked Galois involution and let $D_O$ be the full compact image
of its real points in $T_H^c$. The kernel of the projection of the real flag
stabilizer to $D_O$ is an extension of a positive torus by a real unipotent
group. Both are contractible. On $T_H^c$ conjugation acts as $-\epsilon$
on the lattice. Thus $D_O$ is the kernel of the compact norm, and
\begin{equation}\label{eq:real-coeff}
 T_H^c/D_O\simeq ((T_H^c)^\epsilon)^\circ,\qquad
 \Lambda\xrightarrow{1+\epsilon}\Lambda^\epsilon\longrightarrow
 \pi_0(D_O)\longrightarrow 0 .
\end{equation}
The second formula is the homotopy sequence of the quotient map. In
particular the right monodromy need not exhaust the coefficient ring.
The equivariant local systems on the enhanced orbit are modules over
$\C[\Lambda^\epsilon]$, since the quotient torus has contractible
universal cover. Let $P_O$ be extension by zero of its regular system.

\subsection{The Hecke kernels}\label{sec:even-kernels}

We use left actions. In a convention with input-first right convolution one
transposes the kernel, hence replaces the position by its inverse. Let
$\Hcal$ be the finite universal monodromic Hecke category, in the compact
enhancement with unit the regular local system on the diagonal shifted by $b$.
Write $\Delta_w,\nabla_w$ for the shriek and star extensions of the regular
system on the cell of $w$, shifted by $b+\ell(w)$. The kernel $\nabla_{w^{-1}}$
is inverse to $\Delta_w$. Let $\Xi_s$ denote simple averaging and let
$\Xi_{\mathbf s}=\Xi_{s_1}\cdots\Xi_{s_n}$ for a word $\mathbf s=(s_1,\ldots,s_n)$.
The empty word is $\one$. Convolution is written by juxtaposition.

An object that has a finite filtration by standard kernels and another
by costandard kernels, with projective Cartan coefficients, is called
tilting. A filtration here is a finite sequence of exact triangles.

This calculation depends only on the complex group. Let
$X_B=[B/B]$, $X_J=[P_J/P_J]$ for the standard parabolic of type $J$, and
$X_G=[G/G]$. All three quotients are by conjugation. Let
\[
 \mathfrak Z=X_B\dprod_{X_G}X_B,\qquad
 \mathfrak Z_J=X_B\dprod_{X_J}X_B,\qquad
 C_J=(j_J)_*\OO_{\mathfrak Z_J},
\]
where $j_J$ is the map to $\mathfrak Z$. The condition defining $\mathfrak Z_J$
is that the two flags refine a common partial flag. The first flag is the
output. We write $C_s$ for $C_{\{s\}}$.

Here are the inputs about the ordinary affine category. We state them
with the negative dual Borel, as in the cited equivalence. The affine
category uses the pro-unipotent Iwahori on both sides and arbitrary
monodromy along the residual tori. Its subcategory on positive loops
is the finite category $\Hcal$, by evaluation at zero. Indeed the
kernel of evaluation is contractible and contained in the two
pro-unipotent Iwahori subgroups. We write $\Xi$ for the finite big
Whittaker tilting and $\mathcal Z(V)$ for the central sheaf of a
representation $V$ of $G$. For a dominant weight $\lambda$ let
$W_\lambda=\nabla_{t_\lambda}$, where $t_\lambda$ is translation
by $\lambda$ in the extended affine Weyl group. Set
$W_{-\lambda}=W_\lambda^{-1}$.

\begin{theorem}\label{thm:even-dt}
For a complex connected reductive group the ordinary affine equivalence
identifies compact objects with $\Coh(\mathfrak Z)$, monoidally.
It sends $\mathcal Z(V)$ to the corresponding bundle on the diagonal.
It identifies the action on the right-averaged Iwahori--Whittaker
module with kernel action on $X_B$, carrying the image of the unit
to $\OO_{X_B}$. On the module, the right averages of $W_\lambda$ are
the lines $\OO(\lambda)$, and the identification on the unit
is $R$-linear. In the central descent
construction for $H\to H/Z(H_{\rm der})$, forgetting descent on the
affine side corresponds to pulling back to the dual central cover.
\end{theorem}

\begin{proof}
\cite[Theorems~1.1 and~3.2, Proposition~3.3 and the proof of
Theorem~1.1 in \S8]{DT26}, with \cite[Propositions~8.3.1(b)
and~10.5.2 and \S\S17.1--17.3]{DT25}.
\end{proof}

From now on we use the Borel of Section~\ref{sec:intro-data}. Let
$\iota$ be a Chevalley involution of $G$ acting by inversion on $T$.
On the ordinary kernel stacks apply the map
\[
 (g,F_0,\ldots,F_m)\longmapsto
  \bigl(\iota(g^{-1}),\iota(F_0),\ldots,\iota(F_m)\bigr).
\]
This exchanges the two Borels. At each flag the inversion of $g$
and the action of $\iota$ on its Cartan cancel, so every mark stays
fixed. The map commutes with forgetting a flag, repeating it and
passing to a partial flag of a given type. It therefore transports
the adjunctions below, including their units and counits. We make
this change before introducing rotation, as in
\cite[after Lemma~3.11]{DY26a}.

\begin{lemma}\label{lem:even-incidence}
For $p_J:X_B\to X_J$ the kernel $C_J$ acts by $p_J^*p_{J*}$.
The incidence $\mathfrak Z_J$ is classical and flat over each Cartan.
An invariant trivialization of relative duality identifies $p_J^!$ with
$p_J^*$. For the adjunction $p_J^*\dashv p_{J*}$ the counit restricts
to the diagonal and comultiplication pulls back to three refinements
of the same partial flag.
\end{lemma}

\begin{proof}
\cite[Lemma~3.7]{DY26a}.
\end{proof}

\begin{lemma}\label{lem:par-tilt}
Under the equivalence of Theorem~\ref{thm:even-dt}, $C_J$ corresponds
to the finite big tilting $\Xi_J$ of the Levi, extended from $W_J$.
Both its standard and its costandard filtrations have one term for
each $w\in W_J$. The map $\Xi\to\Xi_J$ is restriction to
$\mathfrak Z_J$. The coalgebra maps of $\Xi_J$ correspond to the
maps in Lemma~\ref{lem:even-incidence}. They are preserved by direct
image for the central quotient $H\to H/Z(H_{\rm der})$.
\end{lemma}

\begin{proof}
\cite[Lemma~3.11]{DY26a}.
\end{proof}

\begin{proposition}\label{prop:hecke}
The simple tiltings are self-adjoint. There are triangles
\begin{equation}\label{eq:xi}
 \Delta_s\longrightarrow\Xi_s\xrightarrow{\varepsilon_s}\one\longrightarrow,
 \qquad
 \one\xrightarrow{\eta_s}\Xi_s\longrightarrow\nabla_s\longrightarrow .
\end{equation}
Here $\varepsilon_s\eta_s$ is a unit times the root equation
$1-e^{\beta^\vee}$ for $s=s_\beta$. One has
$\Delta_x\Delta_y\simeq\Delta_{xy}$ when $\ell(xy)=\ell(x)+\ell(y)$,
and $\Xi_s\Delta_s\simeq\Xi_s$. Products of simple tiltings are
tilting. Furthermore
$\RHom_{\Hcal}(\Delta_z,\nabla_w)=0$ for $z\ne w$, with value $R$ in
degree zero for $z=w$.
\end{proposition}

\begin{proof}
\cite[Proposition~3.12]{DY26a}.
\end{proof}

\begin{lemma}\label{lem:even-words}
Maps between convolution products of simple and parabolic tiltings
are concentrated in degree zero and finite free over the output Cartan.
Each $\Xi_J$ is a retract of a finite sum of products of simple tiltings.
\end{lemma}
\begin{proof}
Filter the source by standards and the target by costandards. By
Proposition~\ref{prop:hecke} each pair contributes zero or one copy of
$R$ in degree zero. The resulting extensions split over $R$. For a
reduced expression of $w$, the product of simple tiltings contains
one top standard of position $w$, with all other terms in smaller
positions, by \eqref{eq:xi} and length additivity. Induction therefore
recovers the standards. These generate the compact category, by
restriction to successive cells and extension by zero of the regular
system on each cell.

Include the $\Xi_J$ in the additive category of products. By concentration
in degree zero the functor from its bounded homotopy category is fully
faithful. Indeed truncation of the complexes of maps at degree zero
followed by projection to $H^0$ respects composition and gives
quasi-isomorphisms. Generation now expresses $\Xi_J$ as a retract of a
bounded complex of sums of simple products. The retraction maps can be
taken to be chain maps. Their composite is the identity already on the
term of degree zero, since $\Xi_J$ occupies just this degree.
\end{proof}

For $I$ the type of a minimal real parabolic of $H_\xi$, let $w_I$
be the longest element of $W_I$ and let $\delta=w_I\theta$.
On the closed orbit the Galois action on the lattice in the chosen
Borel coordinates is $\delta$. Indeed conjugation sends the Borel to
its opposite in the compact derived Levi. Let $X_{\rm a}$ denote the
regular system of this orbit extended by zero, without a shift. Let
$A=\C[\Lambda^\delta]$.

\begin{lemma}\label{lem:real-generate}
The objects $\Delta_w X_{\rm a}$ for $w\in W$ compactly generate
$\Acal_\xi$. One has $\REnd(X_{\rm a})=A$ in degree zero.
\end{lemma}

\begin{proof}
\cite[Lemma~2.5]{DY26a}.
\end{proof}

\subsection{Generalized monodromy and partial flags}\label{sec:partial}

Fix $t\in T$ and write $\mi\subset Z$ for the ideal of its $W$-orbit.
Throughout the paper let
$\mathcal A^{\rm ord}=\bigoplus_{\xi\in\Theta}\Acal_\xi$ without
periodization. An object has generalized monodromy $t$ if it
vanishes upon inverting any generator of $\mathfrak n_t\subset R$.
This means on each stratum that every cohomology vector is killed
by a power of $\mathfrak n_t$, since localization is flat and the
stratum tests are conservative. Write $\mathcal C_t$ for this
localizing subcategory. We use the ordinary presentable category
of sheaves on a quotient stack, computed by descent on the action
nerve. This convention matters even for a classifying stack.

Let $J$ be a subset of the simple roots of $G$ such that
$\gamma(t)=1$ for $\gamma\in J$. We allow $J=\varnothing$.
Let $M_t=Z_G(t)$, let $P_J\supset B$ be the corresponding
parabolic, and define
\begin{equation}\label{eq:abv-J}
 \mathcal Y_{t,J}
   =\coprod_{\substack{s\in G\tau,\ s^2=t\\\mathrm{mod}\ M_t}}
       [\,Z_G(s)\backslash M_t/(M_t\cap P_J)\,],
 \qquad \mathcal D_{t,J}=\Shv(\mathcal Y_{t,J}).
\end{equation}
The group $Z_G(s)$ acts on the left. We use
$\mathcal Y_t,\mathcal D_t$ for $J=\varnothing$. Write
$f_J:\mathcal Y_t\to\mathcal Y_{t,J}$ and
$f_{JL}:\mathcal Y_{t,J}\to\mathcal Y_{t,L}$ for forgetting flags
when $J\subset L$. In particular $f_L=f_{JL}f_J$.
For a regular infinitesimal character one uses the full-flag
stack, as in \cite[Proposition~4.1]{BCHN25} in the adjoint
convention. For a singular character one can choose a chamber
for which the roots vanishing on it are generated by a simple
subset $J$. Indeed a generic real linear combination of its real
and imaginary parts vanishes on precisely those roots. Moving
that combination to a chamber closure makes the subsystem
standard. The convention relating the infinitesimal character
to $t$ is given in \eqref{eq:HC-log}. The central factor in that
formula has no effect on any of the root equations.

For the corresponding operation on the real side, return to the
projection $p_J:X_B\to X_J$ of Section~\ref{sec:even-kernels}. Use the algebra on $C_J$ given by
the monad $p_J^!p_{J*}$ for $p_{J*}\dashv p_J^!$. Its product
uses the trace $p_{J*}p_J^!\to\id$. This specifies which of the two
adjunctions of Lemma~\ref{lem:even-incidence} is intended. The adjunction $p_J^*\dashv p_{J*}$ gives a
coalgebra on the same kernel.
The algebra is defined already on ordinary coherent kernels. The
maps are the unit on the diagonal and integration in the middle
flag of a triple, with the trivialization of relative duality in
that lemma. They satisfy the identities by the adjunction on
each incidence diagram. Transport this algebra to $\Xi_J$ by
Theorem~\ref{thm:even-dt} and Lemma~\ref{lem:par-tilt}. It belongs
to the finite category since that category is full and closed
under convolution. For $J\subset L$ the unit for the projection
$r:X_J\to X_L$ gives a map of algebras
\begin{equation}\label{eq:algebra-tower}
 p_J^!p_{J*}\longrightarrow p_J^!r^!r_*p_{J*}=p_L^!p_{L*}.
\end{equation}
Compatibility with product follows by canceling the inserted unit
against the trace for $r$. For three projections this is insertion
of two units in the composite adjunction.

Let $\mathcal C_{t,J}$ be the category of $\Xi_J$-modules in
$\mathcal A^{\rm ord}$ whose underlying object has generalized
monodromy $t$. In particular $\mathcal C_{t,\varnothing}=\mathcal C_t$.
We refer to extension along \eqref{eq:algebra-tower} as translation
to the partial flag. Its right adjoint is restriction. This specifies
our singular category and its translation functors entirely on the
geometric side. After constructing the grading we will identify
this monad by localization in Theorem~\ref{thm:HC-graded}.

\section{The endomorphism algebra at a generalized character}\label{sec:completed}

Our calculation has two stages. First we choose generators whose ordinary
real endomorphisms are concentrated in degree zero. After completing, the
same endomorphisms can be calculated on a union of symmetric flag varieties.
There the natural grading is an Ext grading. To keep track of the algebra
structure it is important to follow maps between products throughout
the comparison.

\subsection{The closed orbit and its Hecke translates}\label{sec:generator}

All tensor products of complexes and fiber products of stacks are
derived. Let $u$ be the positive generator of $H^2(BS^1;\C)$,
$P=\C[u,u^{-1}]$, and $\Dcal_\per=\Dcal\otimes_\C\Mod(P)$ for a
presentable $\C$-linear stable category $\Dcal$. For a stack $V$
with rotation let
\[
 \Tcal(V)=\Ind\big(\Coh(V)^{S^1}
         \otimes_{\Perf(\C[u])}\Perf(P)\big).
\]
We take invariants on bounded coherent complexes and invert $u$
before taking the ind-completion, as in
\cite[Definitions~A.7--A.8]{BCHN25}.

Let $V_G=[G\tau/G]\dprod_{[G/G]}X_B$. Its points are pairs $(a,F)$ with
$a\in G\tau$ and $a^2\in F$, up to conjugation. The maps to $[G/G]$ are
the square and the forgetful map. The mark is the image of the square
in the Cartan of $F$. Boundary rotation has closing gauge $a^2$.
For a Levi $L_I$ define $V_{L_I}$ in the same way, using the geometric
extension of the Levi. Below $I$ always denotes the type of a minimal
real parabolic of a given inner form. It is unrelated to the subset $J$
specifying a singular character.

We recall the coordinates on the conjugate pairs of flags. They will
also be used in comparing the supports of individual objects.

Fix a pinning. For a Weyl element $w$ let $n_w$ be its Tits lift.
The lift of a simple reflection $s_\gamma$ has square $\gamma^\vee(-1)$.
In a reduced word, cancelling the last letter against its copy in the
inverse word gives this square conjugated by the preceding prefix.
The roots obtained in this order are the inversions of $w^{-1}$, so
\begin{equation}\label{eq:tits}
 n_w n_{w^{-1}}=
 \prod_{\gamma>0,\ w^{-1}\gamma<0}\gamma^\vee(-1)
 = r_G/w(r_G).
\end{equation}

We use the same convention for $H$. If $F$ and $aF$ have relative
position $z$, then $a$ exchanges the two flags precisely when $a^2$
preserves $F$. Let $S_z$ be the quotient by $G$ of the space of such
pairs with their exchanging element, imposing the interchange on the
orbit of pairs. We will also use the version with an even element
fixing both flags.

\begin{lemma}\label{lem:intrinsic}
Let $J_z=B\cap{}^z B=T U_z$. In the odd case the possible positions are
$z\theta(z)=1$, and then $a_z=r_G^{-1}n_z\tau$ has square one. In the
even case all positions occur and we let $a_z=1$. In the two cases let
$\epsilon=z\theta$ and $\epsilon=1$, respectively. Then
\[
 S_z=[J_z a_z/J_z]\longrightarrow [Ta_z/T]
       \simeq Y_\epsilon\times B D_\epsilon,\qquad
 D_\epsilon=T^\epsilon,\qquad Y_\epsilon=T/(1-\epsilon)T .
\]
The last isomorphism uses a splitting of the quotient of tori. The
closing gauge on the torus is $t\epsilon(t)$ in the odd case and $t$
in the even case.
\end{lemma}

\begin{proof}
Interchange inverts the position and odd translation applies $\theta$.
For $z\theta(z)=1$, use $\theta(n_z)=n_{z^{-1}}$ and \eqref{eq:tits} to get
$a_z^2=r_G^{-1}z(r_G)^{-1}(r_G/z(r_G))r_G^2=1$.
This element interchanges the two Borels $B$ and $ {}^z B$. The even
identity fixes the pair. The orbit map of $G$ to the orbit of this pair
is smooth with stabilizer $J_z$, so the transport equation on the
orbit has ordinary smooth fiber $J_z a_z$. Conjugating by a change of
frame gives the quotient in the statement. On dividing out $U_z$ the
action is $t\mapsto h t\epsilon(h)^{-1}$. Its stabilizer and orbit space
give the two factors. A splitting exists since the quotient of the character
lattice by the saturated sublattice of invariants is free. Projection
of the transport to the torus gives the displayed gauges.
\end{proof}

For a simple reflection $s$ let $\gamma_s$ denote its root on the dual
group. Write $\Phi_I$ for the roots of the compact derived Levi on the
real side. If $M$ is the corresponding standard Levi of $H$, the cocycle
$(2\rho_M^\vee)(i)^{-1} n_{w_I}$ and the ordered pair of opposite
standard Borels fix the origin of the following parametrization.

\begin{lemma}\label{lem:labels}
Let $I$ be $\theta$-stable and assume that $\delta=w_I\theta$ acts by $-1$
on $\Phi_I$. The pure labels with minimal parabolic of type $I$ correspond
bijectively, with this origin, to
\begin{equation}\label{eq:sign}
 \{\chi\in X^*(\pi_0(T^\delta)):
           \chi(\gamma_s^\vee(-1))=-1\text{ for all }s\in I\}.
\end{equation}
For $I=\varnothing$ this is the entire character group.
\end{lemma}

\begin{proof}
\cite[Lemma~2.1]{DY26a}.
\end{proof}

Fix the label $\xi$ and the resulting character $\chi_\xi$.
Let $e_\xi$ be the clean extension from the opposite position of the
regular coefficient with stabilizer character $\chi_\xi$ in $V_{L_I}$.
Here regular means the structure sheaf on $T/(1-\delta)T$, and clean
means that the extension has no contribution on the boundary. The
construction and cleanness are given in \cite[Proposition~4.6]{DY26a}.
For the closed real object $X_{\rm a}$ of Section~\ref{sec:real} the
corresponding spectral object is defined by
\begin{equation}\label{eq:parabolic-seed}
 V_{L_I}\xleftarrow{q} V_{P_I}\xrightarrow{k} V_G,\qquad
 X_{\rm s}=k_*q^*e_\xi .
\end{equation}
The middle stack requires the odd element to preserve the $I$-parabolic of
the flag and imposes the square equation inside that parabolic. The map $q$
passes to its Levi and $k$ remembers the full pair in $G$. The lift in the
Levi is $\tau_{L_I}=(r_G/r_{L_I})^{-1}\tau$.

Fix one reduced expression $\mathbf w$ for each $w\in W$, including the
empty expression, and let
\begin{equation}\label{eq:gens}
 U_X=\bigoplus_{w\in W}\Xi_{\mathbf w}X,\qquad
 B_X=H^0\REnd(U_X).
\end{equation}
For a word $L$ let $L^\vee$ be the reversed word with the adjunctions of
Proposition~\ref{prop:hecke}.

Write $U_{\rm a}$ and $U_{\rm s}$ for the sums of these generators over
all labels. A word denotes a product of simple averages, including the
empty product. On the spectral side we use the kernels $C_s$.
Adjunction gives
\begin{equation}\label{eq:adj}
   \RHom(KX,LX)\simeq\RHom(L^\vee KX,X).
\end{equation}
We state the two results about words used in this paper. The first
controls the degrees of the maps and the second controls composition.

\begin{corollary}\label{cor:words}
The objects $U_{\rm a}$ and $U_{\rm s}$ are compact generators of
$\mathcal A^{\rm ord}$ and $\Tcal(V_G)$, respectively. For arbitrary
words $K,L$ the maps from $KX_{\rm a}$ to $LX_{\rm a}$ are concentrated
in degree zero and finite over $Z$. On the spectral side they are finite
over $Z$ in degree zero and vanish in all odd degrees. Distinct labels
are mutually orthogonal on both sides.
\end{corollary}

\begin{proof}
\cite[Theorem~5.1, Lemma~5.3 and Corollary~5.4]{DY26a}.
\end{proof}

\begin{lemma}\label{lem:system-colors}
Use as kernel objects the chosen reduced products $\Xi_{\mathbf w}$,
and as module objects their translates of the $X_{\rm a}$ for all
labels, omitting zero objects. Use the same lists with $C_s,X_{\rm s}$
on the other side. Each allowed product is a retract of a finite sum of
listed objects, with the last input a module object for module output.
The spaces of degree-zero maps from products to listed objects agree
under these identifications, compatibly with substitution of maps,
the units and the Cartan actions.
\end{lemma}

\begin{proof}
\cite[Lemmas~7.9 and~9.28]{DY26a}.
\end{proof}

\subsection{Central completion and the constant flags}\label{sec:complete-convolution}

Let $\Gamma_\mi$ denote the right adjoint projection onto objects with
generalized central character $Wt$. This projection is computed by tensoring
the fibers of localization at a finite set of generators of $\mi$. It
preserves colimits, but it need not preserve compact objects. This is
why endomorphisms of its values involve completion.

\begin{lemma}\label{lem:torsion-end}
Let $\Dcal$ be a presentable stable $Z\otimes P$-linear category and let $M$ be compact.
Assume that $H^i\REnd(M)$ is finite over $Z$ for $i=0,1$. Let $\Gamma_\mi$ be the right
adjoint projection to the subcategory of objects vanishing after inverting any generator
of $\mi$. The algebra map induced by the projection satisfies
\[
 H^i\REnd(\Gamma_\mi M)
   \simeq H^i\REnd(M)\otimes_Z\widehat Z_\mi
\]
in every degree, with the original map given by completion.
\end{lemma}

\begin{proof}
Write $\mi=(z_1,\ldots,z_a)$ and let $K_n$ be the tensor product over $Z$ of the
complexes $[Z\xrightarrow{z_j^n} Z]$ in degrees $-1,0$. The map $K_{n+1}\to K_n$
uses multiplication by $z_j$ in degree $-1$ and the identity in degree zero on each
factor. The colimit of the duals is the tensor product of the fibers of
$Z\to Z[z_j^{-1}]$. Hence
$\Gamma_\mi M=\colim_n K_n^\vee\otimes_Z M$. Indeed this object is torsion, and the
cone of its map to $M$ is built from localizations, which receive no maps from torsion
objects. Adjunction and the dualizability of $K_n$ give
\[
 \RHom(\Gamma_\mi M,\Gamma_\mi M)
 \simeq \lim_n\bigl(K_n\otimes_Z\REnd(M)\bigr).
\]
The map from $\REnd(M)$ comes from the degree-zero inclusions.

For a finite $Z$-module $L$, the inverse systems $H^{-i}(K_n\otimes_Z L)$ are
pro-zero for $i>0$. To see this, fix $n$ and let $C$ be the cycles in degree $-i$
of $K_n\otimes_Z L$, a submodule of $L^{\binom ai}$. The image from level $n+b$ lies
in $C\cap\mi^b L^{\binom ai}$. By Artin--Rees this lies in $\mi^{b-c} C$ for a
constant $c$ independent of $b$. Every $z_j^n$ is null-homotopic on $K_n$, so for
$b$ large this image consists of boundaries. In degree zero we obtain the quotients
by $(z_1^n,\ldots,z_a^n)$, cofinal with the $\mi$-adic quotients. Now filter by the
Koszul degrees and apply this calculation to each $H^j\REnd(M)$. There are only
$a+1$ columns even for a periodic complex. The inverse systems of the other columns
are pro-zero, the quotient column has surjective transition maps, and the derived
inverse limit has the claimed cohomology. The isomorphism respects products since
multiplication is $Z$-bilinear and continuous for the $\mi$-adic filtrations in
each variable, and the original cohomology is dense.
\end{proof}

Let $\Dcal(X)$ denote the presentable category of $D$-modules on a
smooth quotient stack $X$, with smooth descent and extraordinary
inverse images. For the chosen representative $b_0=t$ of $Wt$ let
\[
 D=Z_G(b_0),\qquad F=\Bcal_G^{b_0},\qquad
 E_j=[F^j/D],\qquad A_j(s_0)=[F^j/Z_G(s_0)] \quad (j\geq1),
\]
where $s_0^2=b_0$ and we take one representative per $D$-class.
Write $Q_b=E_1$. In the formulas below the subscript $0$ on a
$D$-module category denotes the trivial character for the closure
$D_0$ of the group generated by $b_0$ in the inertia. The same
convention applies to $Z_G(s_0)$. We will use the functors
\begin{equation}\label{eq:chain-action}
 (K_1,\ldots,K_a,L)\longmapsto
  (p_0)_*\, d^!(K_1\boxtimes\cdots\boxtimes K_a\boxtimes L),
 \qquad
 A_{a+1}(s_0)\xrightarrow{d} E_2^a\times A_1(s_0).
\end{equation}
Here $d$ takes the consecutive pairs $(F_{i-1},F_i)$ and the last flag
$F_a$, and $p_0$ keeps the first flag. For multiplication of $a\geq1$
kernels use $E_{a+1}\to E_2^a$ and the projection to the first and last
flags. The unit is the direct image of the dualizing object of $Q_b$
on the diagonal. We take products and direct images on stacks with
the extraordinary inverse image convention.

\begin{theorem}\label{thm:local-actions}
There are simultaneous equivalences
\begin{equation}\label{eq:completed-modules}
 \begin{aligned}
 \Gamma_\mi\Tcal(\mathfrak Z)&\simeq\Dcal(E_2)_{0,\per},\\
 \Gamma_\mi\Tcal(V_G)&\simeq
          \bigoplus_{s_0^2=b_0\,/\,D}\Dcal(A_1(s_0))_{0,\per}.
 \end{aligned}
\end{equation}
Here the index denotes $D$-conjugacy classes of square roots in the
odd component. The first equivalence is monoidal and the second
intertwines its action with \eqref{eq:chain-action}. The projection
$\Gamma_\mi$ is compatible with the products, with the projected unit
as unit in the torsion category. The unit comparison is induced by
the symmetric monoidal comparison on the single-flag diagonal.
There are finitely many $D$-classes of such roots. The correspondence
for forgetting a flag refinement takes proper direct image and its
right adjoint to the same operations on the fixed flags. It preserves
the units and counits for these operations.
\end{theorem}

\begin{proof}
\cite[Lemmas~9.4, 9.5, 9.7, 9.19--9.21 and Theorem~9.22]{DY26a}.
\end{proof}

\begin{lemma}\label{lem:t-summand}
On the constant flag stacks in Theorem~\ref{thm:local-actions},
the summand of mark $t$ is $\mathcal Y_t$. The trivial-character
projection for the closure of the boundary turn is the identity
on this summand. Forgetting the refinement of type $J$ on the
summand is $f_J$. This map is smooth, proper and surjective with
fiber $P_J/B$. The operations $C_J$ and
\eqref{eq:algebra-tower} there are the monads $f_J^!f_{J*}$
and the maps obtained by inserting the units for $f_{JL}$.
\end{lemma}
\begin{proof}
Take the semisimple square to be $t$. Each flag containing $t$
admits a maximal torus containing $t$. Moving the pair of a flag
and such a torus to $(B,T)$ carries the element to its marking.
Thus flags of mark $t$ form $M_t/(M_t\cap B)$. The analogous
condition on a partial flag remembers the $W_J$-orbit of
the mark. This orbit is the singleton $\{t\}$. The element
$t$ is central in the standard Levi of $P_J$, so all refinements
of this partial flag are fixed and have mark $t$. This proves
the description of $f_J$. There are finitely many square roots up
to conjugation by $M_t$ by Theorem~\ref{thm:local-actions}. Dividing the
flag spaces by the stabilizers of these roots gives \eqref{eq:abv-J}.

We check the character assertion on a flag $F$ of the full stack.
Let its partner be $sF$. After moving the pair to the position of
Lemma~\ref{lem:intrinsic}, the element $s$ belongs to $J_z a_z$.
We can conjugate it by $U_z$ to $t'a_z$ with $t'\in T$.
Indeed its cyclic closure is diagonalizable since $s^2$ is
semisimple. In the semidirect product of $U_z$ with
$\langle T,a_z\rangle$, its projection is injective and the
remaining map to $U_z$ is a cocycle. In each vector quotient of
a characteristic central series an affine action of a diagonalizable
group has a fixed point, by exactness of invariants. Successively
conjugating by lifts of these points gives the assertion. Now
$a_z^2=1$ and
\[
             (t'a_z)^2=t'\epsilon(t')\in (T^\epsilon)^\circ,
             \qquad \epsilon=z\theta .
\]
This connected torus fixes the flag and centralizes $t'a_z$.
Consequently the turn belongs to the identity component of the
stabilizer at every flag. On forgetting a refinement its image
still lies in that component. Stabilizers act on the cohomology
of equivariant fibers through their component groups. These fibers
detect the character projector, proving the assertion.

On the coherent side the summand of a mark is obtained by the
idempotent of $R\otimes_Z\widehat Z_\mi$ for that mark. Indeed on
each bounded coherent complex supported over a given marked point,
a power of its maximal ideal kills each cohomology sheaf. The same
assertion with some larger power holds for the complex by a finite
Postnikov filtration. Thus the projectors act by zero or one there.
Such complexes generate the corresponding supported categories.
Theorem~\ref{thm:local-actions} identifies the maps of the formal
diagrams with the projections of fixed flags. We spell out the
orientation and the trace, since the algebra maps use both.

First fix the orientation on the classical map
$p_J:[B/B]\to[P_J/P_J]$, and likewise on $[P_J/P_J]\to[P_L/P_L]$.
Let $T_f$ be the relative tangent bundle of the underlying flag
projection $f$, of rank $d$. At a loop of holonomy $h$ a displacement
of the flag must agree with its transport by $h$. The derived equalizer
has relative tangent complex $[T_f\xrightarrow{1-h}T_f]$ in degrees
zero and one. Its virtual rank is zero, and evaluation trivializes
$\det(T_f^\vee)\otimes\det(T_f^\vee)^{-1}$. Changes of frame act on
both copies alike, in particular the closing arrow $h$ of rotation.
This gives the equivariant trivialization on the classical quotient,
where isomorphisms of lines form a discrete space. Pull it back by
derived base change along the square map $s\mapsto s^2$ and restrict
to the formal diagram, as in \cite[Lemmas~3.7 and~9.21]{DY26a}.
For a composite the relative tangent sequence gives the same
evaluation. Interchanging blocks of
ranks $d,e$ contributes $(-1)^{de}$ in each copy, with product
one. This explains the identification of the two pullbacks on
loops. On the fixed flags of mark $t$ all refinements in the fiber
are fixed, as proved above. Thus $f$ restricts to a smooth proper
projection of the same relative dimension $d$. On the right
$D$-module side its extraordinary inverse image retains the
relative volume and shift $[d]$.

Write $\eta_f,\varepsilon_f$ for the unit and counit of
$f_*\dashv f^!$. Use the mate of the inverse-image comparison
for the direct-image comparison. By the two triangle identities
the resulting adjunction carries $\eta_f$ and $\varepsilon_f$
to the corresponding unit and trace. For $f$ followed by $g$,
in the transitivity identifications this says
\[
 \eta_{gf}=(f^!\eta_g f_*)\circ\eta_f,\qquad
 \varepsilon_{gf}=\varepsilon_g\circ(g_*\varepsilon_f g^!).
\]
Indeed the first map inserts the two adjunctions in order and
the second removes them in reverse order. The two trace maps
satisfy the triangle identities with this unit by cancellation
of the middle pair. Thus $f^!\varepsilon_f f_*$ is the same
multiplication on both sides. For $f=f_J$ and $g=f_{JL}$ the
insertion $f^!\eta_g f_*$ is the algebra map to the monad for
$f_L=gf$. This proves the assertion for every nested pair.
\end{proof}

\subsection{The two calculations of the algebra}\label{sec:two-calculations}

For the generators of \eqref{eq:gens}, summed over the pure labels, let
$U_J=\Xi_J U_{\rm a}$ be the free module and let
$B_J=\End_{\Xi_J}(U_J)$ in ordinary degree zero. We keep the
multiplication by composition, so that the modules obtained by
mapping out of $U_J$ are right modules. Write $e_t$ for the
projector of the mark $t$ at $\mi$. It is the projector in the
finite product decomposition
$R\otimes_Z\widehat Z_\mi=\prod_{t'\in Wt}\widehat R_{t'}$.
This follows by applying the Chinese remainder theorem to the
powers of the finitely many maximal ideals over $\mi$, whose
intersection is the radical of $\mi R$.

\begin{lemma}\label{lem:singular-algebra}
The category of $\Xi_J$-modules in $\mathcal A^{\rm ord}$ is
equivalent to $\Mod(B_J)$, for an ordinary algebra finite over
$Z$. The projector $e_t$ on the completed free module is central
in the completed algebra. With
\[
                  B_{t,J}=e_t(B_J\otimes_Z\widehat Z_\mi)
\]
the subcategory $\mathcal C_{t,J}$ is equivalent to the modules
over $B_{t,J}$ with $\mi$-power torsion cohomology. For $J\subset L$
translation is extension of scalars for $B_{t,J}\to B_{t,L}$.
\end{lemma}
\begin{proof}
The forgetful functor on modules is conservative and preserves
colimits, since the monad preserves them. Thus the free module on
$U_{\rm a}$ is a compact generator by Corollary~\ref{cor:words}.
The complex of maps out of it into itself is
$\RHom(U_{\rm a},\Xi_J U_{\rm a})$. Lemma~\ref{lem:even-words}
expresses $\Xi_J$ as a retract of a finite sum of words.
Apply \eqref{eq:adj} to each summand of $U_{\rm a}$ and the corresponding
product of words. Corollary~\ref{cor:words} gives concentration in degree
zero and finiteness over $Z$. Truncation and mapping out
of the generator give the claimed presentation.

On $C_J$ the two actions of $R^{W_J}$ agree. Both are functions
of the image in the Levi adjoint quotient, as is seen on the
two-flag incidence by projecting to the common partial flag.
Alternatively they agree on the regular semisimple open and the
kernel is flat over the Cartan. This equality holds as a map of
ordinary kernels and hence on $\Xi_J$. The action is therefore
central on the free endomorphism algebra. Since $W_J t=t$,
the projector $e_t$ belongs to the completion of $R^{W_J}$
over $Z$, by averaging. For a module of generalized orbit
$Wt$ the projector cuts out exactly the generalized mark $t$.
Indeed on cohomology this is the primary decomposition on the
submodules killed by powers of $\mi$. The free-module adjunction
computes the action on the test of the underlying object through
the same invariant functions. Vanishing after localization is
detected by that test, since $U_{\rm a}$ is a compact generator.

Here and below we use the following elementary completion argument.
For an ordinary algebra $B'$ finite over a central noetherian ring
$Z'$ and a maximal ideal $\mathfrak a$, extension to
$B'\otimes_{Z'}\widehat Z'_{\mathfrak a}$ gives an equivalence
on modules with $\mathfrak a$-power torsion cohomology.
Flatness of noetherian completion reduces the unit and counit to
ordinary tensor products on cohomology. There they are isomorphisms
on modules killed by $\mathfrak a^n$ because the quotient rings
agree, and then on their filtered unions. This also proves the
assertion for unbounded complexes. Apply it with $Z'=Z$ and
project by $e_t$.

Finally, extension of a free module along \eqref{eq:algebra-tower}
is free on the same object, by adjunction. Thus the translation
functor takes $U_J$ to $U_L$ and acts on endomorphisms by the map
induced by \eqref{eq:algebra-tower}. This determines extension of
scalars on modules by the free bar resolution. The maps respect
$Z$ and take the projector of the singleton $t$ to the same
projector, since $W_Lt=t$. This proves the last claim, with
restriction as the indicated right adjoint.
\end{proof}

We recall the form of Riemann--Hilbert used below.
\begin{theorem}\label{thm:rh}
For a smooth complex algebraic variety the de Rham functor identifies
bounded regular holonomic complexes with bounded algebraically
constructible complexes of complex vector spaces, compatibly with
duality, direct images and inverse images.
\end{theorem}
\begin{proof}
See \cite[Sections~7.1--7.2, Theorem~7.2.2]{HTT08}.
\end{proof}

On a quotient of a smooth variety by a smooth group we apply this result
on the action nerve. The derived de Rham functor gives a map of mapping
complexes compatible with composition. It is a quasi-isomorphism on each
level by the theorem applied to all shifts. Taking the limit gives the
equivariant comparison on these objects. We use the isomorphisms for
smooth inverse images in descent, with the relative dimension shift
when passing between the two inverse image conventions.

We will use both adjunction maps for an open immersion $j_0$ applied to
a bounded regular holonomic complex $L_0$ on the open, also when the
other argument of the adjunction is unbounded. Here are details for the
less direct map out of $j_{0!}L_0$. On a smooth scheme write
$j_{0!}L_0=\mathbb D j_{0*}\mathbb D L_0$, with $\mathbb D$ the
$D$-module duality. For a coherent complex in the other argument, duality,
restriction of duals and the right adjunction give the left adjunction.
Both $L_0$ and $j_{0!}L_0$ are compact on these schemes. Indeed a coherent
complex on a smooth affine chart has a finite resolution by finitely
generated projectives over the differential operators, by finite global
dimension, and one can use a finite affine cover. Such complexes generate
the presentable category. This extends the formula to arbitrary targets.
The maps are compatible with smooth base change and thus descend on the
nerve. For free periodizations one can apply the underlying adjunction
after forgetting the $P$-module structure. The ordinary direct image along
an open of this kind commutes with sums, as can be checked on the same
charts by a finite affine cover of the open. Hence the direct image of
a free periodization is the free periodization of the direct image.

\begin{lemma}\label{lem:word-ic}
On the full flag quotients in Theorem~\ref{thm:local-actions}, the
image of the projection of each $X_{\rm s}$ is a finite sum of
periodized shifts of equivariant intersection complexes, supported
over odd-stable partial flags of type $I$. The same description as
a sum of shifts holds for each word applied to $X_{\rm s}$.
\end{lemma}

\begin{proof}
\cite[Lemmas~9.11 and~9.13]{DY26a}.
\end{proof}

\begin{lemma}\label{lem:prodperiod}
For bounded regular holonomic complexes $L,L'$ on the smooth quotient
stacks above, let $M=\RHom(L,L')$ and $v=u^{-1}$. The complex of maps
between their free periodizations is
\begin{equation}\label{eq:multi-period}
 \RHom(L\otimes P,L'\otimes P)
      \simeq \left(\lim_l M\otimes_\C\C[v]/(v^l)\right)[v^{-1}].
\end{equation}
Its cohomology in degree $i$ is
$\prod_{n\in\Z}\Ext^{i+2n}(L,L')u^{-n}$, with composition by
multiplication of series.
\end{lemma}
\begin{proof}
By adjunction we may map from $L$ to the sum of all the shifts
$L'[2n]u^{-n}$. This sum agrees with the product. Indeed on each
smooth affine chart of the action nerve the summands have bounded
cohomology, shifted by $2n$. Only finitely many contribute to any
one degree. Products are exact for modules over the affine ring of
differential operators. The levelwise products therefore agree with
the sums, and are compatible with the descent maps since those
preserve the sums. Mapping from any descent object into the resulting
diagram and taking the limit shows that it represents the product.
Mapping from $L$ now gives the asserted product of groups.

For the nonnegative powers of $v$ the same argument expresses the
product as the inverse limit of the truncations modulo $v^l$.
Localizing at $v$ permits finitely many negative powers. Since $M$
is bounded below in cohomology, this restriction loses no cohomology
in a fixed degree. Composition at finite level is polynomial
multiplication with composition of the coefficients. A coefficient
in a fixed degree receives only finitely many contributions after
localization, again by boundedness below. The same calculation works
for the substitution of maps under \eqref{eq:chain-action}, since
all the projections are proper and the matching pullbacks take the
complexes in question to bounded regular holonomic complexes.
\end{proof}

By Lemma~\ref{lem:word-ic} choose an ordinary bounded complex
$L_t$ of equivariant sheaves on $\mathcal Y_t$, a sum of shifted
intersection complexes, whose periodization corresponds to
$e_t\Gamma_\mi U_{\rm s}$. We use the same notation for its regular
holonomic realization. Let
\[
 L_{t,J}=f_{J*}L_t,\qquad
 E_{J,n}=\Ext^{2n}_{\mathcal Y_{t,J}}(L_{t,J},L_{t,J}),\qquad
 E_J=\bigoplus_{n\in\Z} E_{J,n}.
\]
The parameter $t$ in $E_J$ is fixed. These Ext groups are ordinary
equivariant Ext groups. Theorem~\ref{thm:rh} identifies the two
realizations on these bounded objects.

\begin{proposition}\label{prop:recovered-degrees}
The odd Ext groups of $L_{t,J}$ vanish. There are isomorphisms of
ordinary algebras
\begin{equation}\label{eq:recovered-degrees}
              B_{t,J}\ \simeq\ \prod_{n\in\Z} E_{J,n}.
\end{equation}
They take the maps for $J\subset L$ to direct image by $f_{JL}$.
The object $L_{t,J}$ generates the ordinary presentable category
of $D$-modules on $\mathcal Y_{t,J}$ under colimits and cones.
\end{proposition}
\begin{proof}
For a free-module endomorphism use its adjoint $g:U_{\rm a}\to
\Xi_J U_{\rm a}$. Composition with the map corresponding to $g'$
uses the composite
\[
 U_{\rm a}\xrightarrow{g'}\Xi_J U_{\rm a}
       \xrightarrow{\Xi_J(g)}\Xi_J\Xi_J U_{\rm a}
       \xrightarrow{\rm mult}\Xi_J U_{\rm a}.
\]
Lemma~\ref{lem:system-colors} identifies this rule with the rule
on spectral words, since it preserves substitution and all maps of
kernel retracts. In particular it identifies the unit, multiplication
and \eqref{eq:algebra-tower}. This step only uses the comparison on
degree-zero maps.

Apply $\Gamma_\mi$ to the spectral calculation. By
Lemma~\ref{lem:torsion-end} on the direct sum of source and target,
the groups are now completed at $\mi$. Composition and the displayed
multiplication are the completed operations, by the projection formula
in Theorem~\ref{thm:local-actions}. Project to $e_t$ in the source
and target. The projector commutes with the monad, by the
$W_J$-invariance used in Lemma~\ref{lem:singular-algebra}.
By Lemma~\ref{lem:t-summand} the resulting complex of maps is
\[
 \RHom\big(L_t\otimes P,f_J^! f_{J*}(L_t\otimes P)\big)
       \simeq\REnd(L_{t,J}\otimes P)
\]
in the ordinary presentable $D$-module categories extended to $P$.
Proper direct image commutes with this extension. The multiplication
becomes composition by the same free-module formula for
$f_{J*}\dashv f_J^!$. Inserting the unit for $f_{JL}$ gives exactly
the direct image of an endomorphism.

On the real side of this calculation the groups in degrees zero and
one were $B_{t,J}$ and zero. On the last displayed right side
the calculation of Lemma~\ref{lem:prodperiod} gives in degree $i$
the product of the ordinary Ext groups in degrees $i+2n$,
with factors $u^{-n}$. The product here comes from mapping into all shifts of
the target. No grading on the real algebra has been assumed.
Thus every odd group is zero and the even product gives
\eqref{eq:recovered-degrees}, with multiplication of series.
The distinction between a product and a sum matters here.
A single endomorphism can have infinitely many nonzero
coefficients. If $E_{J,n}=0$ for $n<b$, the coefficient of index
$m$ in the composite of two endomorphisms $a$ and $a'$ is the finite
sum $\sum_{b\leq n\leq m-b}a_n\circ a'_{m-n}$. Such a bound $b$
exists by boundedness of the two inputs.

Finally $\Gamma_\mi$ preserves colimits by its Koszul formula
and is the identity on its image. Hence its value on a generator
generates the torsion category. The same applies to $e_t$.
Theorem~\ref{thm:local-actions} and Lemma~\ref{lem:t-summand}
therefore give generation by $L_t\otimes P$
in the whole periodic category at the mark $t$. Apply restriction of
scalars to the free periodization of an arbitrary object. The
restriction is a sum of even shifts including the object itself.
This proves ordinary generation by $L_t$. The right adjoint $f_J^!$
is conservative by smooth surjectivity. The adjunction and
generation on full flags give generation by $L_{t,J}$.
\end{proof}

\section{Recovering the integer grading}\label{sec:graded}

Proposition~\ref{prop:recovered-degrees} gives the completed algebra as a
product. To pass to a graded lift we must specify which modules to take over
the direct sum of its homogeneous terms. We first identify a compact
generator in the ordinary category. We then use purity to preserve all
the maps attached to partial flag projections.

\subsection{The equivariant Ext calculation}\label{sec:weights}

\begin{theorem}\label{thm:virk}
Let $M_0$ be a connected complex reductive group with a nonidentity
algebraic involution $\sigma$, let $K_0=M_0^\sigma$ be the full fixed
group and let $B_0$ be a stable Borel. The $K_0$-orbits on $M_0/B_0$
are finite in number and their stabilizer component groups have exponent
two. For irreducible equivariant local systems of weight zero on orbits
of dimensions $d_\lambda,d_\mu$, let $L_\lambda,L_\mu$ denote their
perverse intersection complexes. The mixed Hodge structure on
$\Ext^n_{K_0}(L_\lambda,L_\mu)$ is pure of weight
$n+d_\mu-d_\lambda$.
\end{theorem}
\begin{proof}
See \cite[version~5, Section~3 and Theorem~4.4]{V14}, using the
equivalent $B_0\times K_0$ action on $M_0$.
\end{proof}

\begin{theorem}\label{thm:weights}
On a finite type quotient stack over $\C$, the derived category of mixed
Hodge modules has a closed symmetric monoidal enhancement with the six
operations. Its bounded constructible part realizes the equivariant
theory on a presentation by a group action. Rational realization commutes
with the internal Hom of bounded constructible objects and the direct
image to a point for bounded below constructible complexes. On mixed
Hodge structures the underlying complex vector space functor admits
an exact symmetric monoidal lift to weight-graded vector spaces with
weight pieces the complexified associated graded for the weight filtration.
\end{theorem}
\begin{proof}
See \cite[version~3, Theorem~3.1 and Propositions~3.16 and~3.39]{T25}
and \cite[version~2, Lemma~3.3]{CH20}.
\end{proof}

\begin{theorem}\label{thm:stack-weight}
For algebraic stacks of finite type over $\C$ with affine stabilizers,
smooth extraordinary inverse image and representable proper direct
image preserve purity of bounded constructible mixed Hodge complexes.
A pure complex splits into its shifted perverse cohomology objects
and the pure perverse objects are semisimple.
\end{theorem}
\begin{proof}
See \cite[version~3, Theorem~3.1(7), Definition~3.19,
Propositions~3.21--3.22 and Corollaries~3.23--3.24]{T25}.
\end{proof}

\begin{lemma}\label{lem:multi-pure}
On $E_2$ and $A_1(s_0)$ let $C,C'$ be bounded pure equivariant Hodge
complexes of weights $w,w'$. Then $\Ext^n(C,C')$ on their underlying
constructible complexes has weight $n+w'-w$. Each projected kernel
word admits a lift of weight zero. Each projected module word is a
finite sum of periodizations of pure complexes. The lifts may be chosen
so that products of homogeneous entries have weight the sum of their
weights.
\end{lemma}

\begin{proof}
\cite[Lemma~9.24]{DY26a}.
\end{proof}

\begin{lemma}\label{lem:purity}
On the full flag stacks of Theorem~\ref{thm:local-actions} there are
finitely many orbits and finitely many irreducible equivariant local
systems on each. For a finite sum of shifts of their intersection
complexes the dg endomorphism algebra is formal, with the projectors
onto the individual summands fixed.
\end{lemma}

\begin{proof}
Fix a square root $s_0$ and write $K_G=Z_G(s_0)$.

Let $M_0=Z_G(b_0)^\circ$. The automorphism $\sigma=\Ad(s_0)$
on $M_0$ is involutive. Each flag component is one copy of $\Bcal_{M_0}$.
Its stabilizer in $K_G$ is exactly $M_0^\sigma$. Indeed if an element of
$K_G$ preserves the component, after multiplication by an element of $M_0$
it fixes a Borel $B'$ in the component. Then it belongs to
$B'\cap Z_G(b_0)$, which is connected. For a maximal torus of $B'$
containing $b_0$ this intersection is the torus times the product of
the positive root groups fixed by $b_0$. Thus the given element is in
$M_0$, proving the assertion. The quotient of each orbit of components
therefore has the form in Theorem~\ref{thm:virk}. A stable Borel may be
chosen independently of the flag used above. For the identity involution
the same purity assertion follows by taking the product with $\bG_m$
with inversion, whose fixed group is $\mu_2$. The flag is unchanged,
and the added factor $B\mu_2$ has just the constants in cohomology.
Pull back with trivial character on this factor.

Let $J_\lambda=L_\lambda[-d_\lambda]$, in degree zero on the open
orbit of its support. The orbit characters are signs by
Theorem~\ref{thm:virk}, so admit rational variations of Hodge
structure of type $(0,0)$. Use their intermediate extensions, with
the indicated shifts, as Hodge lifts. We obtain
\[
 \Ext^n(J_\lambda,J_\mu)
  =\Ext^{n+d_\lambda-d_\mu}(L_\lambda,L_\mu)
      \quad\text{pure of weight }n.
\]
Changing from the group to the flag presentation subtracts the same
dimension $\dim B_0$ from the two orbit dimensions. The displayed
weight is consequently independent of that change.

For these statements the shifts and twists in smooth descent are
the same on source and target, and hence cancel in maps. A finite
sum of shifts can be handled entry by entry. By
Theorem~\ref{thm:weights} the complexes of maps admit a weight
grading compatible with composition. For a quotient stack truncate the action nerve in simplicial
degree. The complexes of maps between the fixed bounded inputs
have a uniform lower bound on the nerve. In any given cohomological
degree only finitely many normalized terms can therefore contribute.

Apply the symmetric monoidal splitting in Theorem~\ref{thm:weights}
on complexes and then extend by filtered colimits. Denote the weight
$w$ complex of maps by $C_{\lambda\mu,w}$. Purity says it has cohomology
only in degree $w$. Use the natural zigzag on each weight
\[
 C_{\lambda\mu,w}\ \longleftarrow\
 \tau_{\leq w} C_{\lambda\mu,w}\ \longrightarrow\
 H^w(C_{\lambda\mu,w})[-w].
\]
Both arrows are multiplicative in the weight-graded category. Explicitly
the tensor product of truncations in degrees at most $w$ and $w'$ is
in degrees at most $w+w'$, so its structure map factors through the
truncation at $w+w'$. The map on the top degree is the tensor product
of the two top cohomology maps by Künneth. These factorizations are
functorial and associative by the truncation adjunction, giving the
zigzag also for associative algebra objects. Both arrows are equivalences
for the indicated complexes. Taking direct sums over weights forgets
the grading. Finally the construction was simultaneous for all ordered
pairs. Shifting the entries for shifts of the $J_\lambda$ and forming
finite matrices, with the ordinary shift signs, gives the assertion
for the required sums.
\end{proof}

\begin{lemma}\label{lem:local-system-formal}
For the kernel and module words in Lemma~\ref{lem:system-colors}
on constant flags, the ordinary complexes of maps from products to
outputs are formal compatibly with all substitutions. The construction
also works with prescribed shifts of the individual pure summands.
\end{lemma}
\begin{proof}
Use the pure lifts of Lemma~\ref{lem:multi-pure}. Assign a map from
a product of total weight $w$ to an output of weight $w'$ its
weight index shifted by $w-w'$. At each substitution the contributions
on the intermediate edge cancel. The splitting and the two truncations
in the proof of Lemma~\ref{lem:purity} are consequently multiplicative
for every substitution. The identification of the geometric products
with these pure lifts, including the unit, is given in
\cite[Lemma~9.24, Proposition~9.26 and the proof of Lemma~9.27]{DY26a}.
\end{proof}

\subsection{Compact objects on a parameter stack}

An ordinary equivariant intersection complex need not be compact in
the presentable category of sheaves. We explain the correction,
which also determines the support condition on the graded algebra.
Fix a faithful representation $G\hookrightarrow\mathrm{GL}_N$ with $N\geq1$.
On each stack in \eqref{eq:abv-J} let $\mathcal V$ be the associated
rank-$N$ vector bundle, using $Z_G(s)\subset G$ on that summand.
All flag projections preserve this bundle. Write
\[
 S=\C[c_1,\ldots,c_N],\qquad |c_i|=2i,\qquad
 \mathfrak a=(c_1,\ldots,c_N).
\]
These variables act by the Chern classes of $\mathcal V$. Write
$\mathsf K A$ for the result of taking the fibers of
$c_i:A\to A[2i]$ successively, starting with $i=N$. The maps on
each successive fiber are the actions on that object. In particular
we retain the commuting actions in making these cones.

\begin{lemma}\label{lem:frame-compact}
For a bounded algebraically constructible object $A$ on
$\mathcal Y_{t,J}$, the object $\mathsf K A$ is compact in
$\mathcal D_{t,J}$. The same holds in the ordinary presentable
$D$-module category for its bounded regular holonomic realization.
The object $\mathsf K L_{t,J}$ compactly generates
$\mathcal D_{t,J}$.
\end{lemma}
\begin{proof}
Let $q$ be the bundle of ordered frames of $\mathcal V$.
The source is a finite union of varieties
$\mathrm{GL}_N\times^{Z_G(s)}(M_t/(M_t\cap P_J))$.
In fact the action on the first factor is free, the base
$\mathrm{GL}_N/Z_G(s)$ is a homogeneous variety and the associated
flag bundle is obtained by descent. One can use the projective
embedding of the flag with its linearized ample bundle for this
descent. In particular no stabilizer remains on the source of $q$.

We claim that $\mathsf K A=q_!q^!A$. For a vector bundle of complex
rank $m$ use the open complement of its zero section, with projection
$p^\times$. The open--closed triangle after integration along the
bundle is
\[
 p^\times_!(p^\times)^!A\longrightarrow A
             \xrightarrow{\,c_m\,} A[2m]\longrightarrow .
\]
The middle term uses the complex orientation. The second arrow is
restriction of the Thom class to the zero section, hence the top
Chern class. To choose a frame first take a nonzero vector, then
a nonzero vector in the quotient by the first, and continue. At
each step the chosen independent vectors span a trivial subbundle,
so the Chern classes of the quotient are the pullbacks of the
remaining Chern classes. The choices of lifts of a quotient vector
are an affine-space bundle, whose compact integration after
extraordinary pullback is the identity by the orientation formula.
The triangles and the projection formula prove the claim. This
calculation holds for the regular holonomic realization by
Theorem~\ref{thm:rh} on smooth presentations.

By adjunction, maps from $\mathsf K A$ are calculated by maps from
$q^!A$ after applying $q^!$ to the target. On the frame variety the
source is compact for these tests. Indeed in the constructible case
every pulled-back target is weakly constructible along the same
finite partition by inverse images of the orbits. The finiteness
of the orbits follows from Theorem~\ref{thm:virk} on full flags
and then by surjectivity on partial flags. One finite subanalytic
triangulation of a compactification works for this entire class of
targets. The source has finite-dimensional bounded restrictions,
so the finite cell and link calculation commutes with arbitrary
sums. For regular holonomic complexes compactness follows from the
finite projective resolutions on smooth affine charts used after
Theorem~\ref{thm:rh}. The functor $q^!$ is smooth
pullback with a shift and preserves colimits. In the $D$-module case
the adjunction for this bounded source against arbitrary targets
can be checked on the action nerve. On smooth varieties first use
duality on coherent targets and then compactness of both bounded
sources to extend the formula by colimits, as for the open
adjunction after Theorem~\ref{thm:rh}. The base changes in the nerve
are smooth. This proves both compactness assertions.

For generation, first work with $D$-modules. By
Proposition~\ref{prop:recovered-degrees}, every bounded regular
holonomic object $A$ is in the localizing subcategory generated
by $L_{t,J}$. The successive fiber functor preserves colimits.
It follows that $\mathsf K A$ is in the localizing subcategory
generated by $\mathsf K L_{t,J}$. Since both are compact it
belongs to its thick closure. All the finite cones and retracts in this statement are still
bounded regular holonomic on a smooth presentation. Hence the
calculation of maps on the action nerve after Theorem~\ref{thm:rh}
carries the same construction to sheaves. In particular it applies
to extensions by zero of the finite-dimensional local systems
on individual orbits. These have regular holonomic realizations
by the theorem on each level and smooth base change.

We finish the generation argument in sheaves. On an orbit
with stabilizer $C_0$
the sheaves are local systems on $BC_0$. The left adjoint to the
fiber functor takes $\C$ to the regular chain module of $C_0$.
Indeed a local system is a complex with an action of the based
loop space, and this adjunction is the free action. The regular
module generates, and is bounded with finite-dimensional cohomology
because an algebraic group has the homotopy type of a finite cell
complex. Its Postnikov pieces are representations of $\pi_0(C_0)$.
Thus the finite-dimensional orbit systems generate on each orbit,
and their extensions by zero generate on the stack by successive
open--closed triangles. Finally the right adjoint of $\mathsf K$ in sheaves
is tensor product with the dual of the finite complex
$\mathsf K\C$. This tensor product is conservative. On a point
of a smooth atlas the Chern classes vanish, and the dual complex
is a sum of shifts containing the constant line. Thus the
$\mathsf K A$ for these extensions by zero generate, proving
the last assertion.
\end{proof}

\begin{lemma}\label{lem:graded-Ext}
The diagram of ordinary dg algebras $\REnd(L_{t,J})$, with arrows
given by proper direct image, is formal over $S$. Here the
cohomology model $E_J^{\rm co}$ has $E_{J,n}$ in degree $2n$
and zero differential. Moreover $E_J$ is finite over $S$.
\end{lemma}
\begin{proof}
We give the relative formality argument. Choose the summands of
$L_t$ separately as pure Hodge complexes as in
Lemma~\ref{lem:multi-pure}. Use their actual proper direct images
on every partial stack. Their weights are unchanged by
Theorem~\ref{thm:stack-weight}. For two such objects of weights
$w,w'$ on a partial stack, pullback by $f_J^!$ gives an injection
of their Ext groups into the corresponding groups on full flags.
Indeed for $d=\dim P_J/B$ the top power of a relative ample class
has constant nonzero integral on each flag fiber. Multiplication by
this power, trace and division by the integral give a retraction
of $\id\to f_{J*}f_J^*$ on constructible complexes. Smooth
extraordinary pullback differs from ordinary pullback by the same
shift and twist on both entries. This proves injectivity, and
the pullback is a map of mixed Hodge structures. On full flags
Lemma~\ref{lem:multi-pure} gives weight $n+w'-w$ in degree $n$.
It follows that the same purity holds for the partial stacks.

Include the action of the cochains of $B\mathrm{GL}_N$ on these
complexes of maps by pullback and cup product. The actions are
central with their commutative coherences, and proper direct image
respects them by the projection formula. In degree $2i$ the universal
$i$th Chern class has weight $2i$. One can see this on Grassmannians
by approximating the universal bundle by the tautological bundles.
The open space of $N$ independent vectors in $\C^m$ has complement
of complex codimension $m-N+1$ in the affine matrix space. The
relative cohomology below twice that codimension vanishes by the
Thom isomorphism on the successive rank strata. Thus the map
from the Grassmannian to $B\mathrm{GL}_N$ gives an isomorphism in
any fixed range for $m$ large, by the fiber cohomology sequence.
This is a map of mixed Hodge structures, and the Grassmannian is
smooth projective. This also proves purity of the cochain algebra
in the degrees used here.

Shift the weight indices of maps by $w-w'$, as in
Lemma~\ref{lem:local-system-formal}. This indexing is unchanged
by the proper projections and is additive for the cup product
action. The weight splitting and the two truncation maps in
Lemma~\ref{lem:purity} apply simultaneously to the cochains,
the matrices of maps and the direct image maps. All are
multiplicative by the tensor bound on truncations. Restrict
the resulting commutative cohomology action along the map
from the polynomial algebra $S$ given by the Chern classes.
This gives the claimed formality over $S$. In particular it
respects the successive fibers defining $\mathsf K$. Odd
degrees vanish by Proposition~\ref{prop:recovered-degrees}.

For finiteness first note that
$\RHom(\mathsf K L_{t,J}, L_{t,J})$ is bounded with finite-dimensional
cohomology, by adjunction on the frame variety. Remove the successive
fibers one at a time in reverse order. If $D$ is the graded group
of maps before a fiber and $c_i$ the next class, the exact sequence
of the fiber identifies $D/c_iD$, up to a shift, with a submodule
of the group after that fiber. The map is multiplication by $c_i$
by naturality of the cohomology action. Hence this quotient is
finite over $S$ if the latter group is, since $S$ is noetherian.
Homogeneous lifts of its finite generators generate $D$ by induction
on degree. Indeed $|c_i|>0$ and all these Ext groups are bounded
below. This proves finiteness.
\end{proof}

The relative formality identifies the algebra and its Chern operators.
To recover ordinary sheaves from it we must also specify which modules to use.
For a dg algebra with central $S$-action, the subscript
$\mathfrak a\text{-}\mathrm{tors}$ means the full subcategory of right
modules vanishing after inverting each $c_i$.

\begin{proposition}\label{prop:supported-Morita}
Let $Y=\mathcal Y_{t,J}$, $L=L_{t,J}$ and $\mathcal E=\REnd(L)$, equipped with
the Chern action of the faithful frame bundle. Evaluation induces equivalences
\begin{equation}\label{eq:torsion-Betti}
 \Mod_{\mathfrak a\text{-}\mathrm{tors}}(E_J^{\rm co})
   \simeq\Mod_{\mathfrak a\text{-}\mathrm{tors}}(\mathcal E)
   \xrightarrow[\quad-\dten_{\mathcal E}L\quad]{\ \sim\ }\Shv(Y).
\end{equation}
On all perfect $\mathcal E$-modules the same evaluation is fully faithful
with image $\operatorname{thick}(L)$. For $J\subset L'$ the functors
$f_{J L',*}$ and $f_{JL'}^!$ correspond on supported modules to extension and
restriction of scalars for the map in Lemma~\ref{lem:graded-Ext}.
\end{proposition}
\begin{proof}
Evaluation preserves colimits. On the free right module its map on
endomorphisms is the identification $\REnd_{\mathcal E}(\mathcal E)
\simeq\REnd(L)$ by left multiplication. Fixing one variable at a time,
exactness extends this calculation to finite cones of shifts of free
modules in both variables, and then to retracts. This proves the
assertion on perfect modules without assuming $L$ compact.

For $m\geq1$ let $K_m$ be the tensor product over $S$ of the fibers of
$c_i^m:S\to S[2im]$. Thus $K_1\otimes_S\mathcal E=\mathsf K\mathcal E$.
It is a perfect module, hence compact, and it is supported since inverting
$c_i$ kills the corresponding fiber. The supported subcategory is closed
under colimits. To see generation, let the transition on each fiber use
the identity on the source and multiplication by $c_i$ on the target.
The colimit of the $K_m$ is the tensor of the fibers of $S\to S[c_i^{-1}]$,
by cofinality of the diagonal in the product of the indexing sets.
Hence $A\simeq\colim_m K_m\otimes_S A$ for any supported module $A$.
Each $K_m\otimes_S\mathcal E$ belongs to
$\operatorname{thick}(\mathsf K\mathcal E)$. Indeed the triangle of
fibers for $c_i^m=c_i\circ c_i^{m-1}$ filters the fiber for the power
by shifts of the one for $c_i$, and we tensor these filtrations.
A free resolution of $A$ now places $K_m\otimes_S A$ in the localizing
subcategory generated by $\mathsf K\mathcal E$. This proves generation.

The Chern action carries $\mathsf K\mathcal E$ to $\mathsf K L$ under
evaluation. The latter compactly generates the target by
Lemma~\ref{lem:frame-compact}. The comparison of maps out of the source
generator is an equivalence on that generator by the perfect calculation.
It extends to every target by compactness on both sides and then to
every source by taking limits of maps. The image contains a generator
and is closed under colimits, proving the second equivalence in
\eqref{eq:torsion-Betti}. The first follows from the $S$-linear
formality in Lemma~\ref{lem:graded-Ext}.

Finally $f_{J L',*}$ takes $L_{t,J}$ to $L_{t,L'}$ with its indicated
map on endomorphisms. Thus direct image after evaluation and evaluation
after extension of scalars agree on the free module with its action.
The free bar resolution gives the comparison on arbitrary modules,
compatibly with composition because the comparisons on free modules
use the same composite of proper projections. The algebra maps are
over $S$, so extension and restriction preserve support. Passing to
right adjoints gives the assertion for $f_{JL'}^!$.
\end{proof}

\subsection{Recovering the two ungraded categories}

We now distinguish the two degrees of a class in $E_{J,n}$. Let
$E_J^{\rm fl}$ be the ordinary algebra with this space in internal
degree $n$ and cohomological degree zero. On $E_J^{\rm co}$ give
the same space internal degree $n$, keeping cohomological degree
$2n$. Thus $c_i$ has internal degree $i$ in both conventions.
For an internally graded algebra $A$ let $\Mod^{\rm gr}(A)$ denote
complexes of internally graded right modules, allowing arbitrary
sums, with the dg module convention when $A$ has a differential
or nonzero cohomological degrees. We continue to use
$\mathfrak a$ for the ideal generated by the indicated Chern classes.

\begin{lemma}\label{lem:two-topologies}
Forgetting the internal grading on $E_J^{\rm fl}$, we have
\[
       \mathcal C_{t,J}\simeq
             \Mod_{\mathfrak a\text{-}\mathrm{tors}}(E_J^{\rm fl}).
\]
Under this equivalence translation and its right adjoint are
extension and restriction for the maps on ordinary Ext algebras.
\end{lemma}
\begin{proof}
Since $E_J$ is finite over the positively graded polynomial ring
$S$, completion of $E_J^{\rm fl}$ at $\mathfrak a$ is the product
in \eqref{eq:recovered-degrees}. Indeed choose finitely many
homogeneous generators, of degrees between $m_0$ and $m_1$.
The $k$th power of the ideal applied to the module has no degrees
below $m_0+k$. It contains every degree above $m_1+N(k-1)$,
since a monomial in the $c_i$ of degree $>N(k-1)$ has at least
$k$ factors. These estimates give the same filtration up to
cofinality. Each homogeneous space is finite-dimensional.

We check that the resulting algebra isomorphism identifies the two
notions of torsion without making any choice of formal coordinates
on $T$. If $D$ is finite over a complete local central ring with
maximal ideal $\mathfrak b$, then
\[
 \mathfrak b D\subset\operatorname{rad}(D),\qquad
           \operatorname{rad}(D)^k\subset\mathfrak b D
              \quad\text{for some }k .
\]
For the first inclusion, $1-yx$ is invertible by the geometric
series for every $x\in\mathfrak bD$ and $y\in D$. For the second,
pass to the finite-dimensional quotient by $\mathfrak bD$ and
use nilpotence of its Jacobson radical. Apply this observation to
the central rings $\widehat Z_\mi$ and $\widehat S_{\mathfrak a}$
on the two sides of \eqref{eq:recovered-degrees}. An isomorphism
preserves the Jacobson radical. In the common algebra $D$ let $I=\mi D$ and
$J'=\mathfrak a D$. Choose $k_S,k_Z$ with
$\operatorname{rad}(D)^{k_S}\subset J'$ and $\operatorname{rad}(D)^{k_Z}\subset I$.
Then for every $n\geq1$,
\[
 I^{k_S n}\subset (J')^n,\qquad (J')^{k_Z n}\subset I^n .
\]
Thus the torsion conditions on individual cohomology vectors agree. Now apply the completion argument
of Lemma~\ref{lem:singular-algebra} on the $S$-side and that lemma on
the real side. The diagrams commute by
Proposition~\ref{prop:recovered-degrees}. Extension of scalars around
a commutative square has the same composite on the two paths, and
the right adjoints are restrictions. This proves compatibility.
\end{proof}

For a category $\mathcal B$ with an action of graded complexes write
$\mathcal B^{\rm sh}$ for that action precomposed with the tensor
automorphism taking a complex $V_n$ of internal degree $n$ to
$V_n[-2n]$, keeping internal degree $n$. In the sense of
\cite[Definition~A.10]{BCHN25}, a graded lift of a category
$\mathcal C$ is such a module category $\mathcal B$ with
$\mathcal B\otimes_{\operatorname{QC}(B\bG_m)}\Mod(\C)\simeq\mathcal C$,
where the action on $\Mod(\C)$ forgets the grading.

\begin{theorem}\label{thm:graded}
Let $H_0$ be a connected quasi-split real reductive group, let
$t\in T$, and let $J$ be any subset of the simple roots taking
value one on $t$. Let $\mathcal C_{t,J}$ be the generalized
$t$-monodromy category of modules for the finite parabolic
averaging monad, including all pure inner labels. Let
$\mathcal D_{t,J}$ be the ordinary sheaf category of
\eqref{eq:abv-J}. These categories have graded lifts and an
equivalence
\begin{equation}\label{eq:graded-comparison}
         \mathcal C_{t,J}^{\rm gr}
                \ \simeq\ (\mathcal D_{t,J}^{\rm gr})^{\rm sh}.
\end{equation}
It intertwines translation for $J\subset L$ with $f_{JL*}$,
and restriction with $f_{JL}^!$, including composition along
chains. For $J=\varnothing$ this gives graded duality between
generalized $t$-monodromic sheaves on the enhanced real flags
and sheaves on the full parameter stack $\mathcal Y_t$.
\end{theorem}
\begin{proof}
Take the two graded categories to be
\[
 \Mod^{\rm gr}_{\mathfrak a\text{-}\mathrm{tors}}(E_J^{\rm fl}),
       \qquad
 \Mod^{\rm gr}_{\mathfrak a\text{-}\mathrm{tors}}(E_J^{\rm co})
\]
in the order of the statement. We verify the assertion about
forgetting the grading. In each case the graded Koszul module on
$c_1,\ldots,c_N$ and all its internal translates compactly generate
the supported category. This follows by the same Koszul argument
as in Proposition~\ref{prop:supported-Morita}, inserting the internal shifts
making the multiplications homogeneous of degree zero. For any
two such finite cell modules $D_1,D_2$, the maps after forgetting
the grading are
\[
        \bigoplus_{j\in\Z}
          \RHom_{\rm gr}(D_1,D_2\langle j\rangle),
\]
where $\langle j\rangle$ increases internal degree by $j$.
The formula follows first on free modules by taking homogeneous
parts and then by finite cones. It also computes maps after
tensoring the graded category with $\Mod(\C)$. Indeed choose
the graded Koszul generator and form its internal endomorphism
algebra in graded complexes. Its component of internal degree $-j$
is the complex of maps to the translate by $\langle j\rangle$.
The internal Hom and tensor adjunction is an
equivalence onto graded modules over this algebra. The unit and
counit are equivalences on the free module and the chosen object,
and their translates generate. The internal Hom preserves colimits
by compactness of the translates. Extending scalars to complexes
without grading gives the ordinary module category of the
underlying algebra, by extension on free modules and their bar
resolutions. The displayed calculation identifies it with the
endomorphism algebra of the ungraded Koszul generator, compatibly
with products. Lemma~\ref{lem:two-topologies} and
Proposition~\ref{prop:supported-Morita} now give the required underlying categories.

For a graded right module $D$ over $E_J^{\rm fl}$ let the new
module have component $D_n[-2n]$ in internal degree $n$. An
element of $E_{J,m}$ then acts in cohomological degree $2m$,
since $2(n+m)-2n=2m$. All these shifts are even, so the
multiplication and the differential have the dg module signs
without any further modification. The inverse uses $[2n]$.
This regrading preserves the torsion condition and sends tensoring
by $V_n$ to tensoring by $V_n[-2n]$, proving
\eqref{eq:graded-comparison}. The algebra maps of
Proposition~\ref{prop:recovered-degrees} preserve the internal
degrees. Thus the same regrading on the free bar resolutions
commutes with extension of scalars, and on restriction it is the
identical operation on each component. The identifications for
chains follow from the associativity of tensor product.
\end{proof}

The grading just constructed uses the local Ext algebras of the
chosen intersection complexes. It does not specify a Hodge filtration
on an individual Harish-Chandra module. The use of the product in
\eqref{eq:recovered-degrees} and the passage to supported modules in
\eqref{eq:torsion-Betti} are both essential. Simply forgetting the
period on a scalar extension to the residue field would
give neither operation.

\section{Tilting sheaves and intersection complexes}\label{sec:tilt}

The equivalence of categories does not by itself prescribe a matching
of irreducible objects. We first identify all primitive projectives of
the completed algebra. We then show that their realizations on real flags
are the free-monodromic tiltings.

\begin{theorem}\label{thm:decomp}
For a projective morphism of complex varieties and a simple perverse
sheaf of geometric origin, the perverse cohomology sheaves of its
direct image are semisimple. The powers of a relative ample class
identify the perverse cohomology in degrees $-d$ and $d$ for $d\geq0$.
\end{theorem}
\begin{proof}
See \cite[Theorems~6.2.5 and~6.2.10]{BBD82}.
\end{proof}

\subsection{Intersection complexes and primitive idempotents}

The use of a sum of words in the construction raises a question. Does a
decomposition of this sum see every irreducible local system on every
parameter orbit? Generation alone would not answer this question for
a sum of arbitrary complexes. We use the nonnegativity of Ext between
perverse sheaves as well as the compactness argument above.

\begin{lemma}\label{lem:all-IC}
Every simple equivariant perverse sheaf on $\mathcal Y_{t,J}$ occurs,
up to shift, as a direct summand of $L_{t,J}$.
\end{lemma}
\begin{proof}
First take $J=\varnothing$. Let $I_1,\ldots,I_r$ represent the simple
perverse sheaves on $\mathcal Y_t$ and let $I=\bigoplus_i I_i$. The list
is finite by the orbit and component calculation in
Lemma~\ref{lem:purity}. By that lemma the functor $\RHom(I,-)$ takes
values, up to equivalence, in right modules for the graded algebra
$D=\Ext^\bullet(I,I)$ with zero differential. Use the formality
maps constructed separately on each pair of entries, so that the
idempotents $e_i$ given by the summands are unchanged. The perverse
$t$-structure gives
\[
            D^{<0}=0,\qquad D^0=\prod_i\C e_i .
\]
For each $i$ let $k_i$ be the left $D$-module defined by the projection
$D\to D^0\to\C e_i$. Consider the exact functor
\[
                A\longmapsto T_i(A)=\RHom(I,A)\dten_D k_i .
\]
It sends $I_j$ to zero for $j\ne i$ and sends $I_i$ to $\C$, since
$\RHom(I,I_j)$ corresponds to $e_j D$.

Suppose that no shift of $I_i$ occurs in $L_t$. By its decomposition,
$T_i(L_t)=0$, so $T_i(\mathsf K L_t)=0$ by the successive fiber
triangles. Lemma~\ref{lem:frame-compact} gives
$\mathsf K I_i\in\operatorname{thick}(\mathsf K L_t)$, because
$\mathsf K I_i$ is compact. It follows that $T_i(\mathsf K I_i)=0$.
Let $F_0=T_i(I_i)=\C$. If the $j$th class has degree $2m_j>0$, exactness
of $T_i$ gives $F_j=\fib(F_{j-1}\to F_{j-1}[2m_j])$. When $F_{j-1}$ is
bounded and nonzero, the two terms have different highest nonzero cohomology
degrees. The map cannot be an isomorphism, so $F_j$ is again bounded and
nonzero. Induction gives $T_i(\mathsf K I_i)\ne0$, a contradiction. This proves
the assertion on full flags.

Now let $I'$ be a simple perverse sheaf on $\mathcal Y_{t,J}$ and let
$d=\dim(P_J/B)$. The complex $f_J^*I'[d]$ is semisimple perverse.
Indeed smooth pullback takes the intermediate extension to the
intermediate extension on the inverse image of the dense orbit,
since smooth base change identifies the shriek and star extensions,
and smooth pullback shifted by $d$ commutes with perverse images.
The pulled-back local system still has finite monodromy. The full
flag case therefore expresses $f_J^* I'$ as a retract of a finite
sum of shifts of $L_t$. After applying $f_{J*}$ the resulting
object contains $I'$ by the normalized ample class retraction in
Lemma~\ref{lem:graded-Ext}. Theorem~\ref{thm:decomp} applies on a presentation, since the
orbit systems have finite monodromy. Theorem~\ref{thm:stack-weight}
applied to the separate pure lifts gives the splitting on the quotient.
Thus $L_{t,J}$ is a sum of shifted simples. Taking perverse cohomology
of the retraction now shows that $I'$ occurs in one of those degrees.
\end{proof}

\begin{corollary}\label{cor:two-thick}
On $Y=\mathcal Y_{t,J}$ let $D^b_c(Y)$ denote the bounded constructible
complexes with finite-dimensional stalks on a presentation. Inside
$\Shv(Y)$ we have
\[
  D^b_c(Y)=\operatorname{thick}(L_{t,J}),\qquad
  \Shv(Y)^c=\operatorname{thick}(\mathsf K L_{t,J}).
\]
\end{corollary}
\begin{proof}
The object $L_{t,J}$ is bounded constructible. Every bounded constructible
complex is obtained from its perverse cohomology by finitely many triangles.
Each perverse sheaf $P$ has finite length. We induct first on the number of
orbits and, for a fixed open orbit $j:U\hookrightarrow Y$, on the length of $j^*P$.
This length is finite since the stabilizer component group is finite. If $j^*P=0$,
the assertion follows by induction on the complement, starting with the empty stack.
Otherwise choose a simple subobject $A\subset j^*P$ and let
$Q=\im({}^pj_!A\to P)$, where the superscript denotes perverse cohomology in
degree zero. Since $j^*Q=A$, the composite
\[
 {}^pj_!A\longrightarrow Q\longrightarrow {}^pj_*A
\]
is the map extending $\id_A$. Its image is $j_{!*}A$. Hence
$0\to K\to Q\to j_{!*}A\to0$ is exact with $j^*K=0$, and
$j^*(P/Q)=j^*P/A$. The two induction hypotheses give finite length for $K$ and
$P/Q$, hence for $Q$ and $P$. Lemma~\ref{lem:all-IC} now gives the first equality.
The second follows by compact generation in Lemma~\ref{lem:frame-compact}.
Thus the bounded category is realized by all perfect modules in
Proposition~\ref{prop:supported-Morita}, while the compact objects of
ordinary descent are realized by the thick closure of the Koszul module.
\end{proof}

\begin{proposition}\label{prop:primitive-IC}
The isomorphism classes of indecomposable finitely generated projective
right $B_{t,J}$-modules are in bijection with the simple equivariant
perverse sheaves on $\mathcal Y_{t,J}$. Under
\eqref{eq:recovered-degrees} one takes a projector onto any occurrence
of a shift of the given simple sheaf. The projectives here belong to
the completed algebra. They need not themselves be torsion modules.
\end{proposition}
\begin{proof}
Choose a decomposition of $L_{t,J}$ into shifted simples. For a
summand $I'[d]$ the corresponding corner of the algebra in
\eqref{eq:recovered-degrees} is
$\prod_{n\geq0}\Ext^{2n}(I',I')$. Its constant term is $\C$ and
every element with nonzero constant term has an inverse by the
geometric series, computed degree by degree. The corner is local,
so the projector is primitive. If $I'[e]$ is another occurrence,
then $d-e$ is even, since otherwise the identity of $I'$ would
give an odd Ext between two summands of $L_{t,J}$. The identity in
the corresponding even degree and its inverse identify the two
projectives.

For distinct simples $I'$ and $I''$, every nonzero component of a
map between the two projectors has strictly positive Ext degree
after removing the shifts, since negative Ext and degree-zero
Hom both vanish. In a composite returning to the first summand
the shifts cancel. Such a composite has zero constant term and
cannot be the identity. Finally the chosen projectors sum to the
identity. To see that the list is exhaustive, let $D'=B_{t,J}$ and
let $\mathfrak r$ be its Jacobson radical. The quotient is semisimple
artinian by the two inclusions in Lemma~\ref{lem:two-topologies}.
Each displayed projective has simple top, since its endomorphism
ring surjects onto the endomorphisms of the top and is local.
All simple tops occur by decomposing $D'/\mathfrak r$. For any
finite projective choose a sum of the displayed projectives with
the same top and lift the isomorphism of tops by projectivity.
Nakayama's lemma gives surjectivity, and the split kernel has zero
top, hence vanishes. Lemma~\ref{lem:all-IC} now gives precisely
the claimed indexing.
\end{proof}

\subsection{Free-monodromic tilting sheaves}

We identify the completed projectives for full flags. This requires a
bound on links with coefficients on the enhanced flags. We use the
Matsuki argument of \cite[Proposition~5.5]{IY25}, retaining the compact
frame torus throughout. In this way the local systems used for testing
the bound may have arbitrary monodromy on that torus.

Fix a label $\xi$ and let $O$ run over the orbits of $H_\xi(\R)$ on
$H/B_H$. Let $\widetilde O$ be the inverse image in the compact
enhancement of Section~\ref{sec:real} and write $i_O$ for its inclusion.
For the involution $\epsilon$ of $O$ let
\[
 A_O=\C[\Lambda^\epsilon],\qquad
 n_O=\rk\Lambda^\epsilon,\qquad d_O=\dim_\R O,\qquad
 p_O=\left\lfloor(d_O+n_O)/2\right\rfloor .
\]
Let $\mathscr P_O$ be the regular system with ring $A_O$ on
$\widetilde O$, and let
$\Delta_O=i_{O!}\mathscr P_O[p_O]$ and
$\nabla_O=i_{O*}\mathscr P_O[p_O]$. In particular
$\Delta_O=P_O[p_O]$ in the notation of Lemma~\ref{lem:real-generate}.
We call a compact object tilting if on each enhanced orbit both
$i_O^*$ and $i_O^!$ give finite projective $A_O$-modules in degree
$-p_O$. In the completion we make the same definition with the
completed coefficient rings. There the finite projectives on each
local factor are free. The use of both restrictions matters below.
A cohomological bound on the stalks alone would not ensure that
these modules are projective.

\begin{proposition}\label{prop:matsuki-link}
For a real form of a connected semisimple complex group let $K_\R$
be a maximal compact subgroup of its real points and $K$ its
complexification. The real and $K$-orbits on the flag variety
correspond in reverse closure order. Each orbit $O$ and its partner
$O^K$ retract by fibrations with contractible fibers onto their common
compact $K_\R$-orbit $C_O$. The two orbit stratifications are transverse.
For $O\subset\overline U$ the two maps
\[
              C_O\ \longleftarrow\ O^K\cap U\
                    \longrightarrow\ C_U
\]
are fibrations with fibers the real link of $O$ in $U$ and the
complex orbit link of $U^K$ in $O^K$, respectively. Here the links
are intersections with a small open transverse slice. For $x\in C_O$
the stabilizer $(K_\R)_x$ projects isomorphically to $D_O$ of
\eqref{eq:real-coeff}. Each $K$-orbit is affinely embedded in the
flag variety.
\end{proposition}
\begin{proof}
See \cite[version~2, \S5.2, Lemma~5.3 and the proof of
Proposition~5.5, pp.~19--21]{IY25} and
\cite[Proposition~4.1]{HMSW87}.
\end{proof}

\begin{lemma}\label{lem:enhanced-links}
For the real reductive group $H_\xi$ the integers $d_O+n_O$ have
constant parity. Suppose $O\subset\overline U$ and let $D$ be the
intersection of $U$ with a small open transverse slice to $O$.
Trivialize the compact frames over the slice and restrict any finite
rank local system $\mathscr L$ on $\widetilde U$ at a fixed frame.
Then
\[
 H^j(D,\mathscr L)=0\quad (j>p_U-p_O),\qquad
 H^j_c(D,\mathscr L)=0\quad (j<d_U-d_O-p_U+p_O).
\]
\end{lemma}
\begin{proof}
The orbit geometry in Proposition~\ref{prop:matsuki-link} applies
to a reductive group as well. The connected center acts trivially
on flags. The image of the identity component of the real group
in the adjoint group is its identity component, by surjectivity on
Lie algebras. The remaining components permute the corresponding
orbits, and the compact retractions for the adjoint group are
equivariant for the maximal compact including these components.
One can thus use the same retractions on the unions in question.
The stabilizer formula also follows directly. The real orbit and
its compact retract are homogeneous under the real group and its
maximal compact. The two groups are homotopy equivalent by Cartan
decomposition. The fibrations onto the orbits show that the
stabilizers are homotopy equivalent. Projection of the real
stabilizer onto $D_O$ has contractible kernel as in
\eqref{eq:real-coeff}. It embeds the compact stabilizer as a closed
subgroup of $D_O$ by the absence of compact subgroups in the
kernel. The quotient is a compact homogeneous manifold with trivial
homotopy groups and hence is a point. In particular, with
$c_O=\dim_\R C_O$ and $b=\dim T_H$, transversality gives
\[
 c_O=\dim_\R K_\R-b+n_O,\qquad
 d_O+2\dim_\C O^K=2\dim_\C(H/B_H)+c_O .
\]
These equalities give the parity assertion and
\begin{equation}\label{eq:link-dim}
        \dim_\C O^K-\dim_\C U^K=c_O-c_U+p_U-p_O .
\end{equation}

Let $\widetilde C_O,\widetilde C_U,\widetilde Y$ be the inverse
images of $C_O,C_U,O^K\cap U$ in the compact frame bundle. On
$O^K$ and $U$ the frame bundles are the pullbacks of their
restrictions to the compact retracts. Indeed the retractions
are homotopy inverses to the inclusions, and a principal torus
bundle is invariant under homotopy of its classifying map.
Choose such identifications. They give two fibrations
\[
       \widetilde C_O\xleftarrow{\,h_O\,}\widetilde Y
                    \xrightarrow{\,h_U\,}\widetilde C_U
\]
with the same link fibers as before. The local systems on a fiber
are calculated in a trivialization over the transverse slice.
For example, over the contractible transverse fiber in $O^K$ the
first identification supplies a section. On a small slice its
restriction and any given local section are homotopic, since both
extend over its center. The link description by contraction in
Proposition~\ref{prop:matsuki-link} respects this restriction.

For a finite rank local system $L$ on $\widetilde C_O$ the groups
$R^j h_{U*}h_O^* L$ vanish for $j>\dim_\C O^K-\dim_\C U^K$.
In fact $h_O^*L$ extends to the enhanced $O^K$. Pull it back to
the algebraic enhancement $H/N_H$, which adds only contractible
positive frame directions. There the inverse image of the
$K$-orbit is affinely embedded by base change. Direct image of the
local system shifted by the complex dimension of this inverse image
is perverse, by affine vanishing and the open and closed embedding
bounds \cite[Th\'eor\`eme~4.1.1 and Corollaire~4.1.3]{BBD82}.
Its cohomology sheaves are locally constant along the enhanced
$K$-orbits. Locally the frame bundle is a product, and translations
by $K$ along a small ball of the orbit trivialize the stratified
normal slices and transport the local system. The perverse stalk
bound on the enhanced $U^K$ gives the asserted inequality, since
both dimensions have increased by $\dim T_H$.

Let $F=Rh_{O*}(\mathscr L|_{\widetilde Y})$. Its cohomology sheaves
are finite rank local systems by the link fibration and finite
triangulability of the links. If $F\ne0$, let $m$ be its highest
nonzero degree. Choose $L=(H^mF)^\vee\otimes
\operatorname{or}_{\widetilde C_O}$. In the Leray sequence for
$h_O$ the top corner gives
\[
 H^{c_O+b+m}(\widetilde Y,\mathscr L\otimes h_O^*L)
  \simeq H^{c_O+b}(\widetilde C_O,H^mF\otimes L)\ne0.
\]
Indeed no differential can reach or leave that corner, and the
identity on a nonzero component gives nonvanishing by Poincar\'e
duality. On the other hand $\mathscr L$ is pulled back from
$\widetilde C_U$ because the retraction of $\widetilde U$ has
contractible fibers. The Leray sequence for $h_U$ gives
\[
 c_O+b+m\le c_U+b+\dim_\C O^K-\dim_\C U^K.
\]
Equation~\eqref{eq:link-dim} gives $m\le p_U-p_O$. This proves the
first bound also when $F=0$. For the second apply the first to
the dual system tensored with the orientation system of $U$.
The orientation of the transverse link differs from its restriction
by the fixed orientation line of the tangent space of $O$. Duality
on the smooth manifold $D$ gives the claim. When $U=O$ the slice
is a point and both bounds hold directly.
\end{proof}

We next compare the coefficient rings at the two ends of a link.
For an orbit $V$ let $\alpha_V:R\to A_V$ send $e^\lambda$ to
$e^{(1+\epsilon_V)\lambda}$ as in \eqref{eq:real-coeff}. Write
$\alpha_V^*$ for restriction of modules along this ring homomorphism.
All transports use the inverse frame loop of Section~\ref{sec:frames}.

\begin{proposition}\label{prop:link-coefficients}
Let $O\subset\overline U$ and let $D$ be the transverse slice
intersection of Lemma~\ref{lem:enhanced-links}. Fix a frame at its
center and extend it to the normal ball. Let $\mathscr L$ be the
restriction of $\mathscr P_U$ along this section on $D$. The complexes
\[
 B_*=R\Gamma(D,\mathscr L)[p_U],\qquad
 B_!=R\Gamma_c(D,\mathscr L)[p_U]
\]
have bounded finite free models over $A_U$. Their output realizations
$C_*=i_O^*\nabla_U$ and $C_!=i_O^!\Delta_U$ are perfect over $A_O$.
For $\diamond=*,!$ one has
\[
             \alpha_O^* C_\diamond\simeq\alpha_U^* B_\diamond
                      \quad\text{in }D(R).
\]
The comparisons are compatible with transport of the frame. Derived
base change on the input to any residue field $k(u)$ at a closed point
of $\Spec A_U$ gives the corresponding cochains of the rank-one system
$\mathscr L\otimes_{A_U}k(u)$ with the same shift. For the simple
Hecke cell of $s$, the output frame instead acts on the input
coefficients through $\alpha_U\circ s$, where $s(e^\lambda)=e^{s\lambda}$.
\end{proposition}
\begin{proof}
At the chosen frame the star restriction is computed on the intersection
of $U$ with an open normal ball. For the shriek restriction use sections
with support at the center of the extension by zero on that ball.
In a conical chart these are the relative cochains of a closed star
modulo its outer link, with extension by zero on the other boundary
strata. Equivalently they are compactly supported cochains on $D$.
The orbit directions are unchanged in these calculations, so no
orientation shift along $O$ is introduced. For $O=U$ both computations
give the fiber on the point.

Choose a finite triangulation of the closed ball adapted to the strata
and the outer boundary. For ordinary cochains use a finite cellular
retract of $D$, obtained in a barycentric subdivision by retaining
chains of faces belonging to $D$. For compact supports use the relative
cellular complex, with the boundary of $D$ omitted by extension by zero.
In both calculations each cell contributes the fiber of $\mathscr L$
tensored with an orientation line in the degree of the cell. The
incidence maps use transport in $\mathscr L$. Thus all terms are
finite free over $A_U$. Tensoring this model with $k(u)$ computes
derived specialization and replaces every transport by the specialized
matrix. This allows every character of the input lattice.

To identify the output action keep the frame at the center variable.
Pull the equivariant restriction on $\widetilde O$ to the frame torus
$T_H^c$ there. By \eqref{eq:real-coeff} this pulls a local system back
along $T_H^c\to T_H^c/D_O$, and hence gives $\alpha_O^* C_\diamond$.
Over the ball the same pullback is computed by varying the section
by all translations in $T_H^c$. The cellular diagrams just used are
then diagrams of local systems on $T_H^c$. In each cell the inverse
loop of $\lambda$ acts through $e^{(1+\epsilon_U)\lambda}$ on the
regular system. These maps commute with every incidence map, by
transport around the product of the incidence path and the frame loop.
Consequently the two calculations give the same local system of
complexes on $T_H^c$, hence the asserted equivalence in $D(R)$.

For precision, two sections agreeing at the center differ by a map
from the ball to the torus taking the center to $1$. It has a unique
lift to the vector cover taking the center to zero. Scaling the lift
gives a based homotopy, and the space of lifts is convex. For several
choices their affine interpolations relative to any one section agree
on faces, since changing the reference subtracts the same lift from
each vertex. Pulling back the family of cellular diagrams gives the
compatible homotopies. A change of the central frame itself is already
accounted for by transport on $T_H^c$.

The image of $1+\epsilon_U$ has finite index in $\Lambda^{\epsilon_U}$
since it contains $2\Lambda^{\epsilon_U}$. Hence $A_U$ is finite over
$R$, so the output cohomology is bounded and finite over $R$.
Any such generating set also generates over $A_O$. Regularity of the
Laurent ring $A_O$ now gives perfectness.

Finally, on the simple cell the relative frame in output coordinates
is $t_{\rm out}^{-1}s(t_{\rm in})$ up to translation by a function of
the flags. An inverse output loop of $\lambda$ therefore acts on the
kernel by the same translation as a positive input loop of
$s^{-1}\lambda$. In the integration over the input torus this acts by
the inverse loop of $s^{-1}\lambda$ on the input system, by the
coinvariant convention in Section~\ref{sec:frames}. Since $s^{-1}=s$,
the resulting ring map is $\alpha_U\circ s$. This calculation is a
comparison over $R$ and requires no simultaneous action of the two
orbit rings.
\end{proof}

\begin{lemma}\label{lem:orbit-amplitude}
Let $M_U,M_O$ be perfect complexes over $A_U,A_O$, respectively,
whose restrictions to $R$ agree up to a Weyl automorphism.
If all derived residue fibers of $M_U$ are in degrees $\geq a$,
then $M_O$ is represented by a finite complex of projectives in
degrees $\geq a+n_U-n_O$. In particular
\[
 \begin{aligned}
 i_O^*\nabla_U&\text{ has cohomology in degrees }\leq-p_O,\\
 i_O^!\Delta_U&\text{ has a projective representative in degrees }\geq-p_O .
 \end{aligned}
\]
Both restrictions are perfect over $A_O$.
\end{lemma}
\begin{proof}
For $V=U,O$ the lattice kernel of $1+\epsilon_V$ is saturated of
rank $b-n_V$, and the image has finite index in $\Lambda^{\epsilon_V}$.
Choosing a basis beginning with the kernel factors $R\to A_V$ as a
quotient by $b-n_V$ equations $x_j-1$ followed by a finite \'etale map
of Laurent rings. For any perfect $A_V$-complex $B$ and any closed
point $v$ of $\Spec R$ in the image, the Koszul resolution at $v$ gives
\[
 B\dten_R k(v)\simeq
 \bigoplus_{u\mapsto v}(B\dten_{A_V} k(u))\otimes
             \bigoplus_{j=0}^{b-n_V}\big(\bigwedge\nolimits^j\C^{b-n_V}\big)[j].
\]
The exterior generators have cohomological degree $-1$. Indeed the
first $b-n_V$ Koszul operators vanish and the remaining equations cut
out the reduced finite fiber. Outside the image $B\dten_R k(v)=0$.
For nonzero $B$ the least degree occurring among its residue fibers
therefore drops by exactly $b-n_V$ on restriction to $R$, since the
top exterior power is nonzero. A Weyl automorphism only permutes the
closed points of $\Spec R$. The lower bound for $M_O$ is consequently
\[
                 a-(b-n_U)+(b-n_O)=a+n_U-n_O .
\]
For the zero complex the bound holds as well. In the lowest degree
below the bound the differential of a finite projective representative
is injective on every fiber, hence locally split injective with
projective cokernel. Remove the term and repeat.

Apply Proposition~\ref{prop:link-coefficients} to the two restrictions.
By Lemma~\ref{lem:enhanced-links} the input residue fibers of $B_*$
are in degrees $\leq-p_O$. The highest nonzero cohomology would
survive in a residue fiber by Nakayama's lemma, so this is also a
cohomology bound. Restriction of scalars leaves that bound unchanged.
For $B_!$ the input lower bound, including the shift $[p_U]$, is
\[
  a=d_U-d_O-p_U+p_O-p_U=-p_O+n_O-n_U,
  \qquad a+n_U-n_O=-p_O .
\]
Here $2(p_U-p_O)=d_U+n_U-d_O-n_O$ by the parity assertion.
The second equality gives exactly the required output bound on
projective terms. Both restrictions vanish outside the closure.
\end{proof}

\begin{lemma}\label{lem:panel-amplitude}
For each simple reflection $s$ and each pair of real orbits $O,U$,
the complex $i_O^*\Xi_s\Delta_U$ has a finite projective
representative over $A_O$ in degrees $\geq-p_O$.
\end{lemma}
\begin{proof}
By the first triangle of \eqref{eq:xi} it suffices to check
$i_O^*\Delta_s\Delta_U$. Fix an output flag $y\in O$. Let $D_y$
be the intersection of $U$ with the projective line of flags above
the partial flag of $y$, with $y$ removed. On distinct flags the
kernel has relative frame given by the simple reflection and a
free frame variable. At a fixed input flag the integration over
its compact frames is the Koszul calculation on the regular
system. More explicitly, the input frame loop corresponding to
$\lambda\in\Lambda$ translates
the regular kernel by the corresponding lattice basis element
in relative coordinates and acts on $\mathscr P_U$ by a unit
monomial. Changing the basis of the regular module by those units
reduces its cochains to the regular cochains of the torus. This
gives one free $A_U$-module in cohomological degree $b$, leaving
the output frame action related to the input action by $s$.
The frame integral thus cancels $[b]$ in the kernel shift.
Over $D_y$ the remaining coefficients form a rank-one local
system of free $A_U$-modules, say $\mathscr L_y$. The result is
\[
                R\Gamma_c(D_y,\mathscr L_y)[1+p_U].
\]
The affine line containing $D_y$ admits a trivialization of its
compact frames. The compactly supported cellular calculation of
Proposition~\ref{prop:link-coefficients} therefore applies to
$\mathscr L_y$ and commutes with specialization. By the simple-cell
calculation there, the output restriction to $R$ is the restriction
of this complex along $\alpha_U\circ s$. In particular the same
finiteness argument gives perfectness over $A_O$.

By Lemma~\ref{lem:orbit-amplitude} it suffices, after any residue specialization of
$\mathscr L_y$, to show vanishing of its compactly supported
cohomology below
\[
                   1+p_U-p_O+n_O-n_U .
\]
If the partial orbits are different the fiber is empty. Otherwise
use Lemma~\ref{lem:real-geometry} and the transitive compact case.
In a complex ascent the open affine line has $p$ larger by one
than the point and the same $n$, since the two Cartan involutions
are conjugate by $s$. From the point to the line the required
bound is zero. From the line to the point it is two, and the
fiber is the whole affine line. In a real ascent the discs have
$n$ smaller by one than the circle, because a split direction
in the rank-one Cartan becomes compact. Their real dimension is
larger by one, so $p$ is unchanged. For input $U$ the circle and
output $O$ a disc the bound is zero. In the reverse direction
the bound is two and the fiber is a union of open discs. In all
remaining nonempty cases the two numbers $p$ and $n$ are the
same for input and output. The bound is one. Each component is
noncompact, being a punctured circle, a punctured affine line,
a disc with at most one puncture, or the complement of a point
in the projective line in the compact transitive case. There
are no nonzero compactly supported locally constant sections on
such a component. The degree-two bounds above hold for any
local system since the planes and discs there are contractible.
This proves every required bound.
\end{proof}

\begin{proposition}\label{prop:all-tilting}
For every pure label the functor $\Xi_s$ preserves tilting objects.
In particular $\Xi_{\mathbf s}X_{\rm a}[p_C]$ is tilting for every
word $\mathbf s$, where $C$ is the closed real orbit for that label.
\end{proposition}
\begin{proof}
The objects $\nabla_U$ are compact by the stalk assertion of
Lemma~\ref{lem:orbit-amplitude} and the finite stratification.
The objects $\Delta_U$ have perfect costalks by the same lemma.
Thus all compact objects have perfect stalks and costalks over the
respective orbit rings, using generation by the $\Delta_U$.
Self-adjointness of $\Xi_s$ gives
\[
 \RHom_{A_U}(\mathscr P_U[p_U],i_U^!\Xi_s\nabla_O)
    \simeq\RHom_{A_O}(i_O^*\Xi_s\Delta_U,\mathscr P_O[p_O]),
\]
where we identify a regular system with the free module. By
Lemma~\ref{lem:panel-amplitude} the right side has cohomology in
degrees $\leq0$. Thus $i_U^!\Xi_s\nabla_O$ has cohomology in
degrees $\leq-p_U$. It has a finite projective representative
in those degrees by splitting off the acyclic top terms.

Let $D$ be tilting. Its stalk filtration, obtained by successively
extending by zero from an open orbit, has terms that are summands
of finite sums of $\Delta_U$. Its costalk filtration, using the
other open--closed triangle, has terms that are summands of finite
sums of $\nabla_U$. Apply $\Xi_s$. The first filtration and
Lemma~\ref{lem:panel-amplitude} show that each $i_O^*\Xi_s D$ has
a projective representative in degrees $\geq-p_O$. The second
filtration and the preceding adjunction similarly give a projective
representative of $i_O^!\Xi_s D$ in degrees $\leq-p_O$. In these
arguments extensions of projective complexes in a given range
stay in that range, by taking the cone of a map from a shifted
complex.

Filter $\Xi_s D$ itself by its costalks. Each piece is a sum up
to retracts and extensions of $\nabla_U[j]$ with $j\geq0$.
Lemma~\ref{lem:orbit-amplitude} gives $i_O^*\Xi_s D$ in degrees
$\leq-p_O$. Its projective representative in degrees $\geq-p_O$
therefore splits down to a single projective. Filter instead by
the stalks. The terms now use $\Delta_U[j]$ with $j\leq0$, so
the same lemma gives $i_O^!\Xi_s D$ a projective representative
in degrees $\geq-p_O$. Its upper cohomology bound again gives a
single projective. This proves preservation. On a closed orbit
shriek and star extension agree and the two restrictions are the
same regular system. This starts the induction.
\end{proof}

Let $\widehat{\mathcal A}_t^{\,c}$ denote the idempotent completion of
the scalar extension of the ordinary compact real category along
$R\to\widehat R_t$. The superscript refers to the compact category
before scalar extension. In particular its objects need not be killed
by powers of the maximal ideal. On the orbit $O$ the ring becomes
\[
 A_O\otimes_R\widehat R_t=
    \prod_{\substack{y\in\Spec A_O\\N_O(y)=t}}\widehat{(A_O)}_y,
 \qquad N_O([a])=a\epsilon(a).
\]
This is the finite ring decomposition used in Lemma~\ref{lem:singular-algebra}.
It is zero for an empty fiber. All four orbit operations on compact
objects extend to the completed categories. Indeed we proved
preservation of perfect coefficients above. The maps commute with
the frame action by equivariance and base change, including the
adjunction units and counits. Extending the adjunctions by scalars
therefore preserves the two filtration triangles. Concretely on
the compact generators this tensors each mapping complex with
$\widehat R_t$ and then allows retracts.

\begin{theorem}\label{thm:tilting-IC}
For $t\in T$ the indecomposable tilting objects of
$\widehat{\mathcal A}_t^{\,c}$ are indexed by triples
$(\xi,O,y)$ consisting of a pure label, a real flag orbit and a
point of $N_O^{-1}(t)$. The object has support $\overline O$ within
its label and restricts to the free rank-one module at $y$ in
degree $-p_O$ on $O$. The comparison of completed algebras gives
a bijection of these objects with the simple equivariant perverse
sheaves on $\mathcal Y_t$.
\end{theorem}
\begin{proof}
In $U_{\rm a}$ shift each summand for the label $\xi$ by $p_C$
for its own closed orbit. Distinct labels are orthogonal, so
there is no change of endomorphism algebra. Let $U'$ denote the
result after scalar extension to $\widehat R_t$. It is tilting
by Proposition~\ref{prop:all-tilting}. The compact generation and
concentration in Corollary~\ref{cor:words} give
\[
   \widehat{\mathcal A}_t^{\,c}\simeq\Perf(B_{t,\varnothing}),
             \qquad U'\longmapsto B_{t,\varnothing}.
\]
Indeed completion is flat, and tensoring the finite endomorphism
algebra over $R$ with $\widehat R_t$ selects precisely the factor
$e_t$ in its completion over $Z$. This also proves the assertion
when the completed category is zero.

For any two tiltings $D,D'$ the complex $\RHom(D,D')$ is concentrated
in degree zero. Use the stalk filtration of $D$ and the costalk
filtration of $D'$. The pairs of terms on different orbits have
zero Hom complex by adjunction. On the same orbit the two shifts
agree, and the calculation is between projective modules. Thus
$D$ corresponds to a perfect module $M$ concentrated in degree
zero whose derived dual into $B_{t,\varnothing}$ is also concentrated
in degree zero. Such a module is projective. To see this, first
remove the acyclic positive terms of a bounded projective complex
for $M$ by splitting surjections. If the lowest term is in a
negative degree, the dual differential onto its dual is surjective,
by vanishing of the top positive cohomology of the dual. Split
this surjection and dualize back to remove the lowest term.
Iteration proves the claim. Conversely every finite projective
comes from a summand of a sum of copies of $U'$, hence is tilting.
Proposition~\ref{prop:primitive-IC} gives the asserted bijection
with simple perverse sheaves.

We check the real indexing. The endomorphism ring of each
indecomposable is local by the corner calculation of
Proposition~\ref{prop:primitive-IC}. For a maximal orbit in the union
of two supports the restriction map on Hom of tiltings is surjective.
Indeed work on the closed union of the supports and remove this
open orbit. The obstruction to lifting a morphism on it belongs
to degree one of the maps from the stalk restriction of the first
object on the complement to the costalk restriction of the second.
This group vanishes by the same filtration calculation. The argument
also applies to the union of all maximal orbits, which are disjoint
there. For an indecomposable, its local endomorphism ring thus
surjects onto the product of the endomorphism rings on all these
orbits and coefficient factors. Only one factor can be nonzero and
its free rank must be one. The support, understood as the closure
of the nonzero strata, is the closure of this orbit. Two
indecomposables with the same triple are isomorphic. Lift the two
inverse maps on the open stratum. Their composites map to the
identity in a nonzero quotient of a local ring, so both are units.

Finally the classes of the standards for all triples are independent
in the Grothendieck group of $\widehat{\mathcal A}_t^{\,c}$. Each
standard is extension by zero of the free module on one completed
factor shifted by $p_O$. Taking alternating ranks of stalks on
these factors gives a diagonal matrix with entries $(-1)^{p_O}$.
On the other hand this Grothendieck group is generated by the
indecomposable projectives, by taking the alternating sum of a
bounded projective representative. The injective indexing just
proved must therefore exhaust all triples.
\end{proof}

\section{Standard and costandard extensions}\label{sec:extensions}

Let an indecomposable tilting object and its matched intersection
complex be given. To compare the two canonical extension maps we
need a single filtration that is visible in both realizations. We use
relative positions rather than individual orbit closures.

\subsection{Relative position and the two extensions from an orbit}

The bijection in Theorem~\ref{thm:tilting-IC} also determines what
happens to standard and costandard objects. The order we need is the
Bruhat order on the positions of pairs of flags in the \emph{absolute}
flag variety. It works unchanged when the centralizer of the parameter
has fewer roots than $G$.

For a real orbit $O$ let $z(O)$ be the position of a flag $F$ and
its conjugate in the real form of that orbit. For a parameter
orbit $D$ let $z(D)$ be the position of $F$ and $sF$ in
\eqref{eq:abv-J} with $J=\varnothing$. Both belong to
$\{z\in W:z\theta(z)=1\}$. In either space the union for a lower
ideal of positions is closed, by pullback from pairs of flags.

\begin{lemma}\label{lem:two-counts}
Fix $z$ with $z\theta(z)=1$ and let $\epsilon=z\theta$.
At fixed $t$, the number of real triples in Theorem~\ref{thm:tilting-IC}
of position $z$ and the number of simple equivariant perverse sheaves
whose dense orbit has position $z$ are both
\[
       \big|X^*(\pi_0(T^\epsilon))\big|\,
       \big|\{y\in T/(1-\epsilon)T:N_\epsilon(y)=t\}\big|,
       \qquad N_\epsilon([a])=a\epsilon(a).
\]
Distinct orbits in either list at a fixed position are open and closed
relative to that position.
\end{lemma}
\begin{proof}
On the real side allow the torsor to vary and carry the two flags to
the standard pair of position $z$ in $H$. Let $n_z$ be the pinned
representative in $H$, let $r_H=(2\rho_H^\vee)(i)$ and let $\sigma$
be quasi-split conjugation. Then $h_z=r_H^{-1}n_z$ interchanges the
pair after $\sigma$, and
\[
       h_z\sigma(h_z)=r_H^{-1}z(r_H)n_z n_{z^{-1}}=1
\]
by \eqref{eq:tits}. The remaining choices modulo change of frame
are the first Galois cohomology of $B_H\cap{}^z B_H$ for
$\Ad(h_z)\sigma$. Projection to the Cartan is split for this action,
and a twist of the radical has a central filtration by real vector groups.
First cohomology vanishes on each such group by averaging, so we can
successively change the lift to eliminate each unipotent component.
The exponential sequence of the torus, with conjugation $-\epsilon$ on
the period lattice, now gives
\[
 H^1(\R,T_H^{\rm twist})=
 \ker(1+\epsilon:\Lambda\to\Lambda)/(1-\epsilon)\Lambda
       =X^*(\pi_0(T^\epsilon)).
\]
For the second equality take the torsion of
$X^*(T^\epsilon)=\Lambda/(1-\epsilon)\Lambda$. On rational coinvariants
the norm is injective and its target is torsion-free over $\Z$.
This counts pairs $(\xi,O)$, since fixing a torsor leaves exactly
its real automorphism group to act on the first flag. The
stabilizer of that flag is the
real form of the pair stabilizer. Hence all these orbits have real
dimension $\dim_\C H-\dim_\C(B_H\cap{}^z B_H)$. Their frontiers
cannot meet another orbit of this dimension. The possible coefficient
points are the indicated norm fiber by \eqref{eq:real-coeff}.

For parameters use Lemma~\ref{lem:intrinsic}. A semisimple odd
element in $J_z a_z$ is conjugate under $U_z$ to $a a_z$ with
$a\in T$, by the diagonalizable cocycle argument in
Lemma~\ref{lem:t-summand}. Two such torus representatives are
conjugate precisely when they have the same image in
$T/(1-\epsilon)T$, by projecting a conjugator to $T$. Each point
of the norm fiber does occur, since $(a a_z)^2=t$ makes $a a_z$
semisimple. The map to this finite set is the restriction of the
torus quotient map in Lemma~\ref{lem:intrinsic}, and thus separates
the orbits within this position. The stabilizer is
$T^\epsilon\ltimes U_z^{a a_z}$, with connected radical by exponential
coordinates. Its component group gives precisely the characters in
the formula. This proves the two counts without having to specify
which character matches which point.
\end{proof}

\begin{lemma}\label{lem:word-position}
For each real orbit $O$ there is a word applied to the closed object
of its label such that the following hold.
\begin{enumerate}
\item The real word, with the closed-orbit shift $[p_C]$, is supported
in positions $\leq z(O)$ and its restriction to $O$ contains
$\mathscr P_O[p_O]$.
\item On every full flag slice of the central completion, the
corresponding spectral word is supported in positions $\leq z(O)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a closed real orbit the position is $w_I$ by the Levi description
in Section~\ref{sec:real}. Its spectral coefficient is supported over
odd-stable parabolics of type $I$, so both flags refine the same
parabolic. This gives position in $W_I$, hence at most $w_I$.
The support description on the slice follows from
Lemma~\ref{lem:word-ic}.

For an upper orbit use the projection of Lemma~\ref{lem:real-geometry},
and let $U$ be the lower orbit. Write $s$ for the simple reflection,
$v=z(U)$ and $w=z(O)$. Then $v$ and $w$ are the minimum and maximum
of the same double coset $W_s v W_{\theta(s)}$. Indeed projecting
both flags retains that double coset. There are precisely two
twisted involutions in a nonsingleton such coset, namely its
extremes. Indeed let $v_0$ be the minimum. The map
$x\mapsto\theta(x^{-1})$ fixes the minimum by uniqueness and interchanges
$sv_0$ and $v_0\theta(s)$. If these coincide, the coset has two elements.
Otherwise both middle elements are exchanged and the maximum is
$sv_0\theta(s)$. The dimension
formula in Lemma~\ref{lem:two-counts} is $\dim_\C(H/B_H)+\ell(z)$.
Thus the change of orbit dimension forces the indicated order.

Apply $\Xi_s$ to the word for $U$. Both on real flags and on the
constant parameter flags this operation varies the two refinements
over the partial pair. The first assertion follows for the real
kernel from \eqref{eq:xi}, and the description of the spectral
operation is Theorem~\ref{thm:local-actions}. Starting with positions
$\leq v$ the new positions are $\leq w$. In fact the closure of
the position $v$ maps into the closure of its partial position,
whose full inverse image is the closure of the maximum $w$ by
smoothness and density of the largest cell in each refinement.
Over the partial orbit of the chosen output, no position strictly
below $v$ can contribute, by minimality. The real lower fiber
is a single orbit of the partial stabilizer, a point or the real
circle. Consequently the only input there comes from $U$.
At the upper orbit the identity term of \eqref{eq:xi} vanishes.
We recall the coefficient calculation from the proof of
\cite[Lemma~2.5]{DY26a}. Let $D_p\subset D_U$ be the image in the
input frame of the stabilizer of a lower and an upper flag over
our partial flag. This subgroup has finite index in $D_U$. In a
complex ascent the translations of the upper affine line have
trivial Cartan image. In a real ascent the connected compact part
at a lower point acts trivially on the real projective line.
Thus the frame correspondence on the regular summand is
\[
 T_H^c/D_U \ \longleftarrow\ (T_H^c/D_p)\times T_H^c
             \ \xrightarrow{\ ([h],k)\mapsto[s(h)k]\ }\ T_H^c/D_O.
\]
The first map forgets $k$ and takes the indicated finite covering.
The regular input restricts along that covering to a free system
of rank $[D_U:D_p]$, while the kernel supplies the regular system
in $k$. For the second map the Koszul complex on the lattice of
the connected kernel gives the regular quotient module in its
top degree. The remaining finite covering induces the regular
module from a sublattice. This gives at least one regular summand
on each upper orbit. It splits off since the operation on this
fiber is additive, and its degree is $-p_O$ by
Proposition~\ref{prop:all-tilting}. This proves the induction.
\end{proof}

\begin{proposition}\label{prop:position-preserved}
The bijection of Theorem~\ref{thm:tilting-IC} preserves relative
position.
\end{proposition}
\begin{proof}
For a triple $(\xi,O,y)$ use the word of Lemma~\ref{lem:word-position}
and complete at $t$. The free summand at $y$ on the maximal stratum
implies that the corresponding indecomposable occurs in this word.
Indeed decompose it as a finite projective by
Theorem~\ref{thm:tilting-IC} and use the disjointness of the maximal
orbits in Lemma~\ref{lem:two-counts}. The word need not be one of
the chosen reduced expressions. Lemma~\ref{lem:system-colors}
compares all such word retracts, and
Proposition~\ref{prop:recovered-degrees} computes the same maps on
completion. Therefore a periodized shift of the matched intersection
complex is a summand of the spectral word on the slice. Its
restriction to its dense orbit is nonzero even after periodization.
Lemma~\ref{lem:word-position} gives $z(D)\leq z(O)$.

For every lower ideal we have thus obtained an injection of the
real list for that ideal into the parameter list for it. Their
cardinalities agree by Lemma~\ref{lem:two-counts}. Apply surjectivity
first to the ideal of strict predecessors of $z(O)$ and then to the
ideal including $z(O)$. This forces $z(D)=z(O)$.
\end{proof}

We now work with perfect graded modules, to include the free completed
objects. Set $J=\varnothing$ and write $E=E_\varnothing^{\rm co}$,
$E^{\rm fl}=E_\varnothing^{\rm fl}$. Let $\mathscr V_t=\Perf^{\rm gr}(E)$,
the thick category generated by all internal translates of the free
graded dg module. It has two realizations
\begin{equation}\label{eq:two-realizations}
  \widehat{\mathcal A}_t^{\,c}
     \xleftarrow{\ a\ } \mathscr V_t
     \xrightarrow{\ b_t\ } D^b_c(\mathcal Y_t).
\end{equation}
On the left use the inverse regrading of Theorem~\ref{thm:graded},
forget the internal degree, extend along $E^{\rm fl}\to B_{t,\varnothing}$
and use the shifted generator $U'$ of Theorem~\ref{thm:tilting-IC}.
On the right forget the internal degree and tensor with $L_t$ over
$E$ as in Proposition~\ref{prop:supported-Morita}. Before introducing
the grading this identifies $\Perf(E)$ with $D^b_c(\mathcal Y_t)$ by
Corollary~\ref{cor:two-thick}. These perfect module
constructions are separate from restricting to torsion in
Theorem~\ref{thm:graded}.

Choose an occurrence $I_\alpha[d_\alpha]$ in $L_t$ of each simple
perverse sheaf $I_\alpha$. Write $D_\alpha$ for its dense orbit,
$j_\alpha$ for the inclusion of this orbit and
$L_\alpha=j_\alpha^* I_\alpha[d_\alpha]$. Let $P_\alpha$ be the
summand of the graded free module cut out by the projector onto
this occurrence. The projector has internal and cohomological
degree zero. Then $b_t(P_\alpha)=I_\alpha[d_\alpha]$ and
$a(P_\alpha)$ is the corresponding indecomposable tilting.
Other occurrences give translates of the same graded projective,
allowing cohomological shifts as well, by the even difference of
the shifts in Proposition~\ref{prop:primitive-IC}.

\begin{lemma}\label{lem:graded-closed}
For a lower ideal of positions let $\mathscr V_-\subset\mathscr V_t$
be generated as a thick subcategory by the $P_\alpha$ on these
positions and all their internal translates. Its inclusion has
both adjoints. The functors $a$ and $b_t$ take the two orthogonals
of $\mathscr V_-$ into the respective orthogonals of the objects
supported on these positions.
\end{lemma}
\begin{proof}
Let $e$ be the sum of the projectors onto all occurrences on the
chosen positions and $E_-=eEe$. The empty ideal gives the zero
category, so assume that $e\ne0$. Tensor product with $eE$ embeds
$\Perf^{\rm gr}(E_-)$ fully faithfully with image $\mathscr V_-$,
as seen on free modules and their translates. On unrestricted
modules its right adjoint sends $M$ to $Me$. To obtain also a
left adjoint on perfect objects, use the same restriction on the
left module $M^\vee=\underline{\RHom}_E(M,E)$ and dualize back
over $E_-$. Here the underline keeps the internal grading. The
tensor and dual adjunctions on finite projectives verify this
formula if $Me$ and $eM^\vee$ are perfect on the corresponding
sides.

After forgetting the internal grading the inclusion identifies
with closed direct image for the union of positions, by the right
realization in \eqref{eq:two-realizations}. In detail the summands
of $L_t$ on this union generate its bounded constructible category
by the same truncation argument, and their dg algebra is the
corner $eEe$ by the entrywise formality of Lemma~\ref{lem:purity}.
Closed direct image has both adjoints on these bounded categories,
ordinary and extraordinary restriction. Testing the right adjoint
against the free module gives $Me$, which is therefore perfect.
For the left adjoint test maps into the free module. The left
module of these maps is $eM^\vee$, the dual of the perfect
representing object, so it too is perfect.

An internally graded module whose underlying dg module is perfect
is graded perfect. To see this, maps preserving the grading are
a natural retract of all maps after forgetting it. On a graded
free bar resolution take, on each homogeneous input, the part of
the output of the same internal degree. The projection is linear
over the graded algebra because multiplication adds internal
degrees, and it commutes with the differential. The resolution
also computes the underlying derived maps after forgetting the
grading. Hence maps preserving the grading commute with arbitrary
sums by the retract formula. This gives compactness and thus
perfectness, since the translates of the free object compactly
generate. The proof works also for left modules. This establishes
the adjoints.

For graded perfect objects, vanishing of maps to all internal
translates of another object implies vanishing of the underlying
mapping complex, by the direct sum formula of
Theorem~\ref{thm:graded}. This works before or after inverse
regrading since we test all cohomological degrees as well.
Extension to $B_{t,\varnothing}$ preserves this vanishing for
perfect objects. Indeed mapping complexes commute with this
central completion by finite projective resolutions and flatness
of $S\to\widehat S_{\mathfrak a}$. In the right realization the
objects of $\mathscr V_-$ generate the bounded category on the
closed union. On the left their images generate the completed
compact category there. To verify this use
Proposition~\ref{prop:position-preserved}. On a maximal position
each tilting gives the regular coefficient on its own orbit and
factor. The cone of the map from extension by zero of that
coefficient lies on strictly smaller positions, by
Lemma~\ref{lem:two-counts}. Induction gives all the standards,
which generate by the stalk filtration. This proves both
orthogonality assertions.
\end{proof}

\begin{theorem}\label{thm:extensions}
Let $(\xi,O,y)$ correspond to $I_\alpha$ by
Theorem~\ref{thm:tilting-IC}. In the common graded category
$\mathscr V_t$ there are maps
$\Delta_\alpha^{\rm gr}\to P_\alpha\to\nabla_\alpha^{\rm gr}$
whose two realizations are the canonical maps
\[
\begin{aligned}
 b_t:\ &j_{\alpha!}L_\alpha\longrightarrow I_\alpha[d_\alpha]
                     \longrightarrow j_{\alpha*}L_\alpha,\\
 a:\ &i_{O!}\widehat{\mathscr P}_{O,y}[p_O]\longrightarrow a(P_\alpha)
                     \longrightarrow i_{O*}\widehat{\mathscr P}_{O,y}[p_O].
\end{aligned}
\]
Here $\widehat{\mathscr P}_{O,y}$ is the regular module on the
completed factor at $y$, and we choose the identification of the
restriction of the tilting with this shifted system.
\end{theorem}
\begin{proof}
Take the ideal of strict predecessors of $z(O)=z(D_\alpha)$.
Write $h$ for the inclusion in Lemma~\ref{lem:graded-closed} and
$h^L,h^R$ for its left and right adjoints. Let
\[
 \Delta_\alpha^{\rm gr}=\fib(P_\alpha\to hh^L P_\alpha),\qquad
 \nabla_\alpha^{\rm gr}=\cone(hh^R P_\alpha\to P_\alpha).
\]
The unit and counit triangles place the first object in the left
orthogonal and the second in the right orthogonal of $\mathscr V_-$.
Both maps are isomorphisms off the smaller positions after either
realization. In the closed union of positions $\leq z(O)$ the
complement of the smaller positions consists of the disjoint open
orbits of that position. Each middle object restricts to its
specified local system on exactly one of these orbits and vanishes
on the others. By Lemma~\ref{lem:graded-closed} the first realized
object has zero ordinary restriction to the smaller closed union,
by adjunction to closed direct image. The last has zero extraordinary
restriction there by the other adjunction. The two open--closed
triangles consequently identify them with the two extensions in
the statement. Adjunction identifies the maps by their restrictions
to the open orbits. This gives both rows.
\end{proof}

\section{The graded finite Hecke action}\label{sec:graded-Hecke}

A simple kernel can change the mark. Accordingly fix the entire orbit
$Wt$ first. Let $\mathcal H_{Wt}$ be the subcategory of the ordinary
finite Hecke category supported at $\mi$ for invariant monodromy.
Its unit is $\Gamma_\mi\one$, where $\Gamma_\mi$ is the torsion
projection of Lemma~\ref{lem:torsion-end}. It acts on
$\bigoplus_{t'\in Wt}\mathcal C_{t'}$. We use the two marks on a
kernel to take a matrix entry of this action. On the parameter side
use $b_0=t$, $D=M_t$, $F=\Bcal_G^t$ and $E_2=[F^2/D]$ of
Section~\ref{sec:complete-convolution}. The action on
$\bigoplus_{t'\in Wt}\mathcal D_{t'}$ is \eqref{eq:chain-action}
in ordinary sheaves.

\begin{theorem}\label{thm:graded-action}
For every $t\in T$ the full flag equivalences of
Theorem~\ref{thm:graded} on $Wt$ admit compatible graded monoidal
and module comparisons
\[
 \begin{aligned}
     \mathcal H_{Wt}^{\rm gr}&\simeq
                         \big(\Shv(E_2)^{\rm gr}\big)^{\rm sh},\\
     \bigoplus_{t'\in Wt}\mathcal C_{t'}^{\rm gr}&\simeq
                  \Big(\bigoplus_{t'\in Wt}
                           \mathcal D_{t'}^{\rm gr}\Big)^{\rm sh}.
 \end{aligned}
\]
These comparisons preserve both marks of a kernel. In particular
the $t,t$ entry acts on the comparison at $t$ and on the parameter
side has underlying category
$\Shv([\, (M_t/(M_t\cap B))^2/M_t\,])$.
\end{theorem}
\begin{proof}
We give the construction on products, since a grading on unary
endomorphisms alone does not determine the graded action.

\smallskip
\noindent\emph{Ordinary complexes of maps.}
Use the lists in Lemma~\ref{lem:system-colors}. For a kernel color
let $D_x$ be its bounded complex of ordinary sheaves on $E_2$ from
Lemma~\ref{lem:multi-pure}. For a module color use the corresponding
ordinary word on the flag slices, starting with the chosen shifts
in Lemma~\ref{lem:word-ic}. We may and do take their sum on each
mark to be $L_{t'}$ of Proposition~\ref{prop:recovered-degrees}.
For any profile let
\[
    C_n(x_1,\ldots,x_a;y)=
         \Ext^{2n}(D_{x_1}\star\cdots\star D_{x_a},D_y)
\]
with the last input a module object when appropriate. Include
the empty product on the kernel side. On each even pair the
stabilizer in $D$ is connected. Indeed it lies in $D^\circ$ by
the first flag, and is an intersection of two Borels there,
a torus times a connected unipotent group. Thus the character
projection on $E_2$ is the identity. On module orbits the same
conclusion follows from Lemma~\ref{lem:t-summand}.

Odd Ext vanishes on every profile. In fact the calculation of
Proposition~\ref{prop:recovered-degrees} applies to a product and
a target, using Theorem~\ref{thm:local-actions} and
\eqref{eq:multi-period}. It identifies the completed ordinary real
maps with
\begin{equation}\label{eq:finite-series}
        \prod_n C_n(x_1,\ldots,x_a;y)
\end{equation}
in degree zero, and zero with the product of the odd Ext groups.
These identifications preserve substitutions by
Lemma~\ref{lem:system-colors} and the projection formula. In every
profile there is a lower bound on $n$. Going through a fixed finite
tree therefore gives a finite sum in each specified degree.

The ordinary products $D_{x_1}\star\cdots\star D_{x_a}$ are sums
of shifts of simple perverse sheaves by
Lemma~\ref{lem:multi-pure}. Each summand $I[d]$ of such a product
occurs, up to an even shift, in a color of the same output type.
Indeed apply the word retraction of Lemma~\ref{lem:system-colors}
on the periodic slices. Expand the two arrows through the shifted
simple summands of the colors. The component of the composite in
$\End(I)$ is the identity. After removing shifts every Ext degree
is nonnegative, so some intermediate summand must contribute
degree zero on both arrows. It must be $I[e]$ with $e-d$ even.
This argument applies also to the unit. Thus in the graded additive
categories of the colors each product is represented by a retract
of a finite sum of their translates.

\smallskip
\noindent\emph{The grading on products.}
Take the direct sum of the $C_n$ in each profile, with internal
degree $n$. Make two choices of cohomological degree, $0$ and $2n$,
both with zero differential. Substitutions are those of ordinary
Ext and preserve the internal degree. In the second choice, forgetting
the internal grading recovers the ordinary mapping systems of
the $D_x$ by the part of Lemma~\ref{lem:local-system-formal}
before adjoining the period. In the first choice, forgetting the
grading and then including finite sums into \eqref{eq:finite-series}
gives a map to the completed real systems. On the latter we use
ordinary degree-zero truncation, since the real maps between words
before periodization are concentrated in degree zero and the
completion is flat.

We describe the universal maps before adjoining cones and colimits.
For an occurrence of $I[d+2k]$ in a product, use the summand for
$I[d]$ of a color, with internal shift $\langle-k\rangle$ and,
in the second convention, cohomological shift $[2k]$. In fact the
projection from $I[d+2k]$ to $I[d]$ using the identity on $I$
has Ext degree $2k$, and the inclusion has degree $-2k$.
With these shifts the two maps have bidegree $(0,0)$. Taking
the direct sum of the projections gives the universal map to the
proposed representative of the product.

To check universality also inside a longer product, insert the
projections in the specified consecutive slots. Substitution of
the inclusions gives the inverse on complexes of maps, since the
projections and inclusions are matrix entries of the actual
decomposition on the flag stack. The two matrix identities are
homogeneous and so hold in either grading. In particular a
composite of universal maps is again universal. The enriched
Yoneda lemma now gives the associativity and unit identifications
with all their coherences. Indeed the space of representatives
together with their universal map is contractible, and all paths
of comparison identify the same composite map.

Extend the products to cones and retracts by exactness and to the
categories of modules over the unary algebras by colimits in each
variable. This extension is determined by the free bar resolution
in each slot. The regrading $V_n\mapsto V_n[-2n]$ identifies the
two systems, since it takes $\langle-k\rangle$ to
$\langle-k\rangle[2k]$ and the internal degrees add under substitution.

\smallskip
\noindent\emph{The support condition and the unit.}
Use the same faithful representation as in Lemma~\ref{lem:frame-compact}
on all flag diagrams, via the even $D$-torsor. The Chern classes
$c_i$ have degree $i$ internally. They give a central action of $S$
through the diagonal unit in the two graded systems. To check this
on a chain, all flag maps pull back the very same vector bundle.
Cup product with a pulled-back class and the projection formula
move that class through each matching and projection. This gives
the same substitution on any slot, including the diagonal. These
are identities of the graded systems with zero differential.
To retain the action on the complexes themselves, include the cochains
from $B\mathrm{GL}_N$ in the weight truncations of
Lemma~\ref{lem:graded-Ext} together with the profiles of
Lemma~\ref{lem:local-system-formal}. A Chern insertion contributes its own
weight and involves no change of color. For every substitution, the two
weight corrections at each internal color cancel. The same truncation
adjunction therefore applies to all slots at once, including the maps
of proper direct image on the partial flags.

Restrict both systems of categories to $\mathfrak a$-torsion
modules. Their products preserve this support even if just one
factor has it. The new unit is $\Gamma_{\mathfrak a}$ of the
previous one, since the tensor of the fibers of the localization
maps acts as the identity there. The comparison of the two
projected units and its iterates is given by the torsion adjunction
as in Theorem~\ref{thm:local-actions}.

For the module colors the verification after forgetting the grading
is already Theorem~\ref{thm:graded}. For clarity we check that
the same verification applies to the kernel colors. The sum $D_H$
of those colors generates the ordinary $D$-module category on
$E_2$. Apply $\Gamma_\mi$ to the spectral kernel generator,
use Theorem~\ref{thm:local-actions}, and forget the free period as
in Proposition~\ref{prop:recovered-degrees}. There are finitely many
orbits on $F^2$ under $D$ by Bruhat decomposition on pairs of flag
components for $D^\circ$. The frame bundle is again a variety,
$\mathrm{GL}_N\times^D F^2$. The proof of
Lemma~\ref{lem:frame-compact} thus gives a compact generator
$\mathsf K D_H$ of ordinary sheaves on $E_2$. The finite frame
calculation and the induction on the fibers of the $c_i$ in
Lemma~\ref{lem:graded-Ext} give finiteness of
$\Ext^\bullet(D_H,D_H)$ over $S$. Apply the proof of
Proposition~\ref{prop:supported-Morita} to $D_H$ with its Chern action.
Evaluation on the perfect Koszul module gives $\mathsf K D_H$, so the
second ungraded supported category is $\Shv(E_2)$.
The tensor functor with the geometric colors respects all products,
by its construction on profiles and extension by colimits. In
particular the projected unit goes to the ordinary diagonal unit.
One can also check this directly, since positive Chern classes vanish
on a trivializing atlas, where the localizations vanish.

For the first choice the map to \eqref{eq:finite-series} on the
unary algebra is completion at $\mathfrak a$ by the degree
estimates of Lemma~\ref{lem:two-topologies}. It gives an equivalence
on torsion modules with the completed real category supported at
$\mi$ by that lemma's radical argument, since the real kernel
algebra is finite over $Z$. The latter category agrees with
$\mathcal H_{Wt}$ by flat completion on the Koszul generators,
as in Lemma~\ref{lem:singular-algebra}. These identifications
respect products. Indeed the maps on each profile are the finite
series inclusion and the original completion map from real words,
respectively. Both preserve substitutions. The resulting functors
on supported categories are equivalences on the underlying
categories, hence carry their units to units by the unit property.
The graded Koszul translates compute the change of scalars
forgetting the internal grading as in Theorem~\ref{thm:graded}.

Finally the projector of a mark on an endpoint becomes restriction
to the corresponding union of components of the flag variety by
Lemma~\ref{lem:t-summand}, applied to that endpoint. Such a projector
is in ordinary Ext degree zero and thus also in internal degree
zero. Splitting these projectors proves the assertion on matrix
entries, including the description of the $t,t$ entry.
\end{proof}

The passage to supported categories above used only the two ideal inclusions
in Lemma~\ref{lem:two-topologies}. They do not determine the image of a particular
Cartan coordinate. For the prescribed central character we compute that image in
Lemma~\ref{lem:central-coordinate} before taking the fiber.

\section{Localization at a singular infinitesimal character}\label{sec:localization}

We now relate the geometric operation of \eqref{eq:algebra-tower}
to translation of representations. This requires a logarithm, even
though the geometric operation did not require one. Let
$\mathfrak h=\Lie H$, $\mathfrak t_H=\Lie T_H$ and $\rho_H$ be the
half-sum of the roots in $\mathfrak n=\Lie N_H$. Identify
$\mathfrak t_H^*=\Lie T$. Let $U=U(\mathfrak h)$ and use the
Harish-Chandra isomorphism in which a highest weight $m$ has
infinitesimal character $[m+\rho_H]$. Let $\kappa\in\mathfrak t_H^*$
be dominant in lexicographic order on the real and imaginary parts.
Thus $\Re\kappa$ is dominant and $\Im\kappa$ is dominant for its
vanishing roots. A Weyl conjugate with these properties always exists.
Let $J$ consist of the simple roots vanishing on $\kappa$, using the
root system of $G$. Write $K_\xi$ for the complexification of a maximal
compact subgroup of $H_\xi(\R)$. We use the derived category
\[
 \mathcal M_{[\kappa]}=
 \bigoplus_{\xi\in\Theta}\big(U\text{-}\Mod_{[\kappa]}\big)^{K_\xi}.
\]
Here the support means local nilpotence of the maximal ideal of
$[\kappa]$ in the center on cohomology. The superscript means strong
derived equivariance, that is, descent for the action of the group
with infinitesimal action given by the inclusion of its Lie algebra
in $U$. In particular we keep the identification of the two
infinitesimal actions in descent. This convention specifies the
category without a realization assertion about the derived category
of an abelian category of finite length modules.

Write $X=H/B_H$, $Y=H/N_H$ and $\pi:Y\to X$. Let
$\mathscr D=(\pi_*\mathscr D_Y)^{T_H}$ be the extended differential
operators. We use left modules. In a trivialization over $V\subset X$
this algebra is $\mathscr D_V\otimes\OO(\mathfrak t_H^*)$, with
polynomial coordinates the Euler operators $E$ of the right torus.
Let $\mathscr D_d$ denote the reduction $E=d$. We will use
\begin{equation}\label{eq:HC-log}
 d=-\kappa-\rho_H,\qquad
 t=\exp(2\pi i d)=(2\rho_G^\vee)(-1)\exp(-2\pi i\kappa).
\end{equation}
To check the first equality, consider the point distribution at the
base flag. On a local generator of Euler parameter $d$ the left
Cartan acts at the base flag with weight $-d$, by inverse translation
on functions. The coordinates in the opposite cell contribute
$\sum_{\beta>0}\beta x_\beta\partial_{x_\beta}$. On a distribution
killed by all $x_\beta$ this contributes $-2\rho_H$. The distribution
is killed by $\mathfrak n$, and the opposite root derivatives give
the free Poincar\'e--Birkhoff--Witt basis of its global sections.
Its highest weight is therefore $m_e=-d-2\rho_H$. For the second
equality, horizontal sections in a torus coordinate $z$ are
multiples of $z^{-d}$. The loop in Section~\ref{sec:real} runs in
the inverse direction. This accounts for both signs.

In particular $\gamma(t)=1$ for $\gamma\in J$. For $s^2=t$ write
$s^{-1}=g\tau$. Since $\tau^2=(2\rho_G^\vee)(-1)$, we have
\begin{equation}\label{eq:HC-ABV}
     g\theta(g)=\exp(2\pi i\kappa),\qquad
     Z_G(t)=Z_G(\exp(2\pi i\kappa)),\qquad Z_G(s)=G^{\Ad(g)\theta}.
\end{equation}
Inversion intertwines conjugation, so these equations change the
description of every summand of \eqref{eq:abv-J}, including its
stabilizer. They explain the central factor when one uses a pinned
lift and highest-weight parameters together.

\begin{theorem}\label{thm:twisted-matsuki}
Let $H_\R$ be a real form of $H$, let $K_c$ be a maximal compact
subgroup and $K$ its complexification. For a Cartan twist on $X$
the functor from $H_\R$-equivariant to $K$-equivariant bounded
constructible sheaves given by forgetting to $K_c$ and applying
the left adjoint of restriction from $K$ is an equivalence. The
inverse forgets to $K_c$ and uses the right adjoint of restriction
from $H_\R$.
\end{theorem}
\begin{proof}
\cite[Theorem~6.6\textup{(2)}]{MUV92}, in the adjunction conventions
of \cite[(1.2) and \S6.2]{Ch21}.
\end{proof}

Let $\mathcal E_d$ be the direct sum of the categories of strongly
$K_\xi$-equivariant quasi-coherent $\mathscr D$-modules on $X$ with
generalized Euler parameter $d$. We use derived functors throughout.

\begin{lemma}\label{lem:HC-torus}
There is an equivalence $\mathcal E_d\simeq\mathcal C_t$.
The identification of the completed coefficient rings is the formal
exponential of \eqref{eq:HC-log}. Replacing $d$ by $d+\nu$ for a
character $\nu$ of $T_H$ corresponds to tensoring on $X$ by the
line $\mathscr L_\nu$ of functions $f(yh)=h^\nu f(y)$ on $Y$.
This operation induces the identity after trivializing the line on $Y$.
\end{lemma}

\begin{proof}
We give the argument for a single summand. First extend operators from
$\mathscr D$ to $\mathscr D_Y$. Locally this takes an Euler module
$M$ to $\bigoplus_{\nu\in X^*(T_H)}z^\nu M$, with $E$ acting by
$E|_M+\nu$ on the indicated copy. Conversely, in a module which is a
sum of generalized eigenspaces for $d+X^*(T_H)$, multiplication by
$z^\nu$ identifies the $d$ and $d+\nu$ spaces. Taking the $d$ space
is an inverse. In the derived statement the $d$ part is derived
sections with support at $d$ for the polynomial operators. To see
the inverse formula, compute these sections by the fibers of
localization on the coordinates of $E-d$. On cohomology supported
on the indicated discrete sum only the $d$ part survives, and it
survives unchanged. This calculation is valid for unbounded complexes
by the finite length of the localization complex. It is intrinsic
under change of trivialization and works over each level of the
equivariance diagram. Multiplication of local frames gives the formula
for $\mathscr L_\nu$, including compatibility for sums of characters.

We explain the constructibility and size conditions for applying
Theorem~\ref{thm:rh}. On the inverse image of a $K$-orbit the
quotient by $K$ maps to $T_H/D$, where $D$ is the image of the
flag stabilizer in the frame torus. Its kernel on stabilizers is a
subgroup of a conjugate of $N_H$, hence unipotent. Locally after
lifting from $T_H/D$ to $T_H$ the extra factor is the classifying
stack of this unipotent group. On its nerve the pullbacks of a
complex on the base have their original maps, since every power of
the group has de Rham cohomology $\C$. Descent therefore gives the
category on the base. Indeed all the descent maps of an object are
between such pullbacks and are determined there by the constant
cosimplicial diagram. The same argument applies with ordinary
cochains.

On the quotient torus use the Euler calculation again. Its character
lattice embeds in $X^*(T_H)$, with image the characters trivial on
$D$. The Euler weights must lie in the intersection of $d+X^*(T_H)$
with the annihilator of $\Lie D$. If nonempty this intersection is
a finite union of cosets of the quotient character lattice, since
$D/D^\circ$ is finite. Each coset gives modules supported at a
single point of a polynomial ring, generated by its residue field.
These generators are regular singular connections of rank one.
Their horizontal systems are exactly the characters of the
fundamental group of the quotient torus pulling back to $t$ in the
inverse frame convention. In fact two logarithms on the quotient
give the same character precisely when their difference is in its
character lattice. Changing between ordinary and extraordinary
restriction to an orbit can introduce an integral frame weight,
which preserves the displayed set of weights.

There are finitely many $K$-orbits. Extensions by zero of these
generators generate by the open and closed triangles. To see this
also for arbitrary differential modules, use the adjunction for
regular holonomic generators proved after Theorem~\ref{thm:rh}.
Restriction, ordinary open direct image and the functors for
closed support preserve the Euler condition. On a trivialization
they act in the base of the torus bundle, as one sees by using
localization at functions on that base and the normal derivatives
for a closed immersion. Costalks commute with sums by these same
formulas. On each torus the generator is compact by the finite
Koszul resolution, so the extensions by zero are compact.
Theorem~\ref{thm:rh} identifies maps between them by descent.
On the Betti side their compactness follows from the same finite
link calculation as in \cite[proof of Lemma~2.5]{DY26a}, and
successive open--closed triangles give generation. This proves
the equivalence with $K$-equivariant generalized monodromic
sheaves. On a finite coefficient system write the Euler operator
in one coordinate as $d_i+D_i$ with $D_i$ nilpotent. The
horizontal transport is $z^{-d_i}\exp(-D_i\log z)$. Following the inverse loop
adds $-2\pi i$ to $\log z$. Thus for the resulting monodromy $T_i$,
\[
 T_i=\exp(2\pi i d_i)\exp(2\pi iD_i),\qquad
 D_i=\frac{1}{2\pi i}\log\bigl(\exp(-2\pi i d_i)T_i\bigr).
\]
The logarithm of the unipotent part is a finite sum on each finite quotient.
Both formulas commute with reduction by any power of the maximal ideal.
In the commuting coordinates they give the asserted formal exponential.

Finally apply the two averaging operations of
Theorem~\ref{thm:twisted-matsuki} on the enhanced flags.
On either side the bounded finite systems in question are generated
by orbit extensions of rank one. For the real side this follows
from \eqref{eq:real-coeff}, since the image of the frame lattice
has finite index in the residual lattice. Each such generator is
the pullback with frame twist of an object on $X$. Indeed the
orbit action of the frame torus is translation on its quotient,
and pullback of a character under this action is the exterior
product with the character $t$ on the frame. The multiplicative
identification is the one normalized at the identity. It extends
over extension by zero. On these objects the unit and counit of
averaging are the pullbacks of the twisted maps on $X$, by base
change along the frame bundle. They are isomorphisms by
Theorem~\ref{thm:twisted-matsuki}. This proves the equivalence on
the bounded finite systems by triangles and on the full categories
by compact generation. Left averaging commutes with convolution
by an $H$-equivariant kernel. Indeed forgetting the group commutes
with the flag diagram, and integration over the averaging variable
and over the middle enhanced flag commutes by base change and
composition of direct images with compact supports. The orientation
line for left averaging is pulled back from the averaging variable.
These identifications apply to a chain of any length.
\end{proof}

\subsection{The coefficient action in the de Rham comparison}

Let $S=S_d$ be the completed local ring of $\mathfrak t_H^*$ at $d$, with
maximal ideal $\mi_d$. Let $C=S^{W_J}$, with $W_J$ acting on displacements from $d$,
and let $\mathfrak a$ be the maximal ideal of $C$. Use \eqref{eq:HC-log} to
identify $S$ with $\widehat R_t$. The two systems of interest are
$A_n=S/\mi_d^n$ and $S_k=S\otimes_C(C/\mathfrak a^k)$.
For an $S$-linear category $\mathcal F$ and an $S$-algebra $A$, let
$\Mod_{A/S}(\mathcal F)$ mean modules in $\mathcal F$ for the algebra
$A$ in $\Mod(S)$. Thus the free object on $F$ is $A\dten_S F$. An action
of $A$ on cohomology alone would not specify these objects or their maps.
For instance, for $S=\C[[x]]$ and $k=S/(x)$ the resolution by multiplication
by $x$ gives $\Ext^1_S(k,k)=k$, whereas $\Ext^1_k(k,k)=0$.

\begin{lemma}\label{lem:HC-coefficients}
The comparison $\Phi_d$ of Lemma~\ref{lem:HC-torus} is $S$-linear for the
given Euler and frame actions. For $A=A_n$ or $A=S_k$ it induces equivalences
\[
       \Mod_{A/S}(\mathcal E_d)
                  \ \simeq\ \Mod_{A/S}(\mathcal C_t)
\]
commuting with restriction and derived extension of coefficients and with
integral changes of $d$. For equivariant kernels one has the same comparison
at either mark, at both marks, and for the common scalar action on the
diagonal unit.
\end{lemma}

\begin{proof}
We construct the linear structure before taking modules for a quotient.
In a frame chart $V$ the coefficient algebra of invariant operators is the
polynomial algebra $P$ in the commuting $E_i$, acting centrally in
$\mathscr D_V\otimes P$. The change to its completion on supported objects
is the flat completion calculation of Lemma~\ref{lem:singular-algebra}.
On the sheaf side, pull back along the universal covering of the frame torus.
A sheaf locally constant along the frame is pulled back from $V$ on this
cover. Descent gives a sheaf on $V$ with an action of the deck lattice,
hence with its specified $R$-action. This description works with $V$ as
parameter, as in Lemma~\ref{lem:parameter-constant} below.

In logarithmic frame coordinates $u_i$ the relative de Rham differential
is given by the commuting operators $\partial_{u_i}+E_i$. Multiplication by
\[
              \exp\Big(-\sum_i d_i u_i\Big)
              \exp\Big(-\sum_i (E_i-d_i)u_i\Big)
\]
identifies the ordinary relative de Rham complex with this one. This is a
map of complexes with coefficients. In particular it acts on every term of
a resolution and commutes with every matrix of $S$-linear maps. One may use
representatives with termwise locally nilpotent displacement operators here.
Indeed, on an affine chart take an injective resolution in the derived sense
over $\mathscr D(V)\otimes P$ and take torsion for $\mi_d\cap P$ term by term.
Restriction of the resolution to $P$ is homotopically injective, since
extension from $P$ is exact. The result computes derived sections with support,
which recover the original complex by the finite localization calculation
in Lemma~\ref{lem:HC-torus}. Thus the second exponential is finite on each
section locally. Equivalently one can first perform the calculation on the
subcomplexes annihilated by $\mi_d^n$ and take their union.

Taking horizontal sections in the frame directions now leaves the de Rham
complex in the base variables, with its coefficient action. The usual
contraction on a box in logarithmic coordinates integrates only in those
coordinates. It is linear over functions on the base and hence acts on
the complex with coefficients pulled back from the base.
The inverse deck generator acts by $\exp(2\pi i E_i)$ on this complex.
Consequently for a bounded finite free complex $P_0$ over $S$ the natural
comparison
\[
       P_0\dten_S\Phi_d(F)\ \longrightarrow\ \Phi_d(P_0\dten_S F)
\]
is the identity on the coefficient factors in these coordinates. This
description uses the maps and differentials of $P_0$, and respects tensor
products of such complexes.

If two sections of the frame bundle differ by right translation by $a$,
parallel transport between them in a logarithm $\ell$ of $a$ is
$\exp(-\langle E,\ell\rangle)$. Changing $\ell$ by $2\pi i\lambda$ multiplies
this map by the action of the corresponding positive deck loop on both
sides. Concatenation of the lifted paths adds their logarithms. These are
precisely the transition maps and the identifications on multiple intersections
for the sheaf with deck action. They commute with the displayed tensor
comparison. The calculation includes the base differential since differentiating
the transport contributes $-\langle E,d\ell\rangle$, the change in the horizontal
lift in the two sections. It applies to the pullback frame bundles at each
level of the action nerve. The functor being compared here is the de Rham
functor on the total space with its actual coefficients. The logarithmic
formula checks the linear structure of that functor. It does not supply
a global trivialization of the frame bundle or its derived direct image.
The comparison descends with its tensor constraints. Replacing $E$ by $E+\nu$ for an integral character multiplies
the transport by $a^{-\nu}$. This is the transition of the local basis of
$\mathscr L_\nu$ normalized to equal $1$ on its chosen frame, since functions
in that line transform by $a^\nu$. The additional factor has trivial deck action.

These computations give linearity on the bounded generators used in
Lemma~\ref{lem:HC-torus}. The averaging functor from real to complex
equivariance has the same linearity. Restriction commutes with the deck
action and the compactly supported integration in left averaging takes
place in the group variable. Tensoring with a finite free complex commutes
with this integration and its orientation shift. The inverse equivalence
therefore inherits the linear structure. Extension by colimits first in
$F$ and then in $P_0$ gives the tensor constraints for all objects and all
$S$-complexes, since perfect complexes generate $\Mod(S)$. This argument
only uses Theorem~\ref{thm:rh} on the regular holonomic generators and their
finite constructions.

For two flags apply the calculation to the two frame variables on the
diagonal $H$-action nerve, without Matsuki averaging. There are finitely
many relative positions. The subgroup fixing both frames is an intersection
of conjugates of $N_H$, hence unipotent.
Thus the same orbit argument as in Lemma~\ref{lem:HC-torus} gives the
comparison on the categories generated by these orbit systems. Reversing
the second frame for a right input reverses its deck action. We obtain
linearity over the completed ring of the pair of marks, written
$S_{\rm out}\widehat\otimes_\C S_{\rm in}$ after identifying the translated
coordinates. It is the completion of the polynomial ring in both sets of
operators on the simultaneous support. In particular one may use either
factor separately, or the algebra of the diagonal given by multiplication
of the two factors. On the identity kernel the relative frame has regular
monodromy and both actions are the action of this one ring. Its reductions
are reductions of that common action.

Finally the action of $A$ is described by the operations on
$A^{\otimes_S^{\mathbf L}j}\dten_S F$ for all $j$ and their compatibilities.
The tensor constraints just proved carry this whole diagram to the one for
$\Phi_d(F)$. The inverse comparison does the same, giving the asserted
equivalence on modules. Denote it by $\Phi_{d,A}$. Restriction along a
quotient map $A\to A'$ simply restricts these operations. Taking left
adjoints to restriction gives the square
\[
\begin{CD}
 \Mod_{A/S}(\mathcal E_d) @>{\Phi_{d,A}}>> \Mod_{A/S}(\mathcal C_t)\\
 @V{A'\dten_A -}VV @VV{A'\dten_A -}V\\
 \Mod_{A'/S}(\mathcal E_d) @>{\Phi_{d,A'}}>> \Mod_{A'/S}(\mathcal C_t).
\end{CD}
\]
Indeed, in the free bar resolution of $A'\dten_A F$ the comparison
identifies every term and every face by the tensor constraints above.
For a further quotient $A'\to A''$, the two comparisons therefore agree
under the associativity map for $A''\dten_{A'}(A'\dten_A F)$.
The same square over the two-mark ring applies to kernels. At a single
endpoint use the extension by $A$ at that endpoint alone. On the unit
first identify the actions by multiplication and extend the resulting
single action. These give the reduction functors used in
Lemmas~\ref{lem:HC-kernel-transport} and~\ref{lem:HC-tilting}.
\end{proof}

\subsection{The localization kernel at a singular character}

We will calculate the kernel of a comonad on the two full flag categories.
The intermediate Cartan coordinate in the square of this kernel must be
retained, even at a singular character.

\begin{theorem}\label{thm:extended-localization}
For a complex connected reductive group, the adjunction of
localization $\mathscr D\dten_U-$ and derived global sections on
$\mathscr D$-modules is linear for the de Rham group action and
the Harish-Chandra center. Localization is also a right adjoint of
global sections. One has
\[
 \RR\Gamma(X,\mathscr D)=U\otimes_{Z(U)}\OO(\mathfrak t_H^*).
\]
The convolution kernel of localization after global sections is
the universal Weyl sheaf. In left output and right input operator
notation it is the exterior product of the two copies of
$\mathscr D$ balanced over $U$.
\end{theorem}
\begin{proof}
\cite[Propositions~3.5 and~3.7, Lemmas~3.6 and~3.11,
Theorems~3.12 and~3.17]{BN19}.
\end{proof}

Let $\Gamma_d$ mean derived global sections on $\mathcal E_d$,
forgetting the Euler mark, and let $L_d$ be localization from
$\mathcal M_{[\kappa]}$ followed by projection to the generalized
Euler mark $d$. Write $Q_d=L_d\Gamma_d$.

\begin{lemma}\label{lem:HC-comonadic}
There is a comparison equivalence
$\mathcal M_{[\kappa]}\simeq\operatorname{Comod}_{Q_d}(\mathcal E_d)$
with underlying functor $L_d$.
\end{lemma}
\begin{proof}
First work before imposing $K_\xi$-equivariance. The map from Euler
parameters to central characters is $E\mapsto[-E-\rho_H]$, as
checked on point distributions above. It is finite, and its
completion over $[\kappa]$ is the disjoint union of the completions
at $-w\kappa-\rho_H$, one for each distinct point. The completed
center is $S_d^{W_J}$. Indeed the finite group permutes the factors
transitively and the invariants are just the invariants on one
factor under its stabilizer. Thus on modules supported at the
central character, projection to $d$ is both left and right
adjoint to inclusion of that factor. The adjunctions of
Theorem~\ref{thm:extended-localization} restrict to the support
categories and then to this factor.
The same theorem and the projection formula give
\begin{equation}\label{eq:HC-faithful}
   \Gamma_d L_d M\simeq S_d\otimes_{S_d^{W_J}}M.
\end{equation}
Indeed before projection use a free resolution over $U$ and a
finite affine cover of $X$. The complex of global sections is
\[
  \bigl(U\otimes_{Z(U)}\OO(\mathfrak t_H^*)\bigr)\dten_U M
       \simeq \OO(\mathfrak t_H^*)\dten_{Z(U)} M .
\]
Here the Cartan polynomials are free over the shifted Weyl
invariants by the reflection theorem. On cohomology killed
locally by powers of the central ideal one may complete both
scalar rings, by the argument in Lemma~\ref{lem:singular-algebra}.
The projector then selects $S_d$, finite free over $S_d^{W_J}$.
The unit $M\to S_d\otimes_{S_d^{W_J}}M$ has the retraction
$a\otimes m\mapsto (|W_J|^{-1}\sum_{w\in W_J}w(a))m$.
Hence $L_d$ is conservative. It preserves limits
since it is a right adjoint. The comonadicity theorem applies.

For equivariance, apply the same argument with the additional
factor of differential modules on $K_\xi^j$ at level $j$ of the
action nerve. Tensoring the adjunctions with the identity preserves
their units and counits, and \eqref{eq:HC-faithful} still detects
vanishing. Linearity for the de Rham group action identifies the
comparison functors on all faces and degeneracies. Taking the limit
gives the assertion, since a coaction and all its identities in a
limit of these categories are the compatible coactions on its terms.
\end{proof}

The decomposition in \eqref{eq:HC-faithful} has a consequence for
idempotence. In split type $A_1$ at $\kappa=0$ take $S=\C[[x]]$. Then
$C=\C[[x^2]]$ and $S=C\oplus xC$ as a $C$-module. After forgetting the
extra Euler action we get
\[
     \Gamma_d L_d M\simeq M\oplus M,\qquad
     Q_d^2=L_d(\Gamma_d L_d)\Gamma_d\simeq Q_d\oplus Q_d.
\]
These are isomorphisms of underlying functors. For instance, for split
$\mathrm{SL}_2$ choose a Borel containing the complexified maximal compact
torus. The Verma module of highest weight $-\rho_H$ for this Borel has the
required central character and its integral weights give the compatible
algebraic torus action. Calling this module $M$, we find that the highest
weight multiplicities in $\Gamma_d Q_d L_d M$ and $\Gamma_d Q_d^2 L_d M$
are four and eight, respectively. Thus the descent of
Lemma~\ref{lem:HC-comonadic} genuinely uses a nonidempotent comonad.

Here is the related projection in the setting of \cite[Remark~4.3]{BCHN25}.
Let $\mathcal M=\mathcal M_{[\kappa]}$, $\mathcal M_S=\Mod_{S/C}(\mathcal M)$
and let $\Gamma'_d:\mathcal E_d\to\mathcal M_S$ retain the Euler action on
global sections. This is well defined because the central action is induced
by $C\to S$. Let $k=S/\mi_d=\C$, also the residue field of $C$.

\begin{proposition}\label{prop:HC-projector}
The functor $\Gamma'_d$ has an $S$-linear left adjoint $L'_d$ whose unit
$\id\to\Gamma'_d L'_d$ is invertible. The induced functor
\[
     \Gamma^0:\Mod_{k/S}(\mathcal E_d)\longrightarrow
                        \Mod_{k/C}(\mathcal M)
\]
has a fully faithful right adjoint $R^0$. In particular $R^0\Gamma^0$
is an idempotent monad on the category with prescribed Euler action,
and its module category is $\Mod_{k/C}(\mathcal M)$.
\end{proposition}

\begin{proof}
Let $F:\mathcal M\to\mathcal M_S$ be extension of scalars and $U_S$ its
forgetful right adjoint. We have $U_S\Gamma'_d=\Gamma_d$. On a free
object $F M$ the functor
$E\mapsto\RHom_{\mathcal M_S}(F M,\Gamma'_d E)$ is therefore represented
by $L_d M$. The representing maps for all morphisms between free objects
are determined by this adjunction. Resolve an arbitrary $N$ by the free
simplicial resolution with terms $(F U_S)^{j+1} N$. Applying the representing
objects and taking the geometric realization gives $L'_d N$, since mapping
out of this realization computes the limit of the same mapping complexes.

For $F M$ the unit is the $S$-linear map
\[
       S\otimes_C M\longrightarrow\Gamma'_d L_d M,\qquad
                         s\otimes m\longmapsto s\,\eta_M(m),
\]
where $\eta$ is the unit for $L_d\dashv\Gamma_d$. In the calculation of
\eqref{eq:HC-faithful}, $\eta$ is induced by the identity differential
operator and hence sends $m$ to $1\otimes m$. Thus the unit just displayed
is the inverse of the identification there with its Euler action retained.
The functor $\Gamma'_d$ preserves colimits. This follows from a finite affine
cover for sections at each term of the action nerve, since the descent
functors preserve colimits and $U_S$ creates them. The free resolution
therefore proves the assertion about the unit on all objects.

The action of $S$ on sections makes $\Gamma'_d$ linear, first for perfect
$S$-complexes by the finite cover and then for all complexes by colimits.
For a perfect complex $P_0$, moving its dual across the adjunction gives
$L'_d(P_0\dten_S N)\simeq P_0\dten_S L'_d N$. These maps are compatible
with products by the evaluation and coevaluation identities. Extension by
colimits gives linearity of the adjunction, including its unit and counit.
Consequently the adjunction passes to $k$-modules with the same invertible
unit. Here $\Mod_{k/S}(\mathcal M_S)=\Mod_{k/C}(\mathcal M)$ by restriction
along $C\to S\to k$ and associativity of extension of scalars.

Write $L^0$ for the resulting left adjoint. The functor $\Gamma^0$ preserves
colimits between presentable categories and has a right adjoint $R^0$.
For $N,N'$ in its target the adjunctions give
\[
 \RHom(N,\Gamma^0 R^0 N')\simeq\RHom(L^0 N,R^0 N')
   \simeq\RHom(\Gamma^0 L^0 N,N')\simeq\RHom(N,N').
\]
The composite is induced by the counit $\Gamma^0 R^0 N'\to N'$, which is
therefore invertible. This proves full faithfulness. The multiplication
of $R^0\Gamma^0$ is obtained by applying the two functors to this counit.
Hence the monad is idempotent and its modules are its fixed objects, the
essential image of $R^0$.
\end{proof}

By Lemmas~\ref{lem:HC-coefficients} and~\ref{lem:strict-betti}, the source
of $\Gamma^0$ is the sum of the twisted real flag categories. The target
is the strongly equivariant category for the ordinary central quotient, by
the freeness argument in Lemma~\ref{lem:prescribed-HC}. The projection uses
the prescribed scalar action at both steps. Without that prescription the
target of $\Gamma'_d$ still contains the extra $S$-action.

\subsection{The two Euler actions on the localization kernel}

We describe more precisely the passage of the kernel to the Betti
category. A formal kernel here is a compatible system of kernels
modulo powers of an endpoint ideal, with derived reduction as
transition. When using differential operators we keep the weak
Cartan parameters. When using sheaves we take reductions in the
category of modules for the corresponding quotient of the completed
coefficient ring. In particular, maps at a finite level are maps
\emph{over that quotient}. The two endpoint topologies on the
projected Weyl kernel agree. Indeed the central actions coincide
and the two maps from the completed center are finite local maps.
The same observation applies to the parabolic kernel on its
$t,t$ part, using $W_J$ and the formal exponential. Here $W_J$
fixes $t$, so the $t$ part on one end already forces the same
support on the other, by the standard filtration of
Lemma~\ref{lem:par-tilt}.

\begin{lemma}\label{lem:HC-Weyl}
Fix the input flag and its frame at the identity. The formal kernel
of $Q_d$, with the two generalized marks $d,d$, is the corresponding
part of the strongly $N_H$-equivariant module
\begin{equation}\label{eq:HC-Weyl}
  \mathscr W=\mathscr D/\mathscr D\mathfrak n,\qquad
  E_{\rm out}=E,\qquad E_{\rm in}=-T_{\rm r}-2\rho_H .
\end{equation}
Here $T_{\rm r}$ is right multiplication by the infinitesimal left
Cartan translations in $U$. The quotient is flat over the output
Euler algebra. Its reduction at $E_{\rm out}=d$ is computed by the
ordinary quotient of $\mathscr D_d$.
\end{lemma}

\begin{proof}
Test the kernel on the point distribution at the base flag with
free input Euler parameter. Its global sections are
$U\otimes_{U(\mathfrak n)}\C$. In fact, in the opposite cell the
opposite derivatives act freely on the generator. The remaining
polynomial generators are right multiplication by the Cartan on
the induced module, which act on the generating distribution by
$-E_{\rm in}-2\rho_H$. The calculation preceding
\eqref{eq:HC-log} therefore identifies both bases and both Cartan
actions. Applying $\mathscr D\dten_U-$ gives
$\mathscr D\dten_{U(\mathfrak n)}\C$. This is the calculation
of the input restriction of the exterior kernel in
Theorem~\ref{thm:extended-localization}. Translating the framed
input by $H$ recovers the kernel by descent, with residual group
$N_H$. For $x\in\mathfrak n$ the infinitesimal action on a
representative $P$ is $xP-Px$. The second term belongs to
$\mathscr D\mathfrak n$, so this is the operator action on the
quotient. This proves strong equivariance.

To compute the derived tensor, filter the Chevalley--Eilenberg
resolution by operator order with the exterior degree added.
At fixed Euler parameter the symbols are the components of
$T^*X\to\mathfrak n^*$. Their common zero set is the union
of the conormals to the finitely many Bruhat cells. It has
dimension $\dim X$, hence codimension $\dim\mathfrak n$ in
$T^*X$. These symbols form a regular sequence. With the Euler
polynomials in filtration degree zero the same symbols are
pulled back to $T^*X\times\mathfrak t_H^*$. The associated
graded Koszul resolution is exact in negative degrees and its
quotient is flat over the polynomial algebra. Induction on the
filtration, followed by the filtered union, proves the claims
before completion. Completion at the output and projection to
the input factor preserve the calculation. For the last assertion
one can reduce first modulo each output power. The center relation
makes the input algebra finite over this Artin base, so projection
is an idempotent splitting compatible with reduction.
\end{proof}

\begin{lemma}\label{lem:HC-both-marks}
The universal Weyl kernel is flat over either Euler algebra separately.
After projection to $d,d$, let $S=S_d$, $C=S^{W_J}$ and let
$\mathfrak a$ be the maximal ideal of $C$. The reductions $N_k$ of the kernel $N$ using
$S_k=S/\mathfrak a^k S$ at one endpoint agree with those using $S_k$
at the other. They are flat over $S_k$ on either side. Reduction of a
chain of kernels at its outside endpoint uses the relative tensor
over $S_k$ at each middle mark. For fixed $k$ the natural map
$\{S_k\dten_S N_j\}_{j\ge k}\to N_k$ is an isomorphism of pro-objects
with the specified $S_k$-action.
\end{lemma}
\begin{proof}
Before completion the kernel in left and right operator notation is
$\mathscr D\boxtimes_U^{\LL}\mathscr D$. Its two actions of $Z(U)$
agree. This is an identification of module structures. For example
one may form the relative tensor over $U$ in complexes over $Z(U)$,
using the derived bar resolution over that center. The tensor is
the original balanced tensor by associativity of derived scalar
extension. For output flatness apply Lemma~\ref{lem:HC-Weyl}.
Locally over the input flag a choice of a translating group element
identifies the kernel with the family of translates of the slice.
Translation commutes with the right Cartan action.

For the input use the left $H$-invariant volume form on $Y=H/N_H$.
It exists since $N_H$ acts with determinant one on $\mathfrak h/\mathfrak n$.
Right translation by $t_1\in T_H$ multiplies this form by
$t_1^{2\rho_H}$, the determinant of $\Ad(t_1^{-1})$ on that quotient.
Consequently transposition of differential operators preserves the
invariant algebra $\mathscr D$ and has the formulas
\[
       \xi\longmapsto-\xi\ \ (\xi\in\mathfrak h),\qquad
       E\longmapsto -E-2\rho_H .
\]
Indeed the transpose of a vector field is its negative minus its
divergence. Transposing on both factors and exchanging them preserves
the balanced tensor because the two transposes induce the same
antipode of $U$ on the middle algebra. Thus input flatness follows from output
flatness by the indicated affine change of Euler parameter.

Reduce now over the center and project to the two idempotents for $d$.
The equality of the central actions identifies both reductions, and
the projection is a summand for both endpoint actions. Flatness over
$S_k$ follows by scalar extension of the corresponding flat module.
These quotients are cofinal with the powers of the maximal ideal of
$S$ by finiteness of $S/C$. In local charts the scalar calculation
for consecutive kernels $M,N$, ordered from output to input, is
\[
 (C/\mathfrak a^k)\dten_C(M\dten_S N)
    \simeq (M\dten_S S_k)\dten_{S_k}(S_k\dten_S N).
\]
Here $S$ is free over $C$ by the reflection theorem, and we
have used equality of the two
central actions to take the reduction at the common mark. The
formula follows by canceling the middle copy of $S_k$ and writing
$S_k=S\dten_C(C/\mathfrak a^k)$. The same computation works with
the differential operators in the flag variables retained, by
extension of scalars in the balanced tensor. Finite affine covers
compute the proper middle direct images and commute with this
reduction. Iteration proves the assertion for chains. In particular
reducing both factors requires changing the middle ring as well.

It remains to justify using this formula in inverse systems. Work in
$S_k$-modules on an operator chart with the remaining actions retained.
Since $N_j$ is flat for the matching $S_j$-action, the augmentation
$S_k\dten_S N_j\to N_k$ induces an isomorphism in degree zero for $j\ge k$.
In degree $-i<0$ the cohomology is
$\Tor_i^S(S_k,S_j)\otimes_{S_j}N_j$. These groups eventually map to zero
at any fixed level. Indeed take a finite free resolution $P_\bullet$ of
$S_k$ over the regular ring $S$. A cycle modulo $\mathfrak a^j$ lifts
to $z\in P_i$ with
\[
       \partial z\in \im\partial\cap\mathfrak a^j P_{i-1}
                     \subset\mathfrak a^{j-c}\im\partial
\]
for a fixed $c$ and $j\ge c$ by Artin--Rees. Subtract an element of
$\mathfrak a^{j-c}P_i$ with the same differential. The result is a boundary
over $S$ since $i>0$. Thus the original cycle maps to a boundary at level
$j-c$. Flatness gives the same assertion with the compatible $N_j$.

The fibers of the augmentations have a common finite cohomological range
by the length of $P_\bullet$. If the range is $[a,b']$, a composite of $b'-a+1$ maps between such
fibers, each zero on cohomology, is zero in the derived category.
Indeed a map zero on cohomology carries each truncation in degrees at most
$r$ through the target truncation in degrees at most $r-1$, by the
truncation triangle. Applying this observation successively shows that
the fibers form the zero pro-object. This proves the last assertion.
The same argument applies to the diagonal unit, which is free in the
matching coordinate.
\end{proof}

\subsection{Matching the intermediate frame}

A middle flag in a convolution comes with its entire frame bundle. In a product
chart the frame calculation uses one Koszul complex for each circle. Its
differential at equal characters is zero, but the local splittings need not
agree on the base. We compare the two operations on the total space first.

Let $p:P\to V$ be a principal algebraic torus bundle over a smooth complex
variety, with torus $T_H$. Write $\mathscr A=(p_*\mathscr D_P)^{T_H}$ and
let $q:P^c=P^{\rm an}/T_H^{>0}\to V^{\rm an}$ be the compact frame bundle.
Let $N$ be a right and $M$ a left $\mathscr A$-module. Their extensions to
$P$ are
\[
 \widetilde N=p^{-1}N\dten_{p^{-1}\mathscr A}\mathscr D_P,\qquad
 \widetilde M=\mathscr D_P\dten_{p^{-1}\mathscr A}p^{-1}M.
\]
The Euler action on $N$ is the right action, before conversion to a left
module. The flag application has $P=Y$ and $V=X$.

\begin{lemma}\label{lem:HC-diagonal}
Suppose $N$ and $M$ are bounded coherent complexes with the same generalized
Euler parameter $d$. Extension of operators induces a natural isomorphism
of complexes of sheaves on the algebraic base
\begin{equation}\label{eq:HC-frame-match}
 N\dten_{\mathscr A}M\ \xrightarrow{\ \sim\ }\
      \RR p_*\big(\widetilde N\dten_{\mathscr D_P}\widetilde M\big).
\end{equation}
The assertion also holds for kernels on products with outer flag
variables, coherent over the corresponding product operator algebras.
It respects the commuting outer actions and composition in independent
middle variables. For regular holonomic extensions
whose exterior product is noncharacteristic for the diagonal, the right
side is calculated after de Rham realization by ordinary integration over
the actual compact frame bundle, with the shifts specified below.
\end{lemma}

\begin{proof}
By extension of scalars the target is computed by
\[
          N\dten_{\mathscr A}p_*\mathscr D_P\dten_{\mathscr A}M.
\]
Here the two outer tensor products use the two commuting actions by invariant
operators. To check the formula, take free resolutions locally and first use
the assertion for two copies of $\mathscr A$. The map $p$ is affine, so
$\mathscr D_P$, quasi-coherent as a left or right $\OO_P$-module, has no higher
direct images. Finite projective resolutions suffice locally. Indeed in a
smooth affine frame chart the order filtration of the invariant operator ring
has associated graded the coordinate ring of the cotangent bundle with extra
polynomial Euler variables. A good filtration and a resolution by filtered
free modules reduce finite projective dimension to regularity of this graded
ring, as for the differential operators following Theorem~\ref{thm:rh}.
Equivalently one can use flat resolutions and the finite cohomological
dimension of the Zariski charts. The comparison is induced by the global map
$\mathscr A\to p_*\mathscr D_P$, so the local calculations check a single map.

The algebraic torus action gives the direct sum of bimodules
\[
       p_*\mathscr D_P=\bigoplus_{\mu\in X^*(T_H)}\mathscr D^{(\mu)},
       \qquad \mathscr D^{(0)}=\mathscr A .
\]
For a cocharacter $\lambda$ let $E_\lambda$ be its Euler field and
$d_\lambda=\langle d,\lambda\rangle$. On
$\mathscr D^{(\mu)}$ the commutator with $E_\lambda$ is multiplication by
$\langle\mu,\lambda\rangle$. In the balanced tensor for this summand it
follows that
\[
          (E_\lambda|_N-d_\lambda)-(E_\lambda|_M-d_\lambda)
                    =\langle\mu,\lambda\rangle\,\id .
\]
Each displacement acts nilpotently locally on the bounded coherent factors.
Indeed it is central and nilpotent on each of finitely many cohomology
modules on an affine chart. Taking a larger power kills the complex by its
truncation triangles. The two induced actions commute. For $\mu\ne0$ choose
$\lambda$ with nonzero pairing. The displayed identity makes an invertible
scalar nilpotent, so that summand vanishes. The zero summand gives exactly
\eqref{eq:HC-frame-match}. Both the inclusion and projection of this summand
are maps of bimodules. For a product of torus bundles one projects to weight
zero for each torus. The projections commute and their product is the single
projection for the product torus.

For kernels, replace $p$ by $\id\times p\times\id$ on the product with
the two outer variables. On product charts take resolutions over the
respective product operator rings. A free term in such a resolution
restricts to a flat module for the middle operators. The same affine
calculation applies with the two extra factors, and the middle Euler
operators are still central in the corresponding product rings. Thus
coherence is needed only over the full product rings. The comparison
retains both outer actions and any specified quotient actions since
the invariant inclusion is independent of those variables.

Here is the comparison with sheaves. Write $m=\dim_\C P$ and use the
perversely normalized de Rham functor $\mathrm{DR}^p_P$ on left modules.
Let $\widetilde N^\ell=\omega_P^{-1}\otimes_{\OO_P}\widetilde N$. The
Spencer resolution identifies the balanced operator tensor on $P$ with
the de Rham complex of
$\widetilde N^\ell\dten_{\OO_P}\widetilde M$ shifted by $[m]$. In degree
$-r$ the identification is contraction
$\omega_P\otimes_{\OO_P}\bigwedge^r T_P\simeq\Omega_P^{m-r}$, with the
differential of the shifted complex. For the flag kernels the diagonal
is noncharacteristic as verified in Lemma~\ref{lem:HC-kernel-transport}.
The tensor comparison of Theorem~\ref{thm:rh} therefore gives
\[
 \RR q_*\Big(
      \mathrm{DR}^p_P(\widetilde N^\ell)
       \otimes_\C\mathrm{DR}^p_P(\widetilde M)\Big)[-m]
\]
on the analytic base. Here the two sheaves inside $q_*$ are descended
along the contractible radial directions. To justify the direct image,
apply the direct image comparison to the de Rham complex on $P$, or,
equivalently, factor the map to a point through $V$ and use the relative
Spencer complex for $p$. More explicitly, let
$D=\widetilde N^\ell\dten_{\OO_P}\widetilde M$ and let $p_+$ denote
ordinary direct image for left differential modules. The relative Spencer
resolution identifies $\RR p_*\mathrm{DR}^{p,\rm alg}_P(D)$ with
$\mathrm{DR}^{p,\rm alg}_V(p_+D)$. It is the analytic de Rham realization
of $p_+D$ to which we apply the direct image comparison.
On every product chart the two factors are locally constant along the
frame, so the radial projection has no effect on their ordinary derived
direct image. The remaining map $q$ is proper. In particular the resulting
operation is compactly supported integration over the compact torus.
For the product version use the Spencer complex only in the middle
directions. The two outer de Rham complexes are unchanged. The construction
uses the actual map $p$ and its action on differential operators, so it
applies on all intersections of charts and all terms of the action nerve.
\end{proof}

We give the local formula for \eqref{eq:HC-frame-match} and compute the
class that relates the charts. In a single coordinate $z$, let $E_1$ act
on $M$, let $E_2$ act on the right on $N$ and let $x=E_1-E_2$. The
vertical connection on the product is $d+x\,d\log z$. Orient the circle
by the inverse loop as in Section~\ref{sec:frames} and write
$\vartheta=-d\log z/(2\pi i)$, so $\int\vartheta=1$. In degrees $-1,0$ the
weight zero vertical de Rham complex shifted by $[1]$ has differential
$x$ in the bases $1/(2\pi i),\vartheta$. Indeed the shift negates the
differential. In the completed ring $P_2$ of the two independent marks
the corresponding differential for cellular cochains is
\[
       \exp(2\pi i x)-1=x h(x),\qquad
                 h(x)=\sum_{j\ge0}\frac{(2\pi i)^{j+1}x^j}{(j+1)!}.
\]
We choose the sign of the degree $-1$ cellular basis so that this is the
differential and evaluate the degree zero class on the oriented circle.
Multiplication by $h(x)$ in degree $-1$ and the identity in degree zero
compare the cellular resolution with $[P_2\xrightarrow{x}P_2]$ over the
identity of $P_2/(x)$. In fact $h(0)=2\pi i$ and $x$ is a nonzero divisor.
These are local resolutions. The two systems to which we apply them come
from the actual modules $\widetilde M,\widetilde N$. There is no assumption
of a local system on $P$ with arbitrary universal fiber character.

Suppose $s_j=s_i a_{ij}$ for local sections, and write
$y=s_i z_i=s_j z_j$. On an analytic good cover choose logarithms
$\ell_{ij}=\log a_{ij}$. The transports of the two systems in the
chosen lift are $\exp(-E_1\ell_{ij})$ and $\exp(E_2\ell_{ij})$.
Their product is $F_{\ell_{ij}}=\exp(-x\ell_{ij})$. In the vertical
Koszul complex the homotopy between $F_\ell$ and the identity is
$H_\ell=(F_\ell-1)/x$ from degree zero to degree $-1$. It satisfies
$d_K H_\ell+H_\ell d_K=F_\ell-1$ and
$H_{\ell+u}=H_\ell+F_\ell H_u$. For
$n_{ijk}=(\ell_{ij}+\ell_{jk}-\ell_{ik})/(2\pi i)$ this gives
\[
       H_{\ell_{ij}}+F_{\ell_{ij}}H_{\ell_{jk}}-H_{\ell_{ik}}
                    =F_{\ell_{ik}}H_{2\pi i n_{ijk}} .
\]
The right side is the homotopy for the intervening deck translation.
The horizontal maps also change. For a local section $v$ one has
$(d_{\rm base}+x\,d\ell)(F_\ell v)=F_\ell\,d_{\rm base}v$. Accordingly
the same change of lift in the Spencer complex acts on vertical one-forms
by the change of coordinates $z_i=a_{ij}z_j$. Both the deck homotopy
and this change of one-forms enter the total complex.

One can see the resulting extension class already with trivial coefficients.
Take $b=1$, $M=\OO_V$ with zero Euler action and $N=\omega_V$ with the
corresponding right action. The invariant vector fields
$\mathfrak A=(p_*T_P)^{T_H}$ fit into the exact sequence
\[
     0\longrightarrow\OO_V E\longrightarrow\mathfrak A
                \longrightarrow T_V\longrightarrow0 .
\]
Their enveloping algebra is $\mathscr A$, as is seen in a product chart.
In the Spencer complex of this algebra the differential uses the brackets
of the invariant fields. Contraction as in the proof identifies the complex,
after removing the common base shift $[\dim V]$, with
$(p_*\Omega_P^\bullet)^{T_H}[1]$. This can also be checked by filtering the
Spencer resolution by order plus exterior degree. Its symbols are the Koszul
resolution of the zero section of $\mathfrak A^*$, and contraction sends
the action and bracket terms to the exterior derivative. Thus the inclusion
in \eqref{eq:HC-frame-match} uses the actual differential of invariant forms.

Let $L_{ij}=\ell_{ij}/(2\pi i)$. The local lifts
$\vartheta_i=-d\log z_i/(2\pi i)$ of the generator of fiber cohomology satisfy
$\vartheta_j-\vartheta_i=d L_{ij}$. In the \v Cech complex of the shifted
forms the overlap homotopy is $-L_{ij}$, since its shifted differential
is $dL_{ij}$. This is exactly $H_{\ell_{ij}}|_{x=0}$ in the basis
$1/(2\pi i)$, and its \v Cech coboundary is $-n_{ijk}$. Equivalently,
before shifting, with differential $\delta+(-1)^r d$ in \v Cech degree
$r$, the sum of the cochains $\vartheta_i$ and $L_{ij}$ has differential
$n_{ijk}$. With the shifted differential and these lifts the connecting
map in
\[
       \C_V[1]\longrightarrow\RR q_*\C_{P^c}[1]\longrightarrow
       \C_V\xrightarrow{\ -[n_{ijk}]\ }\C_V[2]
\]
is the negative of the first Chern class in the convention
$c_1=[\delta\log(a)/(2\pi i)]$. The Betti calculation is the same by
integration of forms on the oriented fibers in \eqref{eq:HC-frame-match}.
For $P=\OO_{\bP^1}(-1)^\times$ the map is nonzero. It identifies
$H^0(\bP^1,\C)$ with $H^2(\bP^1,\C)$, leaving just degrees zero and
three in the ordinary cohomology of the total space $S^3$ of the compact
frame bundle.

In higher rank take exterior products in the chosen order of the frame
coordinates. The changes $\vartheta_{j,r}-\vartheta_{i,r}=dL_{ij,r}$ determine
the change on every exterior product, with the usual exterior signs.
They are the pullbacks of forms under the transition maps of $P$ and
therefore satisfy descent in all degrees. For general coefficients the
extension of operators and projection onto weight zero in
\eqref{eq:HC-frame-match} take place with those coefficients already
present. Thus no choice of a splitting of the local diagonal survives
as an extra assumption in the global argument.

\subsection{Mappings at finite levels and the formal action}

A comparison on objects killed by one fixed power of the maximal ideal
does not yet give naturality for maps in the supported category. We record
how those maps are obtained. The transition between two finite categories
in the next lemma is restriction of scalars, in the direction of increasing
index.

\begin{lemma}\label{lem:HC-finite-maps}
Let $S$ be a complete regular local $\C$-algebra as above, let $I$ be
an ideal primary to its maximal ideal, and let $A_j=S/I^j$. For a
presentable stable $S$-linear category $\mathcal F$ let
$\mathcal F_j=\Mod_{A_j/S}(\mathcal F)$. If $X,Y\in\mathcal F_k$, then
forgetting the specified quotient action gives a natural equivalence
\[
       \colim_{j\geq k}\RHom_{\mathcal F_j}(X,Y)
                       \ \simeq\ \RHom_{\mathcal F}(X,Y).
\]
These comparisons preserve composition. In addition, if $X_j\in\mathcal F_j$
satisfy $A_i\dten_{A_j}X_j\simeq X_i$ compatibly for $i\le j$, the
augmentations $\{A_k\dten_S X_j\}_{j\ge k}\to X_k$ give an isomorphism
of pro-objects in $\mathcal F_k$.
\end{lemma}

\begin{proof}
\emph{The relative bimodules.}
Fix $k$. For $j\ge k$ let $D_j$ be the fiber of multiplication
\[
 D_j\longrightarrow A_k\dten_S A_j
        \xrightarrow{\ \mu_j\ } A_k,\qquad
 \mu_j(u\otimes v)=u\bar v ,
\]
where the right $A_j$-action on $A_k$ uses the quotient $A_j\to A_k$.
For $i\ge j$ the quotient $A_i\to A_j$ on the second factor and the
identity of $A_k$ give the transition $D_i\to D_j$. Since $H^0(\mu_j)$ is
an isomorphism, the only possible cohomology of $D_j$ is
$H^{-r}(D_j)=\Tor_r^S(A_k,A_j)$ for $r>0$. A finite free resolution of
$A_k$ over the regular local ring $S$ bounds these groups in a common range
$[a,b']$. The Artin--Rees argument in Lemma~\ref{lem:HC-both-marks}, with
$I$ in place of $\mathfrak a S$, shows that $\{H^{-r}(D_j)\}_{j\ge k}$
is zero as a pro-object for each $r>0$. There are only finitely many degrees, so for each $j$
one can choose a single $i\ge j$ for which all the maps on cohomology vanish.

For a fixed $j$, choose a chain of $b'-a+1$ such transitions ending at
$j$, with initial index $m$. Restrict every right action in this chain
along the maps from $A_m$. All the restrictions are taken in the relative
derived bimodule category
\[
   \Mod(A_k\dten_S A_m^{\op}).
\]
Its algebra is connective, and the forgetful functor detects the
standard cohomological bounds. In fact one can use a nonpositive dg
algebra model, in which the good truncation from above is a submodule.
The heart consists of modules over $H^0(A_k\dten_S A_m^{\op})=A_k$,
so vanishing on cohomology is detected on underlying modules as well.
For a map $U\to V$ inducing zero on cohomology, its restriction to
$\tau_{\le q}U$ factors through $\tau_{\le q-1}V$. Indeed the induced
map to $\tau_{\ge q}V$ is determined by the map on $H^q$ by the
truncation adjunctions. Explicitly, in the homotopy category the two
adjunctions give
\[
 \Hom(\tau_{\le q}U,\tau_{\ge q}V)
 \simeq \Hom(H^q(U)[-q],\tau_{\ge q}V)
 \simeq \Hom_{A_k}(H^q(U),H^q(V)).
\]
The truncation triangle of $V$ now gives the factorization. Iteration
for $b'-a+1$ arrows with common bounds $[a,b']$ gives a null map in
this relative category. The composite starts on $\tau_{\le b'}D_m=D_m$
and factors through $\tau_{\le a-1}D_j=0$. Relative tensoring into a
presentable $S$-linear category preserves this null map. No $t$-structure
on the latter category is required.

\emph{Tensoring with the input.}
For $M_m\in\mathcal F_m$ the exact functor
$D\mapsto D\dten_{A_m}M_m$ from the relative bimodule category to
$\mathcal F_k$ is given by the two-sided bar construction over $S$.
Its term of degree $n$ is
$D\dten_S A_m^{\otimes_S^{\mathbf L} n}\dten_S M_m$,
with the left $A_k$-action on $D$. The homotopy in the relative category
is compatible with the right action on $D$, hence with the first bar face
as well as all other faces and degeneracies. Realization therefore gives
a null-homotopy in $\mathcal F_k$ even for an unbounded input. Consider a system $M_j$
with compatible maps $A_j\dten_{A_m}M_m\to M_j$ for $m\ge j$. Tensoring
the defining fiber sequences over $A_j$ gives a system of triangles
\[
 D_j\dten_{A_j}M_j\longrightarrow A_k\dten_S M_j
                \longrightarrow A_k\dten_{A_j}M_j\longrightarrow .
\]
For the indices $m,j$ chosen above, the transition on the fibers is
\[
 D_m\dten_{A_m}M_m \longrightarrow D_j\dten_{A_m}M_m
 \simeq D_j\dten_{A_j}(A_j\dten_{A_m}M_m)
                     \longrightarrow D_j\dten_{A_j}M_j .
\]
The first arrow is null, so the fibers form the zero pro-object. Indeed,
on mapping the fibers into any constant target, each transition so chosen
is zero in every degree and the filtered colimit of the mapping complexes
vanishes. Maps into constant targets detect pro-isomorphisms by the
definition of morphisms of pro-objects.

For $M_j=X_j$ the structure maps are equivalences and the third terms
identify compatibly with $X_k$. This proves the assertion for the system
$X_j$. For $M_j=X$ with action restricted along $A_j\to A_k$, the map
$A_j\dten_{A_m}X\to X$ is the counit of extension and restriction of
scalars. In this case the middle terms are constant and we obtain a
pro-isomorphism $A_k\dten_S X\to\{A_k\dten_{A_j}X\}_{j\ge k}$.

Mapping this last pro-isomorphism into the constant object $Y$ and using
extension and restriction of scalars twice gives
\[
 \begin{aligned}
 \colim_{j\ge k}\RHom_{\mathcal F_j}(X,Y)
  &\simeq \colim_{j\ge k}
          \RHom_{\mathcal F_k}(A_k\dten_{A_j}X,Y)\\
  &\simeq \RHom_{\mathcal F_k}(A_k\dten_S X,Y)
   \simeq \RHom_{\mathcal F}(X,Y).
 \end{aligned}
\]
This is the map induced by the forgetful functors, so it respects
composition with all its compatibilities.
\end{proof}

We isolate the consequence for an operation with one matched mark.
Let $\mathcal K$ and $\mathcal F$ be presentable stable categories with
right and left $S$-actions at that mark. Write $\mathcal B$ for a balanced
pairing into a presentable stable category, continuous in each variable.
Use the quotient categories of Lemma~\ref{lem:HC-finite-maps} on both
sides. For $K\in\mathcal K_k$ and $X\in\mathcal F_k$ let
$\mathcal B_k(K,X)$ be the relative pairing over $A_k$. It is the
realization of the two-sided bar diagram with terms
$\mathcal B(K,A_k^{\otimes_S^{\mathbf L}n}\dten_S X)$.
The outer faces use the two specified actions. In particular, for
$L\in\mathcal K$ there is a natural equivalence
\begin{equation}\label{eq:HC-relative-pairing}
  \mathcal B_k(L\dten_S A_k,X)\simeq\mathcal B(L,X).
\end{equation}
Indeed, moving the free $A_k$ factor across the pairing gives the
augmented free resolution of $X$, split by inserting the unit.

\begin{corollary}\label{cor:HC-supported-action}
With $S,I,A_j$ as in Lemma~\ref{lem:HC-finite-maps}, suppose that
$\mathcal F$ is compactly generated by objects each admitting an
action of some $A_k$. Let $K_j\in\mathcal K_j$ have compatible
identifications $K_j\dten_{A_j}A_k\simeq K_k$ for $j\ge k$.
The system acts by a continuous functor on $\mathcal F$. On an input
$X$ with specified $A_k$-action its value is $\mathcal B_k(K_k,X)$,
and there is a natural isomorphism of pro-objects
\[
     \{\mathcal B(K_j,X)\}_{j\ge k}\simeq\mathcal B_k(K_k,X).
\]
The construction is natural for all derived maps between the inputs
in $\mathcal F$ and for compatible maps of kernel systems. For the
reductions of a single kernel it recovers the original pairing.
\end{corollary}

\begin{proof}
For $j\ge k$ regard $X$ as an $A_j$-module by restriction.
Associativity of relative tensor products gives
\[
 \mathcal B_j(K_j,X)
   \simeq\mathcal B_k(K_j\dten_{A_j}A_k,X)
   \simeq\mathcal B_k(K_k,X).
\]
The first map realizes the two bar directions in succession. Inserting
further intermediate quotients gives the same diagram with one direction
per quotient, so the comparisons respect composition. For the unreduced
pairings use \eqref{eq:HC-relative-pairing} with $L=K_j$.
Lemma~\ref{lem:HC-finite-maps} applied to the kernel system identifies
$\{K_j\dten_S A_k\}_{j\ge k}$ with $K_k$ in the pro-category of
$\mathcal K_k$. Applying $\mathcal B_k(-,X)$ levelwise proves the
displayed pro-isomorphism.

The compatible functors on the $\mathcal F_j$ give a functor on their
filtered colimit under restriction of scalars, taken before adjoining
arbitrary colimits. This colimit maps fully faithfully to $\mathcal F$.
Indeed, after moving the inputs to a common level $k$, its mapping
complex is
\[
 \colim_{j\ge k}\RHom_{\mathcal F_j}(X,Y)\simeq
                       \RHom_{\mathcal F}(X,Y)
\]
by Lemma~\ref{lem:HC-finite-maps}. The comparison preserves composition,
and each finite diagram with any prescribed finite coherences can be
represented at a sufficiently high level. In particular the construction
is independent of a chosen quotient presentation of an input.

The image is stable and contains the compact generators. Passing to
retracts on its compact part and extending by colimits gives the
continuous functor on $\mathcal F$. To check its value on all of
$\mathcal F_k$, let $G$ run through the compact generators. The free
objects $A_k\dten_S G$ generate $\mathcal F_k$ by the free--forgetful
adjunction and conservativity of forgetting. Their underlying objects
are compact in $\mathcal F$ since $A_k$ is perfect over $S$. Thus
the two continuous functors on $\mathcal F_k$ agree on a full set
of compact generators and hence agree everywhere. The same argument
extends the transformations and their composition laws. Finally apply
\eqref{eq:HC-relative-pairing} at each level for a single kernel.
\end{proof}

\emph{A check in one variable.}
In this calculation $k$ denotes the residue field. Let $S=k[[x]]$ and
$A_j=S/(x^j)$. For $j\ge2$ the free resolution $P_j$ of $k$ over $A_j$
has one generator in each nonnegative homological degree, with differential
$x$ in odd degrees and $x^{j-1}$ in positive even degrees. Indeed
$\operatorname{ann}_{A_j}(x)=(x^{j-1})$ and
$\operatorname{ann}_{A_j}(x^{j-1})=(x)$. The comparison
\[
 P_{j+1}\longrightarrow P_j,\qquad
             e_n\longmapsto x^{\lfloor n/2\rfloor}e_n
\]
is linear over $A_{j+1}$ via the quotient on the target and lifts the
identity of $k$. In degree $2r>0$ the two paths give the same power
$x^{j+r-1}$, and in degree $2r+1$ both give $x^{r+1}$.
After applying $\Hom(-,k)$ the restriction maps
$\Ext_{A_j}^n(k,k)\to\Ext_{A_{j+1}}^n(k,k)$ are the identity in
degrees zero and one and zero in all higher degrees. Thus, although
each of these Ext groups is one-dimensional in every nonnegative degree,
their filtered colimit recovers the exterior algebra $\Ext^*_S(k,k)$
on a degree-one generator.

In the categories of Lemma~\ref{lem:HC-torus}, the rank-one orbit
systems have a specified residue-field action by their frame characters,
and their extensions by zero retain it. They are compact generators,
as required by Corollary~\ref{cor:HC-supported-action}. Extending
the action from them by colimits does not take the inverse limit of
the reductions of an arbitrary input. For instance, if
$S=\C[[x]]$ and $F=S[1/x]/S$, the triangle $S\to S[1/x]\to F$ gives
$(S/(x^j))\dten_S F\simeq(S/(x^j))[1]$, whose inverse limit is $S[1]$.

We spell out how reduction of one mark works on the Betti side. For
systems $F,G$ on the middle bundle, with the incoming convention on
$F$ and the outgoing convention on $G$, write
$\mathcal B(F,G)=\RR q_*(F\otimes_\C G)$. The coefficient actions are
the positive loop on $F$ and the inverse loop on $G$. This pairing is
balanced over $R$ on the entire bundle. To see the balancing, let $L$ be
an $R$-module viewed as a local system on $T_H^c$ by positive monodromy.
If the sign of the action on $F'$ is $\epsilon=\pm1$, there is a natural
formula, with $y$ a variable in the bundle,
\[
 (L\dten_R F')(y)\simeq
   \RR\Gamma\big(T_H^c,\ L(h)\otimes_\C F'(y h^{-\epsilon})\big)[b].
\]
In fact pull back in $h$ to the universal cover. The second system then
comes from $F'$ by evaluation at the identity. Its deck action is the
inverse of the specified coefficient action. The shifted cellular
cochains give the derived tensor over the group algebra, using the
orientation of the frame. This is a calculation with parameter $y$
on the total space, with no choice of a section. In the double integral
for $\mathcal B(L\dten_R F,G)$ change variables from $(y,h)$ to
$(yh^{-1},h)$. This gives $\mathcal B(F,L\dten_R G)$. Successive changes
multiply the $h$ variables, giving the same identification for every
parenthesization. Interchanging two torus integrations changes the product
orientation by $(-1)^{b^2}$, canceled by the exchange of the shifts $[b]$.
The regular system gives the identity by the augmentation of the cellular
resolution.

In particular, if $G$ has a specified $S_k$-action, $\mathcal B(F,G)$
depends functorially on $S_k\dten_R F$. Indeed resolve $G$ by the free
$S_k$-module resolution relative to $R$. In each term move the leftmost
$S_k$ factor to $F$ by the preceding change of variables. The faces now
use its multiplication and the $S_k$-actions on both objects. This
expresses the pairing by a bar construction on $S_k\dten_R F$ and $G$.
The compact integration commutes with realization, as can also be checked
on a product chart by the finite cellular complex in the compact variable.
For a supported system $F_j$ at finite level $j$ one has
$S_k\dten_R F_j\simeq S_k\dten_S F_j$ by flat completion. Thus for a
compatible system the last assertion of Lemma~\ref{lem:HC-finite-maps}
makes $\{\mathcal B(F_j,G)\}_{j\ge k}$ isomorphic as a pro-object to the
constant object given by this bar construction on $F_k$ and $G$. This is the pairing of
Corollary~\ref{cor:HC-supported-action} for $I=\mathfrak a S$ and
$A_k=S_k$. If the system is the completion of a single kernel $F$,
that object is exactly $\mathcal B(F,G)$. This also proves the assertion with other flag
variables retained. The calculation uses $q_*$ throughout, so it retains
the connecting class computed after Lemma~\ref{lem:HC-diagonal}.

\begin{lemma}\label{lem:HC-kernel-transport}
The de Rham comparison in Lemma~\ref{lem:HC-torus} takes the
formal Weyl kernel cut at $d,d$ to a formal finite Hecke kernel,
denoted by $D_d$. It takes its counit, coproduct and action to
maps of kernels and convolution in the Betti category. The comparison
commutes with derived reduction in the specified coefficient categories
of Lemma~\ref{lem:HC-coefficients}, with compositions and with maps
between such kernels after integral changes of the Euler marks.
\end{lemma}

\begin{proof}
At a finite level \eqref{eq:HC-Weyl} has regular holonomic
reduction on the enhanced flag. To check this, filter the
coefficient by its maximal ideal and use the output flatness.
On each Bruhat cell the fixed-twist module is equivariant under
the transitive unipotent group with connected stabilizer. Its
restrictions are sums of the twisted constant connection, with
finite multiplicities by coherence and the conormal calculation.
The frame factor is Kummer. Extension across the cells preserves
regularity, by the open and closed triangles. The argument also
applies to the diagonal unit. Thus Theorem~\ref{thm:rh} applies levelwise.
Lemma~\ref{lem:HC-coefficients} identifies the resulting diagrams of
kernels with the specified actions, also when we reduce just one mark
and keep the other generalized.

Begin with two kernels at arbitrary finite levels, before identifying
their rings at the common mark. Apply \eqref{eq:HC-frame-match} in
the middle variable. Conversion of the incoming right operator module
to a left one uses the inverse canonical bundle. In the invariant
description transposition in Lemma~\ref{lem:HC-both-marks} gives the
parameter $-d-2\rho_H$. Tensoring by $\omega_X^{-1}=\mathscr L_{2\rho_H}$
changes it to $-d$. Thus the two exponents on the shared frame are
opposite at the closed point. This is the right action used in
Lemma~\ref{lem:HC-diagonal}.

Let $m=\dim_\C Y=\dim_\C X+b$. On a kernel on $Y^2$ use
$\mathrm{DR}^p_{Y^2}[-m]$. On a frame chart this is the perverse de Rham
complex on $X^2$ shifted by $[-\dim X]$ together with the relative compact
frame shift $[b]$. Indeed the two frame variables contribute $2b$ before
the shift $[-m]$. When two kernels are composed, the two copies of $[-m]$
account for the shift in the balanced tensor of Lemma~\ref{lem:HC-diagonal}
and the shift of the resulting kernel. On an input object use
$\mathrm{DR}^p_Y$. The one kernel shift then accounts for the balanced
tensor alone. The noncharacteristic hypothesis holds since a covector
in the characteristic variety of a diagonally $H$-equivariant kernel
annihilates every infinitesimal diagonal translation. If it vanishes at
one endpoint, transitivity of $H$ on $Y$ forces it to vanish at the other.
For a chain start at an outer endpoint of a kernel and repeat this
argument through the matches. It permits an arbitrary constructible input.

Integrate over the base $X$ of the matched frame. This map is proper.
Together with \eqref{eq:HC-frame-match} and Theorem~\ref{thm:rh} this
identifies the action with compact integration over the full middle
enhanced flag. The comparison is natural on the action nerve. Extension
of operators, the invariant inclusion and the Spencer complexes pull
back in the auxiliary group variables. For the action faces the
corresponding trivializations differ by the lifted $H$-action, which
commutes with the frame torus and preserves that inclusion. The
identification with real averaging is the one at the end of
Lemma~\ref{lem:HC-torus}.

Now fix level $k$ at one outer end. Denote by $M_k$ this reduction and
by $N_j$ the successive reductions of the other kernel at the matching
mark. The two actions of $C$ on the first kernel agree, so the matching
action on $M_k$ factors through $S_k$. In an operator chart the scalar
part of the middle tensor is
\[
      M_k\dten_S N_j\simeq M_k\dten_{S_k}(S_k\dten_S N_j)
                       \qquad(j\ge k).
\]
With the flag operators retained the same formula uses the algebra
$\mathscr A$ and its central quotient
$\mathscr A\otimes_{\OO(\mathfrak t_H^*)}S_k$. This is the ordinary
quotient because the invariant operator algebra is free over the Euler
polynomials locally. By Lemma~\ref{lem:HC-both-marks}, the augmentations
to the tensor over the quotient with $N_k$ give an isomorphism of
pro-objects. The formula and the augmentations are defined over the
central action and thus glue on the base. Using the smooth diagonal a
second time after reducing both entries would change the tensor product.

Apply the comparison of the preceding paragraphs to each pair of levels
$(k,j)$, with its transitions. This identifies the system of contractions
with the system of actual compact integrations before either is replaced
by its constant value. On the operator side this value is the tensor
over the quotient just computed. On the sheaf side it is the relative
bar construction above, with the roles of the two factors exchanged if
necessary. Both replacements are natural. The bar construction takes
place in the full category, and the comparison on the pairs $(k,j)$
uses only bounded regular holonomic complexes. In particular this
argument makes no interchange of de Rham realization and an inverse
limit. The powers of $\mathfrak a S$ are cofinal with the powers of
$\mi_d$, so the comparison gives the required formal systems.

For a chain involving several integral translations use the common
invariant subring $S^{W_I}$ for the largest parabolic in the nested
chain, in displacement coordinates. The integral changes align the
generalized logarithms at each match by Lemma~\ref{lem:HC-coefficients}.
For several independent middle variables the map of bimodules is the
exterior product of the inclusions of invariant operators. Tensoring
these maps in any order gives the same comparison by associativity of
the balanced tensor and composition of direct images. Inserting the
diagonal bimodule acts by the ordinary multiplication isomorphism.
On a frame chart the regular system realizes this map by the augmentation
of the circle resolutions with the orientation fixed above. The global
inclusion of the weight zero summand sends the identity operator to
itself, so these unit maps are respected in the comparison for chains.

In particular let $\varepsilon:L_d\Gamma_d\to\id$ and
$\eta:\id\to\Gamma_d L_d$ be the two adjunction maps. On the balanced
operator kernel the counit acts by evaluation. The coproduct inserts
$\eta$ between its two factors, so it is $L_d\eta\Gamma_d$ with the
new middle mark retained. Both are maps of the outer marked kernels.
Applying the relative comparison to the maps and then using the unit
and binary convolution identifications just proved gives
$D_d\to\one$ and $D_d\to D_d\star D_d$ in the formal category.
The unit here is the completed identity kernel. The two counit diagrams
and the two ways of inserting two copies of $\eta$ are transported by
the same comparisons for chains of length at most three. The comparison
for arbitrary chains transports their higher compatibilities.

For a compact generator with a specified finite action, the same calculation takes
the reductions at the incoming mark. Lemma~\ref{lem:HC-finite-maps}
applied to the kernel system gives the required pro-isomorphism after
this reduction. All comparisons are compatible with restriction of the
input along the quotient maps, since they come from the same invariant
inclusion on the total space and the same reduction adjunctions. Apply
Corollary~\ref{cor:HC-supported-action} now to the input category,
using the cofinal powers of $\mathfrak a S$. This proves naturality for the entire
mapping complexes of the generators, including maps not defined at the
initial level. The functors are continuous by the affine cover calculation
for sections, the localization adjunction and compactly supported
integration. Extension from the compact generators therefore identifies
the comonad actions and their structure maps on the full categories.
\end{proof}

\subsection{The two marks of the big tilting}

We identify $D_d$ as an object before determining its coalgebra.
In this argument a subscript $0$ on a formal kernel means
\emph{derived reduction at the output} to the residue field.
We keep the input generalized. After fixing its frame we view
the reduction on $X$ with twist $d$ and use perverse normalization.
The Euler calculation of Lemma~\ref{lem:HC-torus} with $N_H$ in place of $K$
and the relative comparison of Lemma~\ref{lem:HC-coefficients} identify
this category with a full subcategory of the fixed-twist category on $X$.
The generalized condition at the other mark only selects a direct factor
on finite systems. In particular
for a module for the residue field of the output Euler algebra
we get a $\mathscr D_d$-module. The ordinary algebra quotient
computes this reduction of $\mathscr D$ because the Euler
coordinates form a regular sequence on it.

Write $j_w$ for the inclusion of $N_HwB_H/B_H$ in $X$.
Let $\nabla^d_w$ and $I^d_w$ be the costandard and the simple
twisted perverse objects on this cell, extended to $X$. The
connection on the cell is unique with rank one and strong
$N_H$-equivariance, since the stabilizer is unipotent.

\begin{lemma}\label{lem:HC-weight}
The reduction $(D_d)_0$ is supported on $P_{H,J}/B_H$. On this
closed set it satisfies
\[
 \RHom((D_d)_0,I_w^d)=
 \begin{cases}
 \C[0]&w=1,\\
 0&w\in W_J\setminus\{1\}.
 \end{cases}
\]
The maps are in the category with fixed output twist.
\end{lemma}
\begin{proof}
For a bounded equivariant twisted complex $F$ the resolution in
Lemma~\ref{lem:HC-Weyl} gives
\begin{equation}\label{eq:HC-n-cochains}
 \RHom((D_d)_0,F)=
   C^\bullet\big(\mathfrak n,\RR\Gamma(X,F)\big)_{m_e},
 \qquad m_e=\kappa-\rho_H .
\end{equation}
Here the subscript on the right selects a generalized Cartan weight.
To verify the action, right multiplication by $h\in\mathfrak t_H$
lifts on the resolution to
$P\otimes v\mapsto Ph\otimes v-P\otimes\operatorname{ad}(h)v$
on the exterior powers of $\mathfrak n$. The two terms commute
with the differential because $hx-[h,x]=xh$. After applying Hom
this is the action on cochains, including the action on
$\bigwedge\mathfrak n^*$. The input condition of
\eqref{eq:HC-Weyl} selects precisely $m_e$. Forgetting strong
$N_H$-equivariance in this Hom is fully faithful on equivariant
objects by the contractible nerve calculation above.

For $F=\nabla^d_w$ all weights on the right before selection lie in
\begin{equation}\label{eq:HC-weights}
       w\kappa-\rho_H-\Z_{\ge0}\Phi_H^+ ,
\end{equation}
where the last term means the monoid generated by the positive
roots of $H$. We give the calculation, including the normal
directions. The cell is an affine unipotent group in root
coordinates indexed by the $\beta>0$ with $w^{-1}\beta<0$.
Functions there have weights which are sums of the $-\beta$.
Along the cell the frame line has weight $-wd$ at $w$.
In the normal directions the tangent weights are $-\beta$ for
$\beta>0$ with $w^{-1}\beta>0$. Direct image for left modules
has the determinant of this normal space on its generating
distribution, and its filtration by normal derivatives has
successive coefficients the symmetric powers of the normal
space. To see the determinant, in a normal coordinate $x$ the
term $x\partial_x$ acts as $-1$ on the distribution killed by
$x$, just as at the base flag. These bundles can be trivialized
over the cell by translating the fiber at $w$ by its unipotent
coordinates, compatibly with conjugation by $T_H$. Thus the top
weight is
\[
 -wd-\sum_{\beta>0,\ w^{-1}\beta>0}\beta
       =-wd-\rho_H-w\rho_H=w\kappa-\rho_H .
\]
For global sections of the star extension we can first use the
closed embedding in the open obtained by removing the boundary
of the cell. Each term of the normal filtration is acyclic there
since the cell is affine. Passage to the union and the factors
$\bigwedge\mathfrak n^*$ only give weights as in
\eqref{eq:HC-weights}.

If $m_e$ occurs, then $w\kappa-\kappa$ is a nonnegative
integral sum of positive roots. In particular this difference
is real. It equals $w\Re\kappa-\Re\kappa$, a nonpositive sum
of simple roots by dominance. Since the positive root cone is
pointed, $w\kappa=\kappa$. The stabilizer of $\kappa$ is $W_J$,
by taking the stabilizer of its real part and then of its
imaginary part in that group. Consequently
$\RHom((D_d)_0,\nabla^d_w)=0$ for $w\notin W_J$. By restriction
adjunction this tests the ordinary restriction to each such
cell against its rank-one twisted system. It is a conservative
test on finite complexes on the cell, proving the support assertion.

For $1\ne w\in W_J$ choose a right descent $s\in J$. The
Schubert variety of $w$ is the full inverse image of its image
under $X\to H/P_{H,s}$. Along the fibers the twist has degree
$\langle d,\beta_s^\vee\rangle=-1$, where $\beta_s$ is the
simple root of $H$. Locally on the base the flag bundle is the
product with $\bP^1$, and in such a product the twisted intersection
complex is the external product with $\OO_{\bP^1}(-1)$ as a
twisted differential module. Indeed on the big cell of the
fiber this is the prescribed connection, and smooth inverse
image with the dimension shift preserves intermediate extension.
Both coherent cohomology groups of $\OO_{\bP^1}(-1)$ vanish.
It follows that $\RR\Gamma(X,I_w^d)=0$. For $w=1$ the sections
are the Verma module of highest weight $m_e$. Its highest weight
space is a line, and all the weights of
$\bigwedge^{>0}\mathfrak n^*$ are strictly below zero. Thus the
$m_e$ part of the cochains is exactly that line in degree zero.
This proves the formula.
\end{proof}

We separate the formal lifting step from the calculation with simple
objects. Let $A_n=S/\mi_d^n$, and let $\mathcal K_n$ be the relative
module category with specified $A_n$-action at the output and generalized
input mark. Write $\rho_{m,n}=A_n\dten_{A_m}-$ for derived reduction
from $m$ to $n$ and $\iota_{n,m}$ for its right adjoint, restriction
of scalars. We form these reductions in the ambient presentable relative module
categories. The boundedness used for the tests at level one imposes no boundedness
requirement on arbitrary derived reductions between the Artinian quotients.

\begin{lemma}\label{lem:HC-square-zero}
Let $D_n,B_n\in\mathcal K_n$ be systems equipped with compatible
equivalences $\rho_{n+1,n}D_{n+1}\simeq D_n$ and
$\rho_{n+1,n}B_{n+1}\simeq B_n$. With $J_n=\mi_d^n/\mi_d^{n+1}$
there is an exact sequence
\[
 \Hom_{\mathcal K_{n+1}}(D_{n+1},B_{n+1})
 \longrightarrow\Hom_{\mathcal K_n}(D_n,B_n)
 \longrightarrow J_n\otimes_\C\Hom_{\mathcal K_1}(D_1,B_1[1]).
\]
If $\Hom_{\mathcal K_1}(D_1,B_1[1])=0$, every isomorphism
$D_1\simeq B_1$ extends to an isomorphism of the systems.
\end{lemma}
\begin{proof}
The ideal $J_n$ is square-zero in $A_{n+1}$ and the action on it
factors through $A_1=\C$. Indeed the relative bimodule $J_n$ is discrete, so its
action factors through $H^0(A_{n+1}\dten_S A_{n+1})=A_{n+1}$, and $\mi_dJ_n=0$.
Tensoring the sequence
$0\to J_n\to A_{n+1}\to A_n\to0$ over $A_{n+1}$ with $B_{n+1}$
therefore gives the triangle
\[
 \iota_{1,n+1}(J_n\otimes_\C B_1)\longrightarrow B_{n+1}
       \longrightarrow\iota_{n,n+1}B_n\xrightarrow{+1}.
\]
Apply $\RHom_{\mathcal K_{n+1}}(D_{n+1},-)$ and use the reduction
adjunctions at levels $n$ and one. The first term becomes
$J_n\otimes_\C\RHom_{\mathcal K_1}(D_1,B_1)$ since $J_n$ is finite
dimensional. The arrow to the third term is reduction of morphisms.
Taking cohomology gives the asserted sequence.

Under the vanishing hypothesis, lift the chosen isomorphism at level
$n$ and choose a homotopy identifying its reduction with that map.
The cone of the lift reduces to zero at level $n$ and hence at level
one. The same triangle applied to the cone shows that it vanishes
already at level $n+1$. Induction gives a compatible family of
equivalences. Each step chooses a point in the homotopy fiber of
reduction over the preceding map, which gives a point of the limit
of the tower of mapping spaces. The choices need not be unique.
\end{proof}

\begin{lemma}\label{lem:HC-tilting}
There is an isomorphism of formal kernels
$D_d\simeq\widehat\Xi_{J,t}$, where the completion on the right
is at the output mark $t$.
\end{lemma}
\begin{proof}
The finite big tilting is supported on $P_{H,J}/N_H$ by
Lemma~\ref{lem:par-tilt}. We first check the tests of
Lemma~\ref{lem:HC-weight} for its output reduction. By extension
and restriction of scalars, maps from this reduction into a
fixed-twist system are computed by maps from $\Xi_J$ into the
system on the enhanced flags with its frame shift $[b]$. For
the point system the answer is $\C[0]$, by the standard
filtration and costandard orthogonality of
Proposition~\ref{prop:hecke}. For $w\ne1$ use the opposite cell
description of the tilting in the Levi from
\cite[proof of Lemma~3.11]{DY26a}.
The frame character $t$ is trivial on the coroot lattice of
the Levi, hence extends to a character of its fundamental group.
The corresponding local system on the Levi is constant on the
opposite unipotent group. In particular, after restriction to
the identity frame in the opposite chart the remaining complex
is, up to shift, the ordinary intersection complex.

Let $s$ be the right descent used above and write $f$ for the
nondegenerate additive character of the opposite unipotent group
used in the Whittaker test. On this chart projection to the
minimal partial flag is quotient by the right negative simple
root group. The ordinary intersection complex is pulled back from
that quotient, up to shift. In coordinates $v x_{-\beta_s}(a)$
the function is $f(v)+ca$ with $c\ne0$. Replacing $a$ by this
last coordinate makes $f$ a projection and keeps the sheaf pulled
back from the other factor. Its vanishing cycles are zero. This
proves all the tests on the closed set, with the same answers.

To see why the tests identify the objects, take the bounded
perverse category on this finite union of cells. Every object of
its heart has finite length with the indicated simples. By
induction on length the maps from either reduction into a heart
object are concentrated in degree zero. Let $A$ denote either
reduction. If its highest nonzero perverse degree were $q>0$, choose a
simple quotient $\prescript{p}{}{H}^q(A)\twoheadrightarrow I_w^d$. The composite
\[
 A\longrightarrow {}^pH^q(A)[-q]\longrightarrow I_w^d[-q]
\]
induces this quotient on perverse cohomology in degree $q$. It is therefore
nonzero, contrary to the tests. Thus
$A$ has perverse degrees at most zero. A nonzero map to $I_1^d$
is consequently surjective on perverse degree zero. Let $B$ be
the other reduction and let $K$ be the fiber of $A\to I_1^d$.
Then $K$ has perverse degrees at most zero. Each piece of its
perverse filtration is $P[j]$ with $P$ in the heart and $j\geq0$.
We have $\Hom(B,P[j+1])=0$ by the heart calculation. The exact
sequence
\[
 \Hom(B,A)\longrightarrow\Hom(B,I_1^d)
             \longrightarrow\Hom(B,K[1])=0
\]
therefore lifts a nonzero map $B\to I_1^d$ through $A$.
The lift induces an isomorphism on maps into every shifted
simple, by the two tests. Its cone belongs to the thick closure
of these simples, so the cone is zero.

For the formal lift let $D_n$ and $B_n$ be the output reductions of
$D_d$ and $\widehat\Xi_{J,t}$ to $A_n$. Thus $D_1=(D_d)_0$ and
$B_1=(\widehat\Xi_{J,t})_0$ in the notation of the tests.
Lemmas~\ref{lem:HC-coefficients} and~\ref{lem:HC-kernel-transport}
place these objects in the relative module categories $\mathcal K_n$.
The compatibility of the derived reductions follows for $D_n$ from
Lemmas~\ref{lem:HC-Weyl} and~\ref{lem:HC-both-marks} and for $B_n$ from
the free standard filtration. At level one, fixing the input frame gives
exactly the fixed output twist of Lemma~\ref{lem:HC-weight}. The
perverse upper bound for $B_1$ and the heart calculation for $D_1$
give $\Hom_{\mathcal K_1}(D_1,B_1[1])=0$ by the same filtration
argument as for $K$. Lemma~\ref{lem:HC-square-zero} lifts the
isomorphism just proved to the formal systems.
\end{proof}

This identifies the underlying formal kernels. Compatibility with
the coalgebra structures is established separately in
Lemma~\ref{lem:HC-chain} and Proposition~\ref{lem:HC-gauge}.

\subsection{The left adjoint at a singular character}

The fully faithful right adjoint $R^0$ of Proposition~\ref{prop:HC-projector} and the
left adjoint $L^0$ of $\Gamma^0$ play different roles. We compute $L^0$ on one
simple module to see why the proposition uses unbounded categories. We then compute
extensions in the ordinary finite length category by a separate argument.

Let $H_0=\mathrm{SL}_{2,\R}$, let $K$ be the complexified maximal compact torus
and let $\kappa=0$. Choose a basis in which $K$ is diagonal. Use the upper triangular
Borel in this basis to define the highest weight, and let $e,h,f$ be the usual
generators with $[h,e]=2e$, $[h,f]=-2f$ and $[e,f]=h$. Identify a weight with its
value on $h$. Thus $d=-1$. The Casimir $(h+1)^2+4fe$ acts by $(m+1)^2$ on a
highest weight module of highest weight $m$. Let
\[
 A_0=U(\mathfrak{sl}_2)/\big((h+1)^2+4fe\big),\qquad
 x=h+1,\quad y=e,\quad z=-4f,\qquad M=A_0/(A_0x+A_0y).
\]
The relations give $zy=x^2$, $yz=(x-2)^2$, $yx=(x-2)y$ and $xz=z(x-2)$.
The Verma module $M$ of highest weight $-1$ has one line in each weight
$-1,-3,\ldots$. It is simple since $y$ is injective on every weight below $-1$
by the first relation. These integral weights give its $K$-action.

\begin{lemma}\label{lem:singular-free-resolution}
With row vectors for free left $A_0$-modules, a free resolution of $M$ is
\[
 \cdots\xrightarrow{B} A_0^2\xrightarrow{C} A_0^2
      \xrightarrow{B} A_0^2\xrightarrow{d_1}A_0\longrightarrow M,
 \qquad
 d_1=\binom{x}{y},\quad
 B=\begin{pmatrix}-x&z\\y&2-x\end{pmatrix},\quad
 C=\begin{pmatrix}x&z\\y&x-2\end{pmatrix},
\]
where the matrices act on the right and alternate from the second differential on.
\end{lemma}
\begin{proof}
The four relations above give $Bd_1=0$ and $BC=CB=0$. In homological degree
$j$ give each basis vector filtration degree $j$ for the PBW filtration. The
central relation has symbol $x^2-zy$, a nonzero divisor in $P=\C[x,y,z]$.
Every element of its ideal in the enveloping algebra is a single multiple of
the Casimir, so $\gr A_0=P/(zy-x^2)$. Write $q=zy-x^2$.

Lift a relation in the kernel of the first graded differential to $rx+sy=tq$
in $P$. Then $(r+tx)x+(s-tz)y=0$, so $(r,s)$ is a sum of multiples of
$(-x,z)$ and $(y,-x)$. These are the rows of the symbol $\bar B$. The symbols
satisfy $\bar B\bar C=\bar C\bar B=qI_2$ over $P$. If a lifted row satisfies
$v\bar B=qw$, multiplying by $\bar C$ and cancelling $q$ gives $v=w\bar C$.
The other kernel follows by interchanging the matrices. This proves graded
exactness in positive degrees. For a filtered cycle, lift a preimage of its
leading symbol and subtract the resulting boundary. Each subtraction lowers
the filtration degree and the filtration is bounded below in each term.
Finally the cokernel of $d_1$ is $M$ by definition.
\end{proof}

\begin{lemma}\label{lem:singular-unbounded}
On the affine chart of $H/B_H$ consisting of the lines $[1:4w]$, let
$D=\C\langle w,\partial\rangle/([\partial,w]-1)$. After forgetting equivariance
and taking sections over this chart one has
$H^{-j}(L^0 M)\simeq D/D\partial\ne0$ for every $j\geq1$.
\end{lemma}
\begin{proof}
Before equivariance the prescribed functor $\Gamma^0$ takes sections as an
$A_0$-module via $A_0\to\Gamma(X,\mathscr D_{-1})$. Indeed the Euler action
is now $-1$ and the central map is $E\mapsto[-E-\rho_H]$.
Its left adjoint on the free module $A_0$ is $\mathscr D_{-1}$, since maps
from this sheaf of left modules compute sections. Endomorphisms act by right
multiplication. Resolving by free modules and taking the realization therefore
gives $\mathscr D_{-1}\dten_{A_0}-$ on the underlying modules. This computes the
underlying object of the equivariant adjoint as well. In the action nerve the
localization adjunction is linear for the group action by
Theorem~\ref{thm:extended-localization}. The free resolution defining $L'_d$
in Proposition~\ref{prop:HC-projector} and extension to residue scalars commute
with all the pullbacks in this nerve. Evaluation in degree zero thus gives the
same adjunction before equivariance. The free resolution need only be used
after this evaluation.

Write a nonzero vector above the chart as $(r,ra)$ with $a=4w$. The inverse
left action on functions gives $f=-\partial_a$, $h=2a\partial_a-r\partial_r$
and $e=a^2\partial_a-a r\partial_r$. Substituting $r\partial_r=-1$ gives
$z=\partial$, $x=2\partial w$ and $y=4w\partial w$. Let
$u_\pm=(\partial,\pm 2w\partial)^t$ and $v_\pm=(\pm 2w,1)$. The three
differentials of Lemma~\ref{lem:singular-free-resolution} become
\[
           d_1=u_+\,2w,\qquad B=u_-v_-,\qquad C=u_+v_+ .
\]
Multiplication by $u_\pm$ sends $(b,c)$ to $(b\pm 2cw)\partial$. It has
image $D\partial$ and kernel $Dv_\mp$, since $D$ is a domain by its order
filtration. Right multiplication by $2w$ and the two maps $b\mapsto bv_\pm$
are injective. Thus in every positive homological degree the cycles are
$Dv_-$ or $Dv_+$ and the boundaries are $D\partial v_-$ or $D\partial v_+$
with the same sign. Evaluation on $1$ identifies $D/D\partial$ with $\C[w]$ as a left module. Hence the left adjoint does not preserve boundedness.
\end{proof}

\begin{lemma}\label{lem:singular-odd-heart}
In the ordinary finite length category $\mathcal B$ of $(\mathfrak{sl}_2,K)$-modules
with this prescribed central character and odd weights,
$\Ext^{2n}_{\mathcal B}(M,M)=\C$ for all $n\geq0$. In particular $M$ has
infinite projective dimension in $\mathcal B$.
\end{lemma}
\begin{proof}
For an object $V$ let $V_m$ be its weight $m$ space. On the edge from $m$ to
$m+2$ the two composites of $y$ and $z$ are multiplication by $(m+1)^2$.
Thus $y$ has inverse $z/(m+1)^2$ except on the edge from $-1$ to $1$.
The remaining data are finite-dimensional spaces $V_{-1},V_1$ and maps
$a:V_{-1}\to V_1$, $b:V_1\to V_{-1}$ with $ab=ba=0$.

Conversely repeat $V_{-1}$ on the negative odd weights and $V_1$ on the
positive odd weights. On each of the other edges take $y=1$ and $z=(m+1)^2$,
and take $y=a$, $z=b$ on the exceptional edge. With $h$ acting by the weight
this gives $[y,-z/4]=h$ and the required Casimir relation. These modules
are generated by the two middle spaces. Submodules are exactly the pairs of
subspaces stable under the two arrows, so the modules have finite length.
Transport along the invertible edges identifies the two constructions as
inverse exact functors, including on morphisms.

The module $M$ corresponds to the simple at $-1$. At either vertex the
representation with one copy of $\C$ at each vertex, outgoing arrow the
identity and reverse arrow zero, represents evaluation there. It is the
projective cover of the corresponding simple and its radical is the opposite
simple. Resolving $M$ therefore alternates the two covers. Applying
$\Hom_{\mathcal B}(-,M)$ gives $\C$ in even degrees and zero in odd degrees,
as asserted. This calculation uses only the ordinary category $\mathcal B$.
\end{proof}

\section{Translation and the coalgebra of localization}\label{sec:translation}

\subsection{Coalgebras of parabolic averaging}

It remains to compare the adjunction maps. We give the argument
because an isomorphism of the two averaging objects alone would
give no comparison of their module categories. We use
$S'=\widehat R_t$ in this calculation. If $W_I$ fixes $t$ through
its simple root equations, write $B_I'=\widehat\Xi_{I,t}$ and
let $B_\varnothing'$ be the completed unit. Use the coalgebra
from Lemma~\ref{lem:par-tilt}. For $J\subseteq I$ let
$r_{IJ}:B_I'\to B_J'$ be restriction, a map of coalgebras
by the flag diagram, with $r_{II}=\id$. Define
\[
 A_{J,n}=\underbrace{S'\otimes_{(S')^{W_J}}\cdots
           \otimes_{(S')^{W_J}}S'}_{n+1\ \mathrm{factors}} .
\]
In exponential coordinates the group acts by reflections on
displacements. Thus $S'$ is finite free over $(S')^{W_J}$ by
the invariant theorem for Weyl groups. In particular the
displayed rings are complete for any endpoint topology. They
are local, since the fiber of the orbit of the closed point
has just one underlying point.

\begin{lemma}\label{lem:HC-chain}
For $J\subseteq I$ and $n\ge1$, let $\Delta_J^{(n)}:B_J'\to
(B_J')^{\star n}$ be the iterated coproduct, with $\Delta_J^{(1)}=\id$.
The $n$ kernels have $n+1$ marks. Multiplying
$\Delta_J^{(n)}\circ r_{IJ}$ by functions of these marks gives an isomorphism
\[
  A_{J,n}\ \xrightarrow{\ \sim\ }\
  \RHom(B_I',(B_J')^{\star n})
\]
concentrated in degree zero. For $n=0$ use the counit and $S'$.
Composition along a subchain is substitution of the corresponding
coordinates, with multiplication of the functions. Applying a
counit identifies two consecutive coordinates.
\end{lemma}
\begin{proof}
By the filtration argument of Lemma~\ref{lem:even-words} the
uncompleted Hom is finite free over the output ring in degree
zero. Hom for the formal kernels is its completion. Indeed at
level $k$, reduction adjunction computes maps from the original
source into the reduced target. A finite free resolution of
$R/\mathfrak n_t^k$ and the filtration calculation identify these
maps with the reduction of the original Hom. The transition maps
are surjective. This also proves the statement about degree for
arbitrary products of the averaging objects. For $n=0$ use the
standard filtration against the costandard unit.

Use Theorem~\ref{thm:even-dt} and Lemma~\ref{lem:par-tilt} to
compute the maps on the flag diagrams. At the fraction field
of $S'$ the marked element is regular semisimple. With the output
flag fixed, the other $n$ refinements are independent choices
indexed by $W_J$. The source has the structure line at every
possible pair of endpoints since $W_J\subset W_I$. The proposed
map thus identifies both sides with functions on $W_J^n$ over
this field. In particular the marks agree on the invariants,
and all substitution formulas follow there. Since the Hom
modules have no torsion, the formulas hold wherever the maps
are defined.

Here are details that the generic inverse has no denominators.
Both modules are free over the regular local ring $S'$, so it
suffices to work at every prime of height one. Let $x\in T(S')$
be the tautological mark. Compose a given map on the coherent
side with the quotient from $\OO_{\mathfrak Z}$ to $C_I$.
By adjunction along the projection from chains to their two
endpoints this gives a function on the derived chain of $J$-flags.
In particular it gives an ordinary function upon pullback to any
ordinary family of chains. For completed maps this prescription
can be made by first applying it to uncompleted maps and extending
scalars on the output. The resulting function at generic points
is the same tuple of values as above. Away from the reflecting
divisors of $W_J$, take the element $x$ and the coordinate
refinements $\dot wB$ in $P_J/B$. The marked tensor algebra
there is the product on the distinct choices, giving the required
integrality. Only the reflecting divisors for $J$ matter for this
test.

Let the prime be a reflecting divisor for the $J$-Levi. Of its
two roots choose $\alpha$ with $U_\alpha\subset B$, using the Borel
fixed after Theorem~\ref{thm:even-dt}. The element
$e^\alpha(x)-1$ is a local parameter up to a unit. Indeed in the
formal exponential coordinates it is the linear form $\alpha$ times
a unit. The generic stabilizer on this divisor in $W_J$ is precisely
$\{1,s_\alpha\}$. Over the local discrete valuation ring use the
element $x u_\alpha(1)$ in the output Borel. We may work over a
faithfully flat strictly henselian extension to lift $x$ to the
product of $\mathrm{SL}_2$ and the connected central torus of this
rank-one Levi. The product map is a central isogeny, hence \'etale
in characteristic zero. Choose the two-dimensional basis so that
$U_\alpha$ is upper triangular. In this factor the element has matrix
\[
          \begin{pmatrix}a&c\\0&a^{-1}\end{pmatrix},
      \qquad a^2=e^\alpha(x),\qquad c\ \text{a unit}.
\]
For each coset of $\langle s_\alpha\rangle\backslash W_J$ take
the orbit of $\dot wB$ under the rank-one group. It is the
projective line with torus-fixed flags $\dot w B$ and
$\dot s_\alpha\dot w B$, since the stabilizer in the rank-one
group is a Borel. Both flags refine the same $J$-partial flag.
The central torus of the rank-one Levi fixes the whole line.
An invariant vector line in the standard representation lies in
the chart $(1,y)$ since the other coordinate line is moved by
the unit $c$. The equation with eigenvalue $z$ is
\[
             z=a+cy,\qquad (z-a^{-1})y=0 .
\]
Thus the invariant lines form the finite flat scheme with equation
$(z-a)(z-a^{-1})=0$, including over the special fiber. At the
generic point conjugation by an element of $U_\alpha$ takes the
chosen group element to $x$. The two marks are therefore $w^{-1}x$
and $w^{-1}s_\alpha x$, in one of the two orders.

Let $\mathcal O$ be the extended discrete valuation ring and
let $k$ be its residue field. For a single refinement evaluation
on the disjoint union of the test schemes gives a map
\[
 A_{J,1}\otimes_{S'}\mathcal O
   \longrightarrow
 \prod_{\langle s_\alpha\rangle\backslash W_J}
               \mathcal O[z]/((z-a)(z-a^{-1})).
\]
Both sides are free of rank $|W_J|$. Over $k$ the reduced marks
separate the cosets, because the stabilizer of the output mark
has order two. It remains to detect the nilpotent direction in
each factor. Choose $\lambda\in X^*(T)$ with
$m=\langle w\lambda,\alpha^\vee\rangle\ne0$.
Up to interchange of the two branches, the coefficient of $z$
in the basis $1,z$ for the function $e^\lambda$ of the new
mark is
\[
 \frac{e^{w\lambda}(x)-e^{s_\alpha w\lambda}(x)}{a-a^{-1}}
   = e^{w\lambda}(x)\frac{1-a^{-2m}}{a-a^{-1}} .
\]
Since $a^2=1$ in $k$, the second factor reduces to $m/a$,
a unit also for negative $m$. The image on this factor thus
contains a generator of the dual numbers over $k$. The kernels
of the evaluations on the different factors are pairwise comaximal,
since their radicals are the distinct maximal ideals of the
reduced marks. The Chinese remainder theorem gives surjectivity
over $k$. Nakayama's lemma and equality of ranks give the
isomorphism over $\mathcal O$.

For $n$ refinements take the $n$-fold product of these schemes
over the output. Each flag refines the same partial flag and
contains the same element, so this product parametrizes chains
of the required kind. Its algebra is the tensor product of the
$n$ single-refinement algebras over the first copy of $\mathcal O$,
hence is $A_{J,n}\otimes_{S'}\mathcal O$. Evaluating the given
function on this family puts its generic tuple in that algebra.
Faithful flatness gives membership over the original discrete
valuation ring. Intersecting these lattices inside the generic
fiber recovers $A_{J,n}$, since it is free over the normal
domain $S'$.
\end{proof}

\begin{proposition}\label{lem:HC-gauge}
Let $B_J'$ have the marked Hom identifications and substitution laws
of Lemma~\ref{lem:HC-chain}, with mapping complexes concentrated in
degree zero and $A_{J,n}$ complete local. Every counital coalgebra
structure on $B_J'$ is isomorphic to the specified one. For a system
of coalgebra maps over a poset of subsets of $I$ containing $I$ as
its largest element, the isomorphisms can be chosen to identify all
maps with the restrictions $r_{LJ}$ for $J\subset L$. Here we use
injectivity of precomposition by $r_{IL}$ on maps $B_L'\to B_J'$,
as supplied by the same identifications.
\end{proposition}
\begin{proof}
\emph{The two structure maps.}
Fix $J$ and write $C=(S')^{W_J}$. The mapping spaces for the
coalgebra identities are discrete by Lemma~\ref{lem:HC-chain} and its
proof. In the coordinates of that lemma the counit is the specified
counit multiplied by $u(x)\in S'$ and the coproduct is the specified
coproduct multiplied by $c(x,y,z)\in A_{J,2}$. Applying the counit
to the first and second factors, respectively, gives
\[
       u(x)c(x,x,z)=1,\qquad c(x,z,z)u(z)=1 .
\]
Evaluation at the common closed point gives a nonzero residue for
both $u$ and $c$. They are units since their rings are local.

\emph{Normalization.}
For a change of coordinates by $a(x,y)\in A_{J,1}^\times$, transport
the counit by precomposition with $a^{-1}$ and the coproduct by
precomposition with $a^{-1}$ and postcomposition with $a\star a$.
The multipliers become
\[
     \frac{u(x)}{a(x,x)},\qquad
     \frac{a(x,y)a(y,z)}{a(x,z)}c(x,y,z).
\]
Taking $a(x,y)=u(x)$ gives the specified counit and multiplier
$c'(x,y,z)=u(y)c(x,y,z)$. Both $c'(x,x,z)$ and $c'(x,z,z)$ equal
one, so $c'$ has residue one.

\emph{The additive identity.}
On four marks the two iterated coproducts give
\[
    c'(x,y,w)c'(y,z,w)=c'(x,z,w)c'(x,y,z).
\]
The logarithm $\ell=\log c'$ converges in the maximal ideal of
$A_{J,2}$. All substitutions are continuous local maps. Taking the
logarithm on the four marks $v,x,y,z$ yields
\[
 \ell(v,x,z)+\ell(x,y,z)=\ell(v,y,z)+\ell(v,x,y).
\]

\emph{Contraction.}
The normalized Reynolds map $E(s)=|W_J|^{-1}\sum_{w\in W_J}w(s)$
is a $C$-linear retraction $S'\to C$. It therefore acts on the
first tensor factor of $A_{J,n}$ with values in $A_{J,n-1}$.
Let $h(x,y)=E_v(\ell(v,x,y))$. Applying $E_v$ to the additive
identity leaves $\ell(x,y,z)$ unchanged and gives
\[
          \ell(x,y,z)=h(y,z)-h(x,z)+h(x,y).
\]
Here $h(x,x)=0$ since $c'(v,x,x)=1$. Only linearity over $C$ and
$E(1)=1$ were used.

\emph{Removing the multipliers.}
The equation $h(x,x)=0$ implies zero residue, so $a=\exp h$ is
defined and $a(x,x)=1$. Exponentiation gives
$c'(x,y,z)=a(x,y)a(y,z)/a(x,z)$. The change of coordinates by
$a^{-1}$ thus preserves the normalized counit and gives the specified
coproduct.

After choosing these isomorphisms separately, each coalgebra map
from the largest object to $B_J'$ is $r_{IJ}$ followed by multiplication
by $v_J(x,y)\in A_{J,1}$. The two coalgebra equations read
\[
       v_J(x,x)=1,\qquad v_J(x,z)=v_J(x,y)v_J(y,z).
\]
The first makes $v_J$ a unit by locality, and together the equations
say that multiplication by $v_J$ is a coalgebra automorphism of $B_J'$.
Undo this automorphism for every proper subset. For $J\subset L\subset I$
the resulting map $b_{LJ}$ satisfies
$b_{LJ}r_{IL}=r_{IJ}=r_{LJ}r_{IL}$. In the two copies of $A_{J,1}$
describing these Hom spaces, precomposition by $r_{IL}$ sends the
multiplier of $r_{LJ}$ to the same multiplier of $r_{IJ}$. Thus it
is injective and $b_{LJ}=r_{LJ}$. Discreteness gives compatibility
on the entire diagram.
\end{proof}

\subsection{Translation to nested walls}

Fix a lexicographically dominant $\kappa_I$ whose vanishing
simple roots are $I$. For each $i\in I$ choose a positive integral
multiple $\nu_i$ of the corresponding fundamental weight of $H$
in the root lattice. This choice is available for any isogeny
type. For $J\subset I$ let
\[
 \kappa_J=\kappa_I+\sum_{i\in I\setminus J}\nu_i,\qquad
 d_J=-\kappa_J-\rho_H .
\]
The zero set is $J$ and all $d_J$ have the same exponential $t$.
For $J\subset L\subset I$ let $E_{JL}$ be the irreducible
finite-dimensional $H$-module with lowest weight
$-\nu_{JL}=\kappa_L-\kappa_J$. Write
\begin{equation}\label{eq:HC-trans}
  F_{JL} M=\operatorname{pr}_{[\kappa_L]}(E_{JL}\otimes M),\qquad
  G_{LJ} N=\operatorname{pr}_{[\kappa_J]}(E_{JL}^*\otimes N)
\end{equation}
for translation to and out of the wall. The projections take the
indicated generalized central summand.

\begin{lemma}\label{lem:HC-trans}
Use the line twists of Lemma~\ref{lem:HC-torus} to identify the
geometric source categories of $\Gamma_{d_J}$ for all $J$.
There are compatible isomorphisms
\[
  \Gamma_{d_L}\simeq F_{JL}\Gamma_{d_J},\qquad
  L_{d_L}\simeq L_{d_J}G_{LJ}.
\]
Under these identifications the map of comonads from $Q_{d_L}$
to $Q_{d_J}$ is induced by the counit $G_{LJ}F_{JL}\to\id$.
It is a map of the formal kernels in
Lemma~\ref{lem:HC-kernel-transport}.
\end{lemma}
\begin{proof}
We use a weight filtration as in the integral case of
\cite[Proposition~2.8]{BG98}. For a
finite-dimensional representation $E$ filter the homogeneous
bundle $H\times^{B_H} E$ by a $B_H$-stable flag on $E$.
The trivialization $[h,v]\mapsto(hB_H,hv)$ identifies this
bundle with the trivial bundle carrying the diagonal action.
After tensoring with a $\mathscr D$-module $M$ of parameter
$d_J$, the quotient of weight $\mu$ is
$\mathscr L_{-\mu}\otimes M$ with parameter $d_J-\mu$.
Indeed the character on the fiber is $\mu$, so its functions
transform on the right by $-\mu$. The flag is preserved by the
infinitesimal diagonal action and by each $K_\xi$. Taking
derived global sections gives a filtration of
$E\otimes\Gamma_{d_J} M$ with central supports
$[\kappa_J+\mu]$. The finite set of supports splits into
generalized summands by the relatively prime central ideals.
This applies to all objects in the representation block, since
\eqref{eq:HC-faithful} exhibits each as a retract of one obtained
by global sections. Hence the projections in \eqref{eq:HC-trans}
exist, and the ordinary tensor adjunctions give both adjunctions
between $F_{JL}$ and $G_{LJ}$.

Take $E=E_{JL}$ and $\nu=\nu_{JL}$. Every weight $\mu$ lies in
the convex hull of $-W\nu$, so $\|\mu\|\le\|\nu\|$ for an
invariant Euclidean norm on the real weight space. If
$\kappa_J+\mu=w\kappa_L$, write $x=\Re\kappa_L$ and use
$\Re\kappa_J=x+\nu$. We obtain
\[
 \|\mu\|^2-\|\nu\|^2
   =\|wx-x\|^2+2(\nu,x-wx)\ \ge\ \|wx-x\|^2.
\]
Indeed $x$ and $\nu$ are dominant, so the second term is
nonnegative. Thus $wx=x$ and $\mu=-\nu$. This argument uses
that $\mu$ is real and imposes no integrality on $\kappa_L$.
The lowest weight occurs once and is a quotient of the
$B_H$-module. Its quotient map realizes the first isomorphism,
since $d_L=d_J+\nu$. Taking left adjoints gives the second.

For a chain, choose the lowest weight quotients multiplicatively.
The tensor of two representations in the chain contains the
irreducible summand of the sum of the lowest weights once.
All its weights and those of the other summands satisfy the
same norm bound for the sum. In fact the full tensor has weights
in the convex hull of the Weyl orbit of the sum, by dominance
of the two negatives of the lowest weights. Only the sum of
the two lowest weights contributes to the final projection,
and its first weight already belongs to the required intermediate
projection. More explicitly, project the tensor product of the two
representations onto its summand with this lowest weight,
normalizing the projection on the tensor of the two lowest
weight lines. It induces an isomorphism after the two central
projections on every object of the form $\Gamma_{d_J} M$ by the
filtration just calculated. By \eqref{eq:HC-faithful} every
object of the block is a retract of one of these, so the same
natural map is an isomorphism on the block. For three or more
factors the lowest weight of the sum again occurs once. The
two composites have the same normalization there and hence
are equal. This proves compatibility for chains.

We now construct the map on the two operator factors of
Theorem~\ref{thm:extended-localization}. Let
$q:E\otimes\OO_X\to\mathscr L_\nu$ be the lowest weight quotient.
On the input flag we need the map of right $\mathscr D$-modules
\[
 q_{\mathscr D}:\mathscr P=E\otimes_\C\mathscr D
       \longrightarrow \mathscr T=\mathscr L_\nu\otimes_{\OO_X}\mathscr D,
 \qquad e\otimes P\longmapsto q(e)\otimes P .
\]
Indeed $(q(e)\otimes P)Q=q(e)\otimes(PQ)$. Multiplication
$\ell\otimes P\mapsto\ell P$ identifies $\mathscr T$ with the operators
of right torus weight $\nu$ on $Y$. In a frame with torus coordinate $z$
they are $z^\nu\mathscr D$. Left multiplication by $A\in\mathscr D$ acts
in this frame by $z^{-\nu}Az^\nu$, so the left Euler parameter is the
right one plus $\nu$. Multiplication by the operators of weight $-\nu$
gives the inverse bimodule. Let $\lambda_\xi$ denote the infinitesimal
operator of $\xi\in\mathfrak h$ on $Y$. Equivariance of $q$ gives
$\lambda_\xi q(e)P=q(\xi e)P+q(e)\lambda_\xi P$.
Thus $q_{\mathscr D}$ intertwines the diagonal left $U$-action on
$\mathscr P$ with the left $U$-action on $\mathscr T$.

Identify the completed Euler rings at $d_J,d_L$ by the displacement $u$
from the respective origins and denote this ring by $S$. Let
$\mathfrak a_I$ be the maximal ideal of $S^{W_I}$ and let
$S_k=S/\mathfrak a_I^kS$. These quotients are cofinal with the powers
of the maximal ideal of $S$ by finiteness. Write a subscript $k$ for
reduction at the right mark $d_J+u$ over $S_k$. The weight filtration
above applies to $\mathscr P_k$ itself. On the quotient of weight $\mu$
the left center acts through $[\kappa_J+\mu-u]$. Since $u$ is nilpotent
at this level, the distinct closed characters give relatively prime
primary factors. The norm calculation therefore gives an isomorphism
$q_k:\operatorname{pr}_{[\kappa_L]}\mathscr P_k\xrightarrow{\sim}\mathscr T_k$.
Let $s_k:\mathscr T_k\to\mathscr P_k$ be its inverse followed by the
summand inclusion. The projectors are polynomials in the left central
operators and are uniquely determined by the primary decomposition.
They commute with the right operators and restrict to the projectors
at every lower level. The same assertions follow for $s_k$. These are
also derived reductions since $\mathscr P$ and $\mathscr T$ are locally
free over the right Euler polynomials and the projections split.

On the output flag take the right module dual
$\mathscr B^\vee=\mathcal H\!om_{\mathscr D^{\op}}(\mathscr B,\mathscr D)$
before reduction. Precomposition gives a map of $(\mathscr D,U)$-bimodules
$q_{\mathscr D}^\vee:\mathscr T^\vee\to
\mathscr P^\vee=\mathscr D\otimes E^*$. Here $\mathscr T^\vee$ is the
inverse twist. To see the direction of the adjoint map, the left adjoint
of $M\mapsto\RR\Gamma(X,\mathscr B\otimes_{\mathscr D}M)$ is
$N\mapsto\mathscr B^\vee\dten_U N$ for $\mathscr B=\mathscr P,\mathscr T$.
Indeed the two right modules are locally finite free, so that
$\mathcal H\!om_{\mathscr D}(\mathscr B^\vee,M)
\simeq\mathscr B\otimes_{\mathscr D}M$. Tensor adjunction and global
sections give the claim, and projection to a direct factor is
self-adjoint.

Let $T_\nu$ be tensoring by $\mathscr T$ over $\mathscr D$ and write
$F=F_{JL}$, $G=G_{LJ}$. At input level $k$ the comparison
$T_\nu^{-1}Q_{d_L}T_\nu\simeq L_{d_J}GF\Gamma_{d_J}\to L_{d_J}\Gamma_{d_J}$
is the projection to the generalized output mark $d_J$ of the composite
\[
 \mathscr T^\vee\boxtimes_U^{\LL}\mathscr T_k
 \xrightarrow{\ q_{\mathscr D}^\vee\boxtimes s_k\ }
 \mathscr P^\vee\boxtimes_U^{\LL}\mathscr P_k
 \xrightarrow{\ \mathrm{ev}_E\ }
 \mathscr D\boxtimes_U^{\LL}\mathscr D_k .
\]
Indeed the inverse twist takes output mark $d_L$ to $d_J$. In the
middle term $s_k$ selects the $[\kappa_L]$ summand, and the output
mark selects $[\kappa_J]$ after tensoring with $E^*$. Restricted to
these summands the last arrow gives the counit of $G\dashv F$. It sends
$(P\otimes\phi)\otimes(e\otimes Q)$ to $\phi(e)P\otimes Q$.
The right action of $\xi$ on $P\otimes\phi$ is
$P\lambda_\xi\otimes\phi+P\otimes(\phi\circ\xi)$.
Moving $\xi$ across the tensor gives the same term
$\phi(\xi e)P\otimes Q$ on both sides. The remaining terms agree
by $P\lambda_\xi\otimes Q=P\otimes\lambda_\xi Q$.

The same calculation gives a map of derived tensors with diagonal
descent. Indeed for a right $U$-factor $B$ and a left $U$-factor $A$
compute the balanced tensor by the Chevalley--Eilenberg chains on
$B\boxtimes A$ with action
$\xi\cdot(b\otimes a)=b\otimes\xi a-b\xi\otimes a$.
The two terms involving $\phi(\xi e)$ cancel in this difference even
before passing to coinvariants. Thus evaluation, like the first arrow,
is a chain map acting identically on the exterior powers of $\mathfrak h$.
Both arrows are $H$-equivariant and commute with the outer operators.
For strong descent the infinitesimal diagonal action on the chains
minus the action of the outer operators is the indicated difference
on the coefficients plus the adjoint action on the exterior powers.
This is $d(\xi\wedge-)+\xi\wedge d$ by the chain differential, with
$d(\xi\otimes v)=\xi\cdot v$. Both arrows commute with exterior
multiplication, so they preserve these infinitesimal identifications.

We check the common center on the projected factors. For $b\in S^{W_I}$
and $A=J,L$ let $z_A(b)$ be the element of the completed Harish-Chandra
center at $[\kappa_A]$ whose value at $\kappa_A-u$ is $b(u)$.
It exists since $W_A$ fixes $\kappa_A$ and $S^{W_I}\subset S^{W_A}$.
On $\mathscr T_k$ the input parameter $d_J+u$ becomes
$d_J+u+\nu=d_L+u$. Hence $z_L(b)$ acts there by $b(u)$, including
the nilpotent terms. Since $q_k$ intertwines the left $U$-action,
\[
 z_L(b)s_k(v)=s_k\bigl(b(u)v\bigr)=s_k(v)b(u).
\]
On the output, right multiplication by $z_L(b)$ on the dual means
precomposition by its left action. Thus for a right-linear functional
$\psi$ on the twist,
$(\psi z_L(b))(v)=\psi(vb(u))=\psi(v)b(u)$.
The last factor acts on the output by the Euler center of $\mathscr D$.
Precomposition by $q_{\mathscr D}$ gives the same equality on the
image of $q_{\mathscr D}^\vee$. These identities on the output can
be read modulo each power of $\mathfrak a_I$ there and then passed
to the formal system, since the right modules being dualized are
locally finite free.

In the balanced tensor the two middle actions of $z_L(b)$ are
identified by the relative bar construction of
Lemma~\ref{lem:HC-both-marks}. Hence the input and output actions of
$b$ agree on the selected summands. Evaluation commutes with both
outer actions, and in the target their identification uses $z_J(b)$
by the same lemma. This argument requires no equality of the two
actions on the unprojected middle term. The projectors commute with
transition maps, so the single reduction can be taken at either
endpoint, also in a convolution by Lemma~\ref{lem:HC-both-marks}.

Finally let $\eta,\varepsilon$ be the unit and counit of
$\Lambda=L_{d_J}\dashv\Gamma=\Gamma_{d_J}$ and let
$\eta',\varepsilon'$ be those of $G\dashv F$. The composite adjunction
has counit $\varepsilon\circ\alpha$ for $\alpha=\Lambda\varepsilon'\Gamma$
and unit $(F\eta G)\circ\eta'$. Inserting this unit in the coproduct
and applying $\alpha$ to both factors gives
$(\Lambda\eta\Gamma)\circ\alpha$ by naturality of $\varepsilon'$ and
$(\varepsilon'G)\circ(G\eta')=\id_G$. These identities already hold
for the kernels, since the translation unit and counit use coevaluation
and evaluation on the projected summands. This proves the coalgebra
compatibility required in Lemma~\ref{lem:HC-kernel-transport}.
\end{proof}

\begin{theorem}\label{thm:HC-graded}
Let $H_0$ be connected, reductive and quasi-split over $\R$.
For every $\kappa\in\mathfrak t_H^*$ in the chamber above, with
vanishing simple set $J$ and $t$ as in \eqref{eq:HC-log}, there
is an equivalence and a graded lift
\[
 \mathcal M_{[\kappa]}\simeq\mathcal C_{t,J},\qquad
 \mathcal M_{[\kappa]}^{\rm gr}\simeq
                    (\mathcal D_{t,J}^{\rm gr})^{\rm sh}.
\]
For the nested characters of \eqref{eq:HC-trans} the choices can
be made simultaneously. Under the first equivalences $F_{JL}$
and $G_{LJ}$ are extension and restriction along
\eqref{eq:algebra-tower}. Their graded lifts correspond under
the second equivalences to $f_{JL*}$ and $f_{JL}^!$,
respectively, compatibly for chains of projections.
\end{theorem}
\begin{proof}
Take $I=J$ for a single character. For the whole system use the
preceding choice of $\kappa_I$. By Lemmas~\ref{lem:HC-comonadic}
and~\ref{lem:HC-kernel-transport} the categories on the left
are categories of comodules on $\mathcal C_t$ for the formal
kernels $D_{d_J}$. Lemma~\ref{lem:HC-tilting} and
Proposition~\ref{lem:HC-gauge} identify these coalgebras with the completed
$B_J'$ and the maps in Lemma~\ref{lem:HC-trans} with restriction
of flags. The completed and original kernels have the same
action on $\mathcal C_t$. Indeed on an input with specified quotient
action the balanced tensor uses the derived reduction at that mark.
For the completed system this is the pro-isomorphism in
Lemma~\ref{lem:HC-finite-maps}. For the original kernel it is
the balanced pairing $\mathcal B$ constructed before
Lemma~\ref{lem:HC-kernel-transport} and associativity of derived
extension of scalars. The two reductions
agree by definition of completion. These identifications commute
with restriction of scalars between finite levels. The mapping
comparison of Lemma~\ref{lem:HC-finite-maps} and
Corollary~\ref{cor:HC-supported-action} therefore give naturality for all
derived maps between the compact generators, and continuity gives
the claim on $\mathcal C_t$. The calculation applies to the whole
adjunction diagram, so we can use the original kernels for the
coaction maps as well.

For clarity, the left adjoint of the comonad acts by the monad
in \eqref{eq:algebra-tower}. In the notation of
Lemma~\ref{lem:even-incidence} the comonad uses
$p_J^*\dashv p_{J*}$. Using $p_J^*\simeq p_J^!$ and the other
adjunction $p_{J*}\dashv p_J^!$, the mate of diagonal restriction
is the unit into $p_J^!p_{J*}$ and the mate of inserting a
refinement integrates that refinement by the trace. For
$p_L=r p_J$, the mate of restricting to a common $J$-flag
inserts $\id\to r^!r_*$ between $p_J^!$ and $p_{J*}$.
These are the stated adjunctions of finite kernels, so the
identities hold on their module categories as well. Taking
mates changes $M\to B_J'M$ into an action $B_J'M\to M$ for
this monad and carries the coaction identities to the action
identities in every degree of the bar diagrams. We obtain exactly
$\mathcal C_{t,J}$.

By Lemma~\ref{lem:HC-trans} the localization of $G_{LJ}N$
is the localization of $N$ with coaction composed with the
map from the larger coalgebra to the smaller one. After taking
mates this is restriction. Its left adjoint is extension of
scalars, which therefore identifies $F_{JL}$. Now transport
the graded lifts of Theorem~\ref{thm:graded} across the
ungraded comparisons. That theorem identifies the functors
and their composites on the graded categories. This proves
the assertions, including the regular case where the coalgebra
is the unit.
\end{proof}

\section{Prescribed central characters and Levi frames}\label{sec:strict}

We have so far allowed the center to act with a generalized
character. We now prescribe its action. This changes the flag
space on the parameter side. Over a partial flag we must keep a
frame for the entire Levi quotient, including its derived group.

For $J$ as in \eqref{eq:abv-J} let $N_J$ be the unipotent radical
of $P_J$ and $L_J=P_J/N_J$, identified with the standard Levi.
Let $\mathcal Y_{t,J}$ be the partial flag stack in \eqref{eq:abv-J}.
Since $t$ is central in $L_J$, we have
$M_t\cap P_J=L_J\ltimes(M_t\cap N_J)$. Let
\begin{equation}\label{eq:levi-frame}
   q_J:\widetilde{\mathcal Y}_{t,J}
   =\coprod_{\substack{s^2=t\\\mathrm{mod}\ M_t}}
       [\,Z_G(s)\backslash M_t/(M_t\cap N_J)\,]
                       \longrightarrow\mathcal Y_{t,J}
\end{equation}
be the resulting principal $L_J$-bundle. When $J=\varnothing$ each component of this map
is the Cartan torsor of the corresponding full flag. Let $\mathcal V_{t,J}$ be the
localizing subcategory of sheaves on $\widetilde{\mathcal Y}_{t,J}$
generated by $q_J^*\mathcal D_{t,J}$. We will characterize it
on the individual fibers below.

On the real group side let
\[
 \mathcal M^0_{[\kappa]}=
   \bigoplus_{\xi\in\Theta}\big((U/U\ker[\kappa])\text{-}\Mod\big)^{K_\xi}.
\]
Here $[\kappa]:Z(U)\to\C$ is the central character and equivariance
is strong and derived as in Theorem~\ref{thm:HC-graded}.
Let $R_{t,J}=(\widehat R_t)^{W_J}$, with residue field $\C$
at $t$. We first identify the scalar action before passing to
the residue field.

\begin{theorem}\label{thm:Kostant-free}
For a reductive Lie algebra over $\C$ the universal enveloping
algebra is free over its center.
\end{theorem}
\begin{proof}
\cite[Theorem~3.2]{BL96}.
\end{proof}

\begin{proposition}\label{prop:HC-central-linearity}
For $\kappa,J,t$ as in Theorem~\ref{thm:HC-graded}, identify the
completed Harish-Chandra center at $[\kappa]$ with $R_{t,J}$ by
the two maps on formal displacements $x$ from $d=-\kappa-\rho_H$,
\[
   x\longmapsto[\kappa-x],\qquad x\longmapsto t\exp(2\pi i x).
\]
Then the ungraded equivalence
$\mathcal M_{[\kappa]}\simeq\mathcal C_{t,J}$ is $R_{t,J}$-linear.
For the nested characters of \eqref{eq:HC-trans} with $J\subset L$,
restrict scalars on the $J$-side along $R_{t,L}\hookrightarrow R_{t,J}$.
The comparison of translation and its adjoint is $R_{t,L}$-linear,
including the units, counits, maps of coalgebras and their mates.
These comparisons are compatible for chains.
\end{proposition}
\begin{proof}
The first map identifies the completed center with $S_d^{W_J}$ by
Lemma~\ref{lem:HC-comonadic}. Indeed $-(d+x)-\rho_H=\kappa-x$.
The second map identifies the formal Cartans $W_J$-equivariantly
since $W_J$ fixes $t$. By Theorem~\ref{thm:extended-localization}
the localization adjunction is linear for the first map. The two
pullbacks of a central element on the Weyl kernel agree by balancing
over $U$. The relative bar construction in
Lemma~\ref{lem:HC-both-marks} identifies these actions also at the
level of complexes. By Lemmas~\ref{lem:HC-coefficients}
and~\ref{lem:HC-kernel-transport} they give the same invariant series
at the two marks of the Betti kernel, compatibly with every central
reduction and with the adjunction maps.

For $J\subset L$ the lowest weight quotient changes $d_J+x$ to
$d_L+x$. Thus a series $b\in R_{t,L}$ pulls back to the same
function of $x$ on both sides. On the projected input and the dual
output this equality is the calculation with $z_J(b)$ and $z_L(b)$
in Lemma~\ref{lem:HC-trans}, taking $L$ as the largest set for this
pair. In particular the counit inducing the coalgebra map respects
the common action. The restriction maps of Proposition~\ref{lem:HC-gauge}
retain the two endpoint marks. The coproduct inserts a mark and the
counit identifies two marks, so these operations also preserve the
series by Lemma~\ref{lem:HC-chain}. Taking mates composes with the
units and counits of the two parabolic adjunctions. On the incidence
these use diagonal restriction, pullback and trace over refinements
of a common partial flag. The invariant series comes from that
partial flag and commutes with trace by the projection formula.
This gives the endpoint action on the free module in
Lemma~\ref{lem:singular-algebra}. For a longer chain all inclusions
are restrictions of the same invariant series from its largest set.

We check coherence before acting on arbitrary modules. The mapping
complexes between the products of averaging kernels used here are
concentrated in degree zero by Lemma~\ref{lem:HC-chain} and its proof.
Inserting tensor powers over $\C$ of an ordinary scalar ring in the
source gives products of these mapping complexes, still concentrated
in degree zero. Consequently the equalities for the actions on these
kernels specify compatible maps on the full adjunction diagrams.
The comparison of actions on supported inputs in
Theorem~\ref{thm:HC-graded} uses the same reductions and the same
balanced products, so it carries these diagrams to the monad actions.

Explicitly, for $M\in\mathcal C_{t,J}$ with underlying object $M'$
in $\mathcal C_t$, its free bar resolution has underlying terms
$\Xi_J^{\star(n+1)}M'$ in simplicial degree $n$. All terms remain
supported at $t$. The scalar comparison commutes with multiplication
and unit by the kernel calculation, and with the last action face
by naturality of the endpoint scalar on $M'$. The augmentation
realizes to $M$, since after forgetting the action the unit gives
an extra degeneracy. The comparison therefore holds on all modules,
including their maps. Extension to a larger parabolic uses the same
resolution with the outer free functor replaced by the larger one.
Restriction uses the algebra map, and the unit and counit are induced
by this map and the action. Finally every complex of scalars is a
realization of free modules over the scalar ring by its own bar
resolution. Since the actions and equivalences preserve colimits,
the comparison on free scalars and their multiplication gives the
claimed linearity over the entire scalar module category.
\end{proof}

Define
\[
   \mathcal C^0_{t,J}
      =\mathcal C_{t,J}\otimes_{\Mod(R_{t,J})}\Mod(\C).
\]
Thus the prescribed action includes the data of the scalar
structure. Requiring only that the maximal ideal kill each
cohomology module would forget these data.

\begin{lemma}\label{lem:prescribed-HC}
For $t$ and $J$ associated with $\kappa$ as in
Theorem~\ref{thm:HC-graded} there are equivalences
\[
  \mathcal M^0_{[\kappa]}
       \simeq\mathcal C^0_{t,J}
       \simeq \Mod(B_{t,J}\dten_{R_{t,J}}\C).
\]
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:HC-central-linearity} and take
residue-field modules for the identified central actions. For a category
linear over a commutative algebra $A$, extension along $A\to k$
is the category of modules in it for the algebra object $k$ of
$\Mod(A)$. This follows by resolving such modules by the free
module functor and its bar construction. In this description the
operation on the representation side can be made before
equivariance. A module action in a limit is a compatible family
of actions
on the descent diagram. The result at the underlying algebra
is $U\dten_{Z(U)}\C_{[\kappa]}$. Indeed its modules already have
the specified support, and the scalar algebra in the supported
category is the same whether formed over the center or its
completion, by flat completion and the unchanged residue field.
Theorem~\ref{thm:Kostant-free} applies to $\mathfrak h$ and
identifies this derived algebra with the displayed ordinary
central quotient. On the other side, by
Lemma~\ref{lem:singular-algebra}, the same module construction
gives modules over $B_{t,J}\dten_{R_{t,J}}\C$. Restriction to
$B_{t,J}$ already has the required torsion, since the ideal of
the central orbit acts through the residue map. This proves
the two equivalences.
\end{proof}

For the full flag one can also read $\mathcal C^0_{t,\varnothing}$
directly on the real flag variety. Let $\mathscr L_t^{\rm B}$ be
the multiplicative rank-one local system on the compact frame
torus $T_H^c$ with character $t$ on $\pi_1(T_H^c)=X_*(T_H)$.
Normalize its multiplicative structure at the identity. We denote
by $\Shv_t(H_\xi(\R)\backslash H/B_H)$ the category with the
following twist. On a chart with section $s_i$ of the compact
enhancement take sheaves on the chart, and for
$s_j=a_{ij}\cdot s_i$ require
\[
                D_j\simeq a_{ij}^*\mathscr L_t^{\rm B}\otimes D_i .
\]
Use the multiplicative isomorphisms on all intersections and
the same descent on the real action nerve. Here the action is
$h\cdot y=yh^{-1}$ as in Section~\ref{sec:real}.

\begin{lemma}\label{lem:parameter-constant}
Let $p:Y\times I\to Y$ be the projection from the product of a smooth
manifold with an open box. For an arbitrary complex of sheaves $D$ on the
product the following conditions are equivalent.
\begin{enumerate}
\item Every covector in the singular support of $D$ has zero $I$-component.
\item The counit $p^*p_*D\to D$ is an isomorphism.
\end{enumerate}
If $Y$ has a finite filtration by locally closed strata, the second
condition holds whenever it holds for the ordinary restrictions to all
the strata times $I$.
\end{lemma}

\begin{proof}
\cite[Lemma~2.3]{DY26a}.
\end{proof}

\begin{lemma}\label{lem:strict-betti}
For any $t\in T$ one has
\[
 \mathcal C^0_{t,\varnothing}\simeq
     \mathcal A^{\rm ord}\otimes_{\Mod(R)}\Mod(\C_t)
      \simeq\bigoplus_{\xi\in\Theta}
             \Shv_t(H_\xi(\R)\backslash H/B_H).
\]
\end{lemma}
\begin{proof}
Restriction of scalars on $\C_t$-modules lands in the supported
subcategory, and flat completion at $t$ preserves the residue
map. This proves the first equivalence. For the second, over a
trivializing chart the sheaves in question are locally constant
in the frame direction, with the chart as parameter. They are
sheaves of $R$-modules on the chart. In fact pullback to the
universal cover of the torus gives a sheaf from the base by
Lemma~\ref{lem:parameter-constant}, and descent is an action
of its deck lattice. This also applies on the real group nerve
and with the orbit stratification, by the same product calculation.
Formation of residue-field modules commutes with descent by the
description of an action on a limit. On a chart it leaves a
complex of sheaves of vector spaces with the specified character
on the deck lattice. Its restriction to another section is
obtained by transport to $a_{ij}$ in that local system. Hence the
transition is tensoring by $a_{ij}^*\mathscr L_t^{\rm B}$. The
inversion in the definition of the frame action gives the same
loop as the action of $e^\lambda$ in Section~\ref{sec:real}.
The multiplication of deck translations gives exactly the
required coherence on multiple intersections.
\end{proof}

We next determine the scalar ring on the ordinary Ext algebra.
This requires more than the equality of the two support conditions
in Lemma~\ref{lem:two-topologies}. Let
\[
        \mathsf S_T=H^\bullet(BT)=\operatorname{Sym}(\mathfrak t^*),
        \qquad \mathsf S_J=H^\bullet(BL_J)=\mathsf S_T^{W_J}.
\]
Here a character gives the first Chern class of its associated
line. Internal degree is half the cohomological degree. We write
$\mathsf S_J^{\rm fl}$ for the same algebra in cohomological
degree zero and $\widehat{\mathsf S}_J$ for its completion at
the ideal of positive degrees. The maps to $E_J$ are given by
the classifying map of \eqref{eq:levi-frame}.

\begin{lemma}\label{lem:Levi-cohomology}
Restriction to $T$ gives the displayed description of $\mathsf S_J$.
It is a polynomial ring, and for $J\subset L$ the pullback from
$\mathsf S_L$ along $f_{JL}$ factors through
$\mathsf S_L\subset\mathsf S_J$. The dg algebras
$\REnd(L_{t,J})$ and maps of Lemma~\ref{lem:graded-Ext} are
simultaneously formal with these cochain actions. For each $J$
the algebra $E_J$ is finite over $\mathsf S_J$.
\end{lemma}
\begin{proof}
Use a maximal compact subgroup of $L_J$ with compact torus $T^c$.
The map from the classifying space of the normalizer of $T^c$
to $BL_J$ has fiber the compact flag manifold divided by the
free right action of $W_J$. The flag manifold has only even
cohomology by its cell decomposition and Euler characteristic
$|W_J|$. By transfer the quotient has only even cohomology and
Euler characteristic one. Being connected, it has just the
cohomology of a point. The fibration therefore computes
$H^\bullet(BL_J)$ as the normalizer cohomology. The latter is
$\mathsf S_T^{W_J}$ by the finite quotient sequence and averaging.
Polynomiality follows from the reflection theorem, since $W_J$
acts by its reflection representation and a trivial summand.
A refinement of a partial flag gives a reduction of the larger
Levi torsor to the parabolic with Levi $L_J$ inside $L_L$.
The intervening unipotent radical is contractible. The two
classifying maps thus identify the scalar map with restriction
of invariants.

For relative formality, add the cochains of these classifying
stacks to the diagram in Lemma~\ref{lem:graded-Ext}. The maps
through parabolics can be kept as a diagram of actual group
homomorphisms, with the projection to the Levi giving a cochain
equivalence. On a chain of refinements the maps all come from
the same reduced torsor. Restriction to $BT$ is an injection
of mixed Hodge structures, and the classes of $BT$ are pure
of weight equal to degree by approximation by products of
projective spaces. Thus the same weight truncations apply to
the enlarged diagram, including the actions and the augmentations
given by trivial torsors. Finally the bundle $\mathcal V$ of
Lemma~\ref{lem:frame-compact} is induced from the
$M_t\cap P_J$-torsor of the partial flag by the given faithful
representation. Its Chern classes therefore factor through
$\mathsf S_J$ since the radical of this parabolic in $M_t$
is contractible. Finiteness over $S$ from
Lemma~\ref{lem:graded-Ext} implies finiteness over $\mathsf S_J$.
\end{proof}

\begin{lemma}\label{lem:central-coordinate}
There are compatible augmented algebra isomorphisms
\[
          R_{t,J}\simeq\widehat{\mathsf S}_J
\]
under which \eqref{eq:recovered-degrees} identifies $B_{t,J}$
with $E_J^{\rm fl}\otimes_{\mathsf S_J^{\rm fl}}\widehat{\mathsf S}_J$
as algebras over these rings. The identifications for $J\subset L$
respect the inclusions of completed scalar rings and the maps
$B_{t,J}\to B_{t,L}$.
\end{lemma}
\begin{proof}
We recover each subring by two tests on the same kernel. First
use the identity kernel of the full flag comparison, projected
to the mark $t$ at both ends. Before completion the ordinary
endomorphisms of the real identity kernel are $R$, by its
regular local system. On the symmetric flag side the diagonal
is the stack $B(M_t\cap B)$. Its ordinary equivariant Ext ring
on the diagonal unit is $\mathsf S_T$, since closed direct image
is fully faithful and the unipotent radical is contractible.
Thus \eqref{eq:finite-series} on the identity kernel gives
an isomorphism
\[
                 \widehat R_t\simeq\widehat{\mathsf S}_T .
\]
It carries the maximal ideal to the maximal ideal because both
rings are local. This argument uses the completed maps on the
unit, before reducing to the residue field.

In either ring consider the elements whose two actions, on the
input and output of $\Xi_J$ at $t,t$, agree. On the real side
these elements include the $W_J$-invariants by
Lemma~\ref{lem:singular-algebra}. For the converse use the
ordinary kernel $C_J$ of Lemma~\ref{lem:even-incidence}. On
a regular semisimple element of the Cartan the refinements of
a common partial flag include every pair of relative position
$w\in W_J$. Evaluation on that graph takes the two actions to
$f$ and $w(f)$. The test is valid over the fraction field
of $\widehat R_t$ since its universal point is regular semisimple
and $w$ fixes the center $t$ of the completion. Equality of
the maps implies $f=w(f)$ in this field, hence in $\widehat R_t$.
Indeed on this graph $C_J$ is the structure line, and the
two scalar maps are the restrictions of the two functions.
This test is defined on the completed ordinary endomorphisms
by extending the output scalars, using the finite module of
maps and the mark projector. The equalizer is exactly $R_{t,J}$.

On the other side the kernel is the shifted constant kernel on
the pairs with a common partial flag by
Theorem~\ref{thm:local-actions} and Lemma~\ref{lem:t-summand}.
Both actions of $\mathsf S_J$ are pulled back from that flag.
Conversely restrict to the pair of flags $B,wB$ with the action
of their common torus $T$, for $w\in W_J$. The two Chern class
maps on $BT$ differ by $w$, and the kernel restricts to a
shifted line. Equality forces invariance, degree by degree in
the product of \eqref{eq:finite-series}. The equalizer is
$\widehat{\mathsf S}_T^{W_J}=\widehat{\mathsf S}_J$, since the
finite graded extension has cofinal positive-degree filtrations
and taking invariants is exact. The comparison respects both
endpoint operations, so identifies these equalizers simultaneously.

It remains to identify their actions on the module colors.
For an invariant series act at a full flag before applying
$\Xi_J$, or on the output after applying it. The equalizer
calculation makes these the same map. In the adjunction
$\RHom(L_t,f_J^!f_{J*}L_t)\simeq\REnd(f_{J*}L_t)$ the corresponding
operation is cup product with the class from $BL_J$ on the
partial flag, by the projection formula. Thus the central actions
match in \eqref{eq:recovered-degrees}. Finiteness from
Lemma~\ref{lem:Levi-cohomology} identifies the product there
with the stated completion by the degree bounds of
Lemma~\ref{lem:two-topologies}. The refinement calculation and
the direct image assertion of Proposition~\ref{prop:recovered-degrees}
give compatibility for all $J\subset L$.
\end{proof}

\subsection{Duality with a Levi frame}

We call a complex of local systems on a connected complex reductive
group $L$ unipotent if it belongs to the localizing subcategory
generated by the constant sheaf. For bounded local systems with
finite-dimensional stalks this amounts to the usual unipotence of
monodromy. In fact a unipotent representation of the finitely
generated abelian group $\pi_1(L)$ admits a finite filtration by
trivial representations. Apply the Postnikov filtration in one
direction. In the other, inverting any loop minus the identity
on the underlying monodromy complex kills the constant generator
and hence its localizing subcategory. For unbounded complexes
we keep the definition by generation.

\begin{lemma}\label{lem:Levi-torsor}
Let $q:Y\to X$ be a principal $L$-bundle on one of the flag stacks
$\mathcal Y_{t,J}$, for $L$ a connected complex reductive group.
Consider sheaves locally constant over the inverse images of the
flag orbits. The localizing subcategory generated by pullbacks
from $X$ consists exactly of the sheaves with unipotent restriction
to every geometric $L$-fiber. If $A$ is a bounded constructible
complex on $X$ with finite-dimensional stalks, then $q^*A$ is
compact in this subcategory whenever $A$ is compact on $X$.
For arbitrary such $A$ there is an equivalence of dg algebras
\begin{equation}\label{eq:Levi-base}
 \REnd_Y(q^*A)\simeq
             \REnd_X(A)\dten_{C^\bullet(BL)}\C .
\end{equation}
\end{lemma}
\begin{proof}
We first compute direct image. On a trivialization it is cohomology
of the group with the given local system as coefficients. In
particular it commutes with sums and base change on these objects.
Here are details when the coefficients are unbounded. Retract
$L$ onto its maximal compact subgroup using polar decomposition.
In the contractible factor use Lemma~\ref{lem:parameter-constant}
on the orbit filtration. On the compact subgroup take a finite
good cover by sufficiently small balls. Sections along the fiber
are computed by finite cochains of the intersections, using the
same product lemma on balls. Thus base change on the base chart
and direct sums commute with the calculation. These identifications
descend on the group nerve. The projection formula for a coefficient
from the base follows by the same calculation. Adjunction gives
the compactness assertion for a compact $A$.

Pullbacks have constant restriction on each fiber. Conversely let
$D$ satisfy the unipotence condition. The cone of the counit
$q^*q_*D\to D$ also satisfies it. Iterate this cone construction starting at $D_0=D$,
so that $D_{i+1}=\cone(q^*q_*D_i\to D_i)$. Applying $q_*$ makes every
transition zero by the triangle identity. The colimit still has
unipotent fibers and its direct image vanishes. On a geometric
fiber, maps from the constant sheaf to that colimit vanish since
they compute precisely its fiber cohomology. The constant sheaf
detects zero in its own localizing subcategory, so all these
restrictions vanish. The colimit is zero. The fibers of the maps
from $D$ to the successive cones belong to the subcategory generated
by pullbacks, which proves the reverse inclusion.

For the algebra calculation let $p:\mathrm{pt}\to BL$ be the
universal torsor and $C_L=C^\bullet(BL)$. The algebra $p_*\C$
is bounded with finite-dimensional stalks, since $L$ has finite
cell type. Its cohomology sheaves are constant, since
$\pi_1(BL)=\pi_0(L)=1$. Thus $p_*\C$ lies in the thick subcategory
generated by the constant sheaf on $BL$. On this subcategory the
evaluation map
\[
      \C_{BL}\dten_{C_L}\RR\Gamma(BL,D)\longrightarrow D
\]
is an equivalence for the constant sheaf and hence throughout
this subcategory, since both sides preserve finite cones and retracts. Applied to the algebra
$p_*\C$ it is a map of algebras by cup product and adjunction.
The global sections are $\C$ with the augmentation action. In
particular $\C$ is perfect over $C_L$. Pull back the formula
along $X\to BL$ to obtain $q_*\C=\C_X\dten_{C_L}\C$ with its
multiplication. By the projection formula and adjunction,
\[
   \REnd_Y(q^*A)
     \simeq\RHom_X(A,A\dten_{C_L}\C)
     \simeq\REnd_X(A)\dten_{C_L}\C .
\]
The last step uses a finite cell presentation up to retracts of
$\C$ over $C_L$, so requires no compactness of $A$. Composition
uses the product of $q_*\C$, giving \eqref{eq:Levi-base}.
The construction is natural for pullback squares of torsors
and proper direct image on the base, by the projection formula.
\end{proof}

\begin{lemma}\label{lem:framed-generator}
For the torsor \eqref{eq:levi-frame} the object $q_J^*L_{t,J}$
is a compact generator of $\mathcal V_{t,J}$. The same assertion
holds for the pullback of any Levi frame $q_L$ to
$\mathcal Y_{t,J}$ along $f_{JL}$, with $J\subset L$.
\end{lemma}
\begin{proof}
Write $q$ for either torsor. The object $\mathsf K L_{t,J}$
of Lemma~\ref{lem:frame-compact} is built by finite cones from
$L_{t,J}$ and generates $\mathcal D_{t,J}$, so $q^* L_{t,J}$
generates the indicated subcategory. The pullback
$q^*\mathsf K L_{t,J}$ is compact there by
Lemma~\ref{lem:Levi-torsor}. Each Chern class used in
$\mathsf K$ is pulled back from the classifying space of
the Levi being framed, by the parabolic reduction in
Lemma~\ref{lem:Levi-cohomology}. The frame trivializes that
torsor. Hence each positive class is zero after pullback and
the fiber of its action splits as a sum of two shifts, one
the original object. Taking the successive retracts shows
that $q^*L_{t,J}$ is compact.
\end{proof}

Let the two graded dg algebras be
\begin{equation}\label{eq:framed-algebras}
        A_J^{\rm fl}=E_J^{\rm fl}\dten_{\mathsf S_J^{\rm fl}}\C,
        \qquad
        A_J^{\rm co}=E_J^{\rm co}\dten_{\mathsf S_J}\C .
\end{equation}
To compute them, choose homogeneous polynomial generators
$\mathsf S_J=\C[x_1,\ldots,x_r]$ of internal degrees $m_i$.
They form a regular sequence with quotient $\C$. Resolving the
augmentation over each scalar ring gives the dg algebra models
\[
 \begin{aligned}
 A_J^{\rm fl}&\simeq
  \big(E_J^{\rm fl}\otimes\Lambda(\epsilon_1,\ldots,\epsilon_r),
                     \ d\epsilon_i=x_i\big),\\
 A_J^{\rm co}&\simeq
  \big(E_J^{\rm co}\otimes\Lambda(\epsilon_1,\ldots,\epsilon_r),
                     \ d\epsilon_i=x_i\big).
 \end{aligned}
\]
Here $x_i$ on the right denotes its central image. The differential
vanishes on $E_J$ and has bidegree $(1,0)$, with cohomological degree
first and internal degree second.
\begin{center}
\begin{tabular}{ccc}
\toprule
Element & $A_J^{\rm fl}$ & $A_J^{\rm co}$\\
\midrule
$x_i$ & $(0,m_i)$ & $(2m_i,m_i)$\\
$\epsilon_i$ & $(-1,m_i)$ & $(2m_i-1,m_i)$\\
\bottomrule
\end{tabular}
\end{center}
Thus $D_n\mapsto D_n[-2n]$ carries the first differential to the
second. The shifts add under multiplication and are even, so the
Leibniz signs are unchanged. The Koszul terms retain the higher
Tor groups of the reduction. All generators of $H^\bullet(BL_J)$
enter, including those of degree greater than two. The full Levi
frame in \eqref{eq:levi-frame} supplies the augmentation on all
these classes. If $r=0$, both resolutions use the empty exterior
product and the reductions leave the algebras unchanged.

\begin{theorem}\label{thm:strict-framed}
Let $H_0$ be connected, reductive and quasi-split over $\R$,
$t\in T$, and $J$ a subset of the simple roots taking value $1$
on $t$. There are graded lifts with an equivalence
\begin{equation}\label{eq:strict-grading}
           (\mathcal C^0_{t,J})^{\rm gr}
                \simeq (\mathcal V_{t,J}^{\rm gr})^{\rm sh}.
\end{equation}
For $t$ and $J$ arising from $\kappa$ in
Theorem~\ref{thm:HC-graded} the left side is a graded lift of
$\mathcal M^0_{[\kappa]}$. For $J=\varnothing$ it is a graded
lift of the real twisted sheaf category of
Lemma~\ref{lem:strict-betti}. On the right the underlying category
consists of sheaves on the Levi frame bundle locally constant
over each orbit and unipotent on the geometric Levi fibers.
\end{theorem}
\begin{proof}
In the first algebra of \eqref{eq:framed-algebras}, completion of both
factors over $\mathsf S_J^{\rm fl}$ does not change the reduction. Indeed
completion of the polynomial ring is flat and its residue field
is unchanged. Lemma~\ref{lem:central-coordinate} identifies the
completed calculation with $B_{t,J}\dten_{R_{t,J}}\C$.
The module argument of Lemma~\ref{lem:prescribed-HC} thus gives
the required underlying category on the left for every $t,J$.
On the right Lemmas~\ref{lem:framed-generator}
and~\ref{lem:Levi-torsor} compute the category by the endomorphisms
of the compact generator $q_J^*L_{t,J}$. Formula~\eqref{eq:Levi-base}
and the relative formality in Lemma~\ref{lem:Levi-cohomology}
identify those endomorphisms with $A_J^{\rm co}$. In particular
the ordinary tensor product in place of either derived reduction
would have no justification from the preceding argument.

Take the graded module categories of the algebras in
\eqref{eq:framed-algebras}. Their free objects and internal
translates compactly generate, so forgetting the grading has
the required effect by the free-module argument of
Theorem~\ref{thm:graded}. The regrading of the Koszul models above
is monoidal and hence induces \eqref{eq:strict-grading} on their
graded module categories. The two descriptions of the left side are
Lemmas~\ref{lem:prescribed-HC} and~\ref{lem:strict-betti}.
The fiber condition is Lemma~\ref{lem:Levi-torsor}.
\end{proof}

\emph{The singular character of split $\mathrm{SL}_2$.}
Let $H_0=\mathrm{SL}_{2,\R}$, $G=\mathrm{PGL}_2(\C)$ and $\kappa=0$.
Here $\theta=\id$, $\tau^2=1$, $t=1$ and $J=\{\alpha\}$, so $L_J=G$.
Writing $s=g\tau$ reduces $s^2=1$ to $g^2=1$. A nonscalar matrix
representing such a $g$ has two opposite eigenvalues. Its projective
centralizer is the stabilizer of the unordered pair of eigenlines, since
exchanging the lines changes the matrix by a sign. Thus there are two classes, with
centralizers $G$ and $N_T=N_G(T)$. Formula~\eqref{eq:levi-frame} becomes
\[
             \mathrm{pt}\ \sqcup\ N_T\backslash G
                 \longrightarrow BG\ \sqcup\ BN_T .
\]
The point contributes a copy of $\C$ in degree zero. Let $L_+,L_-$ on
$N_T\backslash G$ be the pullbacks of the trivial and
sign systems on $BN_T$ for $W=N_T/T$. Both are constant on each geometric
$G$-fiber, since $G\to N_T\backslash G$ lifts to $T\backslash G$.

We first compute the maps on the framed space directly. Inversion
identifies $T\backslash G$ with $G/T$, the space of ordered pairs of
distinct lines in $\bP^1\simeq S^2$. The deck involution interchanges
the lines. For a pair $(u,v)$ of unit vectors let $n=(u-v)/\|u-v\|$.
Interpolate linearly from $(u,v)$ to $(n,-n)$ and normalize each vector
to length one. The two scalar products with $n$ keep opposite signs,
so the vectors stay distinct. This equivariant deformation retraction
identifies the cover up to homotopy with $S^2\to\mathbb{RP}^2$.
The involution acts trivially on $H^0(S^2)$ and by $-1$ on $H^2(S^2)$.
Taking invariants with the character of $L_i^\vee\otimes L_j$ gives
\[
 \Ext^d(L_i,L_j)=
 \begin{cases}
 \C & i=j,\ d=0,\\
 \C & i\ne j,\ d=2,\\
 0 & \text{otherwise},
 \end{cases}
 \qquad i,j\in\{+,-\}.
\]
Both composites of the degree-two arrows vanish since $\Ext^4=0$.

To read off the internal degrees, let $c$ be the first Chern class of
a generator of $X^*(T)$ and let $V=\C_+\oplus\C_-$ be the sum of the
two characters of $W$. Before framing, descent along $BT\to BN_T$ gives
the endomorphism algebra in cohomology
\[
   \bigl(\C[c]\otimes\End(V)\bigr)^W
     =\begin{pmatrix}
       \C[c^2]&c\,\C[c^2]\\
       c\,\C[c^2]&\C[c^2]
       \end{pmatrix}.
\]
Indeed $W$ acts by $c\mapsto-c$ and by conjugation on matrices.
This algebra is free over $H^\bullet(BG)=\C[c^2]$. By
Lemmas~\ref{lem:Levi-cohomology} and~\ref{lem:Levi-torsor}, framing
reduces this algebra modulo $c^2$ with no higher Tor. Each off-diagonal
entry leaves the line $c\,\C[c^2]/c^3\C[c^2]$.

Here we normalize both systems to degree zero. Indeed their unframed
shifts $[d_i]$ in $L_{1,J}$ exist by Lemma~\ref{lem:all-IC} and have
the same parity by Proposition~\ref{prop:recovered-degrees}, since the
off-diagonal classes have degree two. A degree-$m$ map before these
shifts has bidegree $(m+d_i-d_j,(m+d_i-d_j)/2)$ between the shifted
summands. Shifting summand $i$ by $[-d_i]\langle(d_i-d_+)/2\rangle$
therefore gives bidegree $(m,m/2)$. The two arrows have bidegree
$(2,1)$, which becomes $(0,1)$ under the inverse regrading in
\eqref{eq:strict-grading}. The resulting algebra has two vertices and
arrows $a,b$ in opposite directions with $ab=ba=0$, as in the ordinary
odd weight block of Lemma~\ref{lem:singular-odd-heart}. The vertices
here label summands of a generator. The self-extensions in that lemma
are those of a simple module in the ordinary finite length category.
Agreement of the algebras does not identify its bounded derived category
with the strongly equivariant category of Theorem~\ref{thm:strict-framed}.

Returning to a general mark $t$, for $J\subset L$ let
\[
    p_{LJ}:\widetilde{\mathcal Y}_{t,L}\longrightarrow
             \widetilde{\mathcal Y}_{t,J}
\]
be induced by $M_t\cap N_L\subset M_t\cap N_J$.
For every type $L$ let
\[
 \Pi_L:\Shv(\widetilde{\mathcal Y}_{t,L})\longrightarrow\mathcal V_{t,L}
\]
be right adjoint to the inclusion into all sheaves. It exists by
compact generation of $\mathcal V_{t,L}$ and preservation of colimits
by the inclusion. On any full category of sheaves for a finite
stratification containing $\mathcal V_{t,L}$ we use its restriction.
Indeed the two adjunctions compute the same maps out of every object
of $\mathcal V_{t,L}$. This applies in particular to the finer
stratification pulled back from the $J$-flags.

The following observation keeps track of the direction of translation.
The functor $p_{LJ}^*$ is fully faithful on sheaves from the framed
$J$-flags, because its fiber $(M_t\cap N_J)/(M_t\cap N_L)$ is a
unipotent group and locally the projection is a product with a
contractible space. The unit is an isomorphism by
Lemma~\ref{lem:parameter-constant}. In this statement one can
take all sheaves on the source of pullback. Its image contains
$\mathcal V_{t,L}$ already on restricting to $\mathcal V_{t,J}$,
since
$q_L^*D'=p_{LJ}^*q_J^* f_{JL}^*D'$ for every
$D'\in\mathcal D_{t,L}$. Thus $\Pi_L p_{LJ}^*$ is right adjoint
to the inclusion obtained by identifying $\mathcal V_{t,L}$ with
this subcategory of $\mathcal V_{t,J}$.

Let $F^0_{JL}$ on $\mathcal C^0_{t,J}$ denote translation with
the character prescribed. First restrict the residue module
structure from the $R_{t,J}$-linear category to the
$R_{t,L}$-linear category via $R_{t,L}\subset R_{t,J}$.
Then apply translation to the partial flag over $R_{t,L}$
with residue scalars, using Proposition~\ref{prop:HC-central-linearity}
for the characters in \eqref{eq:HC-trans}. More explicitly the functor on the algebras
of Lemma~\ref{lem:prescribed-HC} is restriction and then extension
for the arrows
\begin{equation}\label{eq:Levi-algebra-span}
 B_{t,J}\dten_{R_{t,J}}\C
    \longleftarrow B_{t,J}\dten_{R_{t,L}}\C
    \longrightarrow B_{t,L}\dten_{R_{t,L}}\C.
\end{equation}
For the characters in \eqref{eq:HC-trans} its underlying functor
on representations is $F_{JL}$ on the given source. Indeed
the displacement $x$ of Proposition~\ref{prop:HC-central-linearity}
is unchanged in passing to the
lowest weight quotient in Lemma~\ref{lem:HC-trans}. The two
functions on infinitesimal characters at that quotient are
evaluated at $[\kappa_J-x]$ and $[\kappa_L-x]$, respectively.
The common central action is exactly restriction along the
inclusion of invariants. In particular
\eqref{eq:Levi-algebra-span} specifies the residue structure
on the output, including for a complex of modules.

\begin{theorem}\label{thm:strict-trans}
Under \eqref{eq:strict-grading} the functor $F^0_{JL}$
has a graded lift corresponding to a graded lift of
$\Pi_L p_{LJ}^*$. These identifications are compatible with
composition for nested subsets. Under
\eqref{eq:strict-grading}, the right adjoints of the graded
functors correspond as functors of the underlying stable categories.
Forgetting the internal grading need not commute with these
right adjoints.
\end{theorem}
\begin{proof}
Use \eqref{eq:framed-algebras} at the two ends. In the middle
use $A_{J|L}^{\rm fl}=E_J^{\rm fl}\dten_{\mathsf S_L^{\rm fl}}\C$
and $A_{J|L}^{\rm co}=E_J^{\rm co}\dten_{\mathsf S_L}\C$,
respectively. By Lemma~\ref{lem:central-coordinate} the first
span computes \eqref{eq:Levi-algebra-span}. For this use also
that $\mathsf S_J$ is finite over $\mathsf S_L$, since it is
contained in $\mathsf S_T$ finite over $\mathsf S_L$.
Completing at either positive ideal gives the same topology.
All the maps on the Ext algebras preserve internal degrees.
Use graded bar resolutions for the reductions and extension
of scalars. The regrading of Theorem~\ref{thm:strict-framed}
intertwines the two spans, since at each simplicial level it
adds the shifts of the tensor factors. We identify the second
span geometrically.

Let $Z_{J|L}=\mathcal Y_{t,J}\times_{\mathcal Y_{t,L}}
\widetilde{\mathcal Y}_{t,L}$, with projections $r$ to
$\mathcal Y_{t,J}$ and $h$ to $\widetilde{\mathcal Y}_{t,L}$.
The map $h$ is proper, and there is a section
\[
      e=(q_J p_{LJ},\id):
           \widetilde{\mathcal Y}_{t,L}\longrightarrow Z_{J|L}.
\]
Let $\Pi_{J|L}$ be the right adjoint to the inclusion of the
subcategory generated by $r^*\mathcal D_{t,J}$ in all sheaves
on $Z_{J|L}$. By Lemmas~\ref{lem:Levi-torsor}
and~\ref{lem:framed-generator} its compact generator $r^*L_{t,J}$
has endomorphism algebra $A_{J|L}^{\rm co}$. For
$D\in\mathcal V_{t,J}$, adjunction gives
\[
 \begin{aligned}
 \RHom(r^*L_{t,J},\Pi_{J|L}e_*p_{LJ}^*D)
     &\simeq\RHom(p_{LJ}^*q_J^*L_{t,J},p_{LJ}^*D)\\
     &\simeq\RHom(q_J^*L_{t,J},D).
 \end{aligned}
\]
The second line uses full faithfulness of $p_{LJ}^*$.
The action on this line is restriction via
$A_{J|L}^{\rm co}\to A_J^{\rm co}$. In fact $e$ chooses the
standard refinement in the specified Levi frame. It trivializes
the reduction to the parabolic in $L_L$ and hence its $L_J$-frame.
Under \eqref{eq:Levi-base} the pullback $e^*$ followed by the
identification for $p_{LJ}^*$ therefore uses precisely the
map of augmentations $\mathsf S_L\to\mathsf S_J\to\C$.
This verifies the left arrow on the module structures.

Proper base change gives $h_*r^*L_{t,J}=q_L^*L_{t,L}$. On
endomorphisms this is the right arrow by
\eqref{eq:Levi-base} and Lemma~\ref{lem:Levi-cohomology}.
The functor $h_*$ preserves sums by proper base change and
the finite cochain calculation on the compact flag fibers.
It therefore acts by extension along that arrow, by the
free-module resolution. For $D'\in\mathcal V_{t,L}$ the
object $h^*D'$ belongs to the subcategory generated by
$r^*\mathcal D_{t,J}$, since $h^*q_L^*=r^*f_{JL}^*$.
Consequently, for every $C$ on $Z_{J|L}$,
\[
  \RHom(D',h_*\Pi_{J|L}C)\simeq
       \RHom(h^*D',C)\simeq\RHom(D',h_*C).
\]
The left target is in $\mathcal V_{t,L}$, so
$h_*\Pi_{J|L}C=\Pi_L h_*C$. Taking $C=e_*p_{LJ}^*D$
and using $he=\id$ gives $\Pi_L p_{LJ}^*D$ as claimed.

For $J\subset L\subset I$ use the notation $A_{J|J}=A_J$
in either grading. The natural multiplication gives
\[
       A_{J|L}\dten_{A_{J|I}} A_{L|I}\simeq A_L
\]
as bimodules. Indeed let $D=\mathsf S_L\dten_{\mathsf S_I}\C$
with the chosen grading on the scalar rings. The augmentation
$D\to\C$ gives
\[
 \begin{aligned}
 A_{J|L}\dten_{A_{J|I}}A_{L|I}
   &\simeq(\C\dten_D A_{J|I})\dten_{A_{J|I}}A_{L|I}\\
   &\simeq\C\dten_D A_{L|I}
    \simeq A_L .
 \end{aligned}
\]
In the first and last steps we used associativity of scalar
extension from $\mathsf S_I$ through $\mathsf S_L$. Tensoring
this identity on the left with a right $A_J$-module restricted
to $A_{J|L}$ gives transitivity of the spans.
Geometrically, the chosen refinements of a frame compose, giving the
adjunctions for the nested fully faithful inclusions with
$p_{IJ}=p_{LJ}p_{IL}$. The two identifications agree since
both use pullback of the same trivialization and composition of
the proper projections on the free modules. Longer chains use the same associativity.
The graded functors are continuous, since they are composites
of restriction and extension of scalars in graded modules.
They therefore have right adjoints on the underlying presentable
stable categories. Transporting the adjunction through the
equivalences in \eqref{eq:strict-grading} identifies these right
adjoints by uniqueness. The comparisons for a chain are the
mates of the forward comparisons, with the order of composition
reversed. This argument takes place entirely on the graded categories.
\end{proof}

\medskip
\noindent\emph{An example concerning right adjoints.}
Write $F=\Pi_Lp_{LJ}^*$, $R=F^R$, and let $R^{\rm gr}$ be the
right adjoint of the graded lift of $F$ on the sheaf side.
Here $R$ is one adjoint further to the right than the projection
functor $F$ itself. Write $U_J,U_L$ for the functors forgetting
the internal grading. We show that
$U_JR^{\rm gr}\to R U_L$ need not be an equivalence.

Take $k=\C$, $H_0=\mathrm{GL}_{2,\R}$, $G=\mathrm{GL}_2(\C)$,
$J=\varnothing$, $L=\{\alpha\}$, $\kappa_L=0$ and $\kappa_J=\alpha$.
Thus $\theta=1$ and $t=\tau^2=-I$. On the component indexed by
$s=\operatorname{diag}(1,-1)\tau$ we have $s^2=t$, $M_t=G$ and
$Z_G(s)=T$. The unframed stacks on this component are
$[T\backslash G/B]$ and $BT$. The framed projection is
\[
 p=p_{LJ}: T\backslash G\longrightarrow T\backslash G/N .
\]
Let $\delta$ be the constant sheaf on the closed point
$T\backslash B/N$ extended by zero and placed in degree zero.
It is the pullback of a shifted closed-orbit intersection complex.
By Lemmas~\ref{lem:all-IC} and~\ref{lem:framed-generator} it is
a retract of a shift of a compact generator. The projector before
pullback belongs to $\Ext^0$ of the unframed generator, hence has
internal degree zero. Its image after scalar extension gives a
graded lift $\widetilde\delta$ which is a retract of a shifted free
module in \eqref{eq:framed-algebras}.

On the target component the only simple perverse sheaf before
framing is a shift of the constant sheaf on $BT$. The unframed
generator is a finite sum of shifts of this simple by the
semisimple decomposition of the words. Thus after framing the
constant sheaf $1$ is a compact generator. We use the homogeneous
projector onto one such summand. Its internal shifts generate the
graded category, since forgetting the grading is conservative
and maps from this summand detect all weights. By
\eqref{eq:Levi-base} and Lemma~\ref{lem:Levi-cohomology} its
graded endomorphism algebra is
\[
 A=k[x_1,x_2]\dten_{k[x_1+x_2,x_1x_2]}k
   \simeq k[a]/(a^2),\qquad |a|=(2,1).
\]
Here $a$ is the image of $x_1$ and degrees are cohomological and
internal, in that order. The polynomial ring is free over the
symmetric polynomials with basis $1,x_1$.
The adjunction defining $\Pi_L$ gives
\[
 \RHom(1,F\delta)\simeq R\Gamma(T\backslash G,p^*\delta)
 \simeq R\Gamma(T\backslash B,k)\simeq k,
\]
since $T\backslash B\simeq\bA^1$ is closed in $T\backslash G$.
This uses ordinary cohomology. Shift the internal grading of
$\widetilde\delta$ so that the sole cohomology group of its image
has weight zero.

In the model of graded right $A$-modules this image is the
augmentation module $k$. Indeed, a semi-free resolution of $k$ is
\[
 P=\bigoplus_{n\geq 0}e_n A,\qquad
 |e_n|=(n,n),\qquad d e_0=0,\qquad d e_n=e_{n-1}a\quad(n>0).
\]
Each $e_n$ for $n>0$ pairs with $e_{n-1}a$.
For a module $X$ with the cohomology just computed, choose a
cycle $g_0$ representing its generator and solve
$d g_n=g_{n-1}a$ successively in weight $n$. The right side is
closed since $a^2=0$, and $H^{n+1}(X)=0$. This gives a
quasi-isomorphism $P\to X$.

Take $W=\bigoplus_{j\geq 0}k[-j]$, all in internal weight zero.
The differential on the complex of maps from $P$ to $W$ vanishes.
For each fixed internal shift at most one $e_j$ can have a nonzero
image under a map of cohomological degree zero. Without the grading
one can choose the images of all $e_j$ independently. Since
$\widetilde\delta$ is a retract of a shifted graded free module,
maps out of $\delta$ into a forgotten object are the direct sum
over internal shifts of the graded maps. The two adjunctions give
\[
 \begin{aligned}
 \Hom^0(\delta,U_JR^{\rm gr}W)
 &\simeq\bigoplus_{r\in\Z}\Hom^0_{{\rm gr}\text{-}A}
      (k,W\langle r\rangle)
 \simeq\bigoplus_{j\geq 0} k,\\
 \Hom^0(\delta,R U_L W)
 &\simeq \Hom^0_A(k,U_L W)
 \simeq\prod_{j\geq 0} k .
 \end{aligned}
\]
The comparison includes the finitely supported sequences into all
sequences. Even an abstract isomorphism of these vector spaces is
impossible, since the sequences $(1,c,c^2,\ldots)$ for $c\in\C$
are linearly independent by the Vandermonde determinant.
This also shows that $F\delta$ is not compact, so $R$ does not
preserve arbitrary coproducts. On the other side of the shear the
same calculation uses $|a|=(0,1)$, $|e_n|=(-n,n)$ and
$W=\bigoplus_{j\geq 0}k[j]$.

\subsection{A comparison of the two specializations}\label{sec:specializations}

The equivalences for prescribed central characters have now been proved.
We use the full flag case to compare scalar extension with the geometric
fiber functor. Write $V=V_G$, $V_t=V\dprod_T\{t\}$ and
$j_t:V_t\to V$. Write $\Tcal(V)_{\C_t}$ for scalar extension of
$\Tcal(V)$ over $R$ to $\C_t$, and $J_{\C_t}$ for its functor to
$\Tcal(V_t)$ induced by pullback. Let
$B_t^{\rm der}=\C_t\dten_R\C_t$. In the category of
$B_t^{\rm der}$-modules the truncation of the free module in
degrees $[-1,0]$ has connecting map
$\C_t\to(\mathfrak n_t/\mathfrak n_t^2)[2]$. The module
structure is essential, since the map becomes zero after
forgetting to vector spaces. Pair the arrow with $v\in T_tT$
and let it act by the correspondence $V_t\dprod_V V_t$ as in
\cite[Lemma~11.4]{DY26a}. Multiplying this operation by $u^{-1}$
gives a degree-zero operator $d_v$.

For a square root $s$ let $K_s=Z_G(s)$, $F_t=M_t/(B\cap M_t)$,
$X_s=[F_t/K_s]$, and let $q_s:Y_s\to X_s$ be its component of
\eqref{eq:levi-frame}. In the category $\Dcal_T^{\rm w}(Y_s)$ of
weakly $T$-equivariant right $D$-modules the torus acts algebraically
and the differential operators transform under translation of the
frame. Identify $T_tT$ with $\Lie T$ by translation. The vertical
Euler operators $E_v$ measure the difference of the infinitesimal
and differential actions. The label $\mathrm{triv}$ requires the
element $(t,t^{-1})$ of $K_s\times T$ fixing the framed presentation
to act trivially. For any degree-zero operator $a$ on an object $D$,
write $D[a^{-1}]$ for the colimit of the sequence of copies of $D$
with transition $a$.

\begin{theorem}\label{thm:framed-fiber}
The equivalence in families after scalar extension to $\C_t$ identifies
$(\mathcal A^{\rm ord}\otimes_{\Mod(R)}\Mod(\C_t))_\per$
with $\Tcal(V)_{\C_t}$. There is an equivalence
\[
 \Tcal(V_t)\simeq
 \bigoplus_{s^2=t\ {\rm mod}\ M_t}
       \big(\Dcal_T^{\rm w}(Y_s)_{\mathrm{triv}}\big)_\per .
\]
The functor $J_{\C_t}$ is fully faithful. Its image is characterized
on the left by zero telescopes for all $d_v$ and on the right by zero
telescopes for all $E_v$.
\end{theorem}

\begin{proof}
\cite[Theorems~11.2, 11.5 and~11.13]{DY26a}.
\end{proof}

\begin{lemma}\label{lem:weak-zero}
On the weak side the zero telescope condition for the Euler operators
cuts out the localizing category generated by smooth inverse images
from $X_s$. On a $K_s$-orbit of position $z$ the stabilizer maps onto
$A_z=T^{z\theta}$ with connected unipotent kernel, and $t\in A_z^\circ$.
Extraordinary restriction to the orbits is jointly conservative and
commutes with $E_v$. On the factor of inverse stabilizer character
$\nu\in X^*(A_z)$, before imposing the condition on the turn,
$E_v$ acts by $d\nu(v)$ for $v\in\Lie A_z$.
\end{lemma}

\begin{proof}
\cite[Lemmas~11.11 and~11.14--11.16]{DY26a}.
\end{proof}

\begin{corollary}\label{cor:two-specializations}
For a full flag the category underlying the right side of
Theorem~\ref{thm:strict-framed} has periodization
\[
  (\mathcal V_{t,\varnothing})_\per
       \simeq \{D\in\Tcal(V_t):D[d_v^{-1}]=0
                                    \text{ for all }v\in T_tT\}.
\]
Under this equivalence a pullback from $\mathcal Y_t$ corresponds
to its smooth inverse image with weak frame linearization, up to
the smooth shift. In particular the diagram of categories
\[
  \left(\bigoplus_{\xi\in\Theta}
      \Shv_t(H_\xi(\R)\backslash H/B_H)\right)_\per
       \simeq \Tcal(V)_{\C_t}
       \xrightarrow{\,J_{\C_t}\,}\Tcal(V_t)
\]
has essential image the periodized category on unipotent Cartan
frames.
\end{corollary}
\begin{proof}
We compare the two descriptions of the same full subcategory.
The argument uses the joint vanishing of the telescopes and does
not require an equality of individual operators $d_v$ and $E_v$.
Use the right $D$-modules of Theorem~\ref{thm:framed-fiber}.
First omit the character projection and impose the telescope
test on the $E_v$. It implies triviality of the extra turn.
Indeed in Lemma~\ref{lem:weak-zero}, before applying the
projection, all characters of $A_z$ occur. The condition forces
$d\nu=0$, since a nonzero scalar on a nonzero component would
have nonzero telescope. Then $\nu$ is trivial on $A_z^\circ$,
which contains $t$. Restrictions detect the character components
by Lemma~\ref{lem:weak-zero}.

Tensoring with the inverse canonical line on the smooth atlas passes to left
modules. The invariant volume has zero vertical Lie derivative, so this negates
the Euler parameters and preserves the zero condition. Before periodization the
telescope test is local nilpotence on cohomology. Apply Lemma~\ref{lem:HC-torus}
at parameter zero. There are finitely many $K_s$-orbits by Theorem~\ref{thm:virk}
and Lemma~\ref{lem:purity}. On each orbit the framed quotient $[T/C]$ reduces to
$T/A_z$ by removing the unipotent kernel of $C\to A_z$ as in Lemma~\ref{lem:weak-zero}.
Extension to the frame sums the integral translates of the Euler module, with inverse
given by the generalized zero part. Thus the horizontal systems pull back to unipotent
systems on $T$. Their semisimple characters range over the dual of $A_z/A_z^\circ$.

For arbitrary complexes of local systems on a torus the Koszul resolution of the
trivial module over the lattice group ring and the localization fibers of
Lemma~\ref{lem:weak-zero} identify unipotence in Lemma~\ref{lem:Levi-torsor} with
local nilpotence of the augmentation ideal. Applying this at each character gives
finite rank generators on each orbit. Their extensions by zero are compact by the
link and normal derivative calculations of Lemma~\ref{lem:HC-torus}. Theorem~\ref{thm:rh}
identifies their maps, giving the ordinary equivalence with sheaves of generalized
trivial monodromy on each $Y_s$ by colimits. Smooth pullback follows by de Rham base
change with the invariant volume of Lemma~\ref{lem:weak-zero}.

By that lemma the free periodizations of these pullbacks generate after scalar
extension to $P$. Passing to $P$-modules preserves the fully faithful inclusion.
Theorem~\ref{thm:framed-fiber} identifies the image and, with
Lemma~\ref{lem:strict-betti}, gives the last assertion.
\end{proof}

\end{document}